\RequirePackage{iftex}
\ifPDFTeX
  \pdfoutput=1
  \input glyphtounicode
\fi
\documentclass[justified,notoc,twoside,nobib,nofonts]{tufte-handout}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\ifPDFTeX
  \usepackage[tracking]{microtype}
\else
  \usepackage{microtype}
\fi
\usepackage{amsmath,amssymb,mathtools}
\usepackage{amsthm,thmtools,thm-restate}
\usepackage[nomath,oldstylenums,nott]{kpfonts}

\DeclareTextFontCommand{\texttt}{\ttfamily\upshape}
\edef\KPbodyfamily{\rmdefault}
\renewcommand{\rmdefault}{zpltlf}
\usepackage{newpxmath}
\let\rmdefault\KPbodyfamily

\newcommand{\PaperHeading}{%
  \fontencoding{T1}\fontfamily{jkposn}%
  \fontseries{m}\fontshape{n}\selectfont}
\titleformat{\section}[hang]
  {\PaperHeading\fontsize{15}{18}\selectfont}
  {\thesection}{1em}{}
\titleformat{\subsection}[hang]
  {\PaperHeading\fontsize{13}{16}\selectfont}
  {\thesubsection}{1em}{}
\titleformat{\paragraph}[runin]
  {\PaperHeading}{\theparagraph}{1em}{}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\maketitle}{\LARGE\itshape\@title}
  {\PaperHeading\fontsize{22}{26}\selectfont\raggedright\@title}
  {}{\PackageError{gp59}{Title font patch failed}{}}
\patchcmd{\maketitle}{\@@author\@@date}{\@@date}
  {}{\PackageError{gp59}{Author block patch failed}{}}
\makeatother
\usepackage{booktabs,array,enumitem,needspace}
\usepackage{tikz}
\usetikzlibrary{calc,arrows.meta}
\definecolor{ink}{HTML}{174D56}
\definecolor{accent}{HTML}{9B3815}
\definecolor{matchone}{RGB}{30,86,151}
\definecolor{matchtwo}{RGB}{177,83,18}
\definecolor{matchthree}{RGB}{21,119,85}
\usepackage[numbers,square]{natbib}
\usepackage{xurl,hyperref,cleveref}
\setkeys[tufte]{common}{caption=raggedright}
\AtBeginDocument{\fontsize{12}{15}\selectfont}
\declaretheorem[name=Theorem,numberwithin=section]{theorem}
\declaretheorem[name=Proposition,sibling=theorem]{proposition}
\declaretheorem[name=Lemma,sibling=theorem]{lemma}
\declaretheorem[name=Corollary,sibling=theorem]{corollary}
\declaretheorem[name=Conjecture,sibling=theorem]{conjecture}
\declaretheorem[name=Definition,sibling=theorem,style=definition]{definition}

\AtBeginDocument{%
}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*,itemsep=2pt,topsep=4pt}
\crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{conjecture}{Conjecture}{Conjectures}
\crefname{definition}{Definition}{Definitions}
\crefname{problem}{Problem}{Problems}
\crefname{section}{Section}{Sections}
\crefname{figure}{Figure}{Figures}
\crefname{table}{Table}{Tables}
\crefname{appendix}{Appendix}{Appendices}
\setcitestyle{numbers,square}
\makeatletter
\newcommand{\bothcite}[2][0cm]{%
  \citep{#2}\sidenote[][#1]{\raggedright\csname paper@#2\endcsname}%
  \@gp@cite@space}
\def\@gp@cite@space{\@ifnextchar.{\@gp@cite@halfspace}{\@gp@cite@comma}}
\def\@gp@cite@comma{\@ifnextchar,{\@gp@cite@halfspace}{\@gp@cite@semicolon}}
\def\@gp@cite@semicolon{\@ifnextchar;{\@gp@cite@halfspace}{\@gp@cite@colon}}
\def\@gp@cite@colon{\@ifnextchar:{\@gp@cite@halfspace}{\@gp@cite@exclamation}}
\def\@gp@cite@exclamation{\@ifnextchar!{\@gp@cite@halfspace}{\@gp@cite@question}}
\def\@gp@cite@question{\@ifnextchar?{\@gp@cite@halfspace}{\@gp@cite@openparen}}
\def\@gp@cite@openparen{\@ifnextchar({\@gp@cite@halfspace}{\@gp@cite@closeparen}}
\def\@gp@cite@closeparen{\@ifnextchar){\@gp@cite@halfspace}{\@gp@cite@bracket}}
\def\@gp@cite@bracket{\@ifnextchar]{\@gp@cite@halfspace}{\@gp@cite@normalspace}}
\def\@gp@cite@halfspace{\nobreak\hskip.5\fontdimen2\font\relax}
\def\@gp@cite@normalspace{\nobreak\space}

\newbox\@gp@marginoverlay
\newdimen\@gp@obht
\newdimen\@gp@obdp
\def\@addmarginpar{\@next\@marbox\@currlist{\@cons\@freelist\@marbox
    \@cons\@freelist\@currbox}\@latexbug\@tempcnta\@ne
    \if@twocolumn
        \if@firstcolumn \@tempcnta\m@ne \fi
    \else
      \if@mparswitch
         \ifodd\c@page \else\@tempcnta\m@ne \fi
      \fi
      \if@reversemargin \@tempcnta -\@tempcnta \fi
    \fi
    \ifnum\@tempcnta <\z@  \global\setbox\@marbox\box\@currbox \fi
    \@tempdima\@mparbottom
    \advance\@tempdima -\@pageht
    \advance\@tempdima\ht\@marbox
    \ifdim\@tempdima >\z@
      \@latex@warning@no@line {Marginpar on page \thepage\space moved}%
    \else
      \@tempdima\z@
    \fi
    \global\@mparbottom\@pageht
    \global\advance\@mparbottom\@tempdima
    \global\advance\@mparbottom\dp\@marbox
    \global\advance\@mparbottom\marginparpush
    \advance\@tempdima -\ht\@marbox
    \global\setbox \@marbox
                   \vbox {\vskip \@tempdima
                          \box \@marbox}%
    \global \ht\@marbox \z@
    \global \dp\@marbox \z@
    \global\setbox\@gp@marginoverlay=\vbox{%
      \offinterlineskip
      \ifvoid\@gp@marginoverlay\else\unvbox\@gp@marginoverlay\fi
      \vbox to\z@{%
        \vskip\@pageht
        \hb@xt@\columnwidth{%
          \ifnum\@tempcnta >\z@
            \hskip\columnwidth \hskip\marginparsep
          \else
            \hskip-\marginparsep \hskip-\marginparwidth
          \fi
          \box\@marbox \hss}%
        \vss}%
    }%
    \kern -\@pagedp
    \nointerlineskip
    \hbox{\vrule \@height\z@ \@width\z@ \@depth\@pagedp}}

\newdimen\@gp@topht
\pretocmd{\@cflt}{\@gp@obht=\ht\@outputbox \advance\@gp@obht\dp\@outputbox}{}%
  {\PackageError{gp59}{Top-float height pre-patch failed}{}}
\apptocmd{\@cflt}{\@gp@topht=\ht\@outputbox \advance\@gp@topht\dp\@outputbox
  \advance\@gp@topht-\@gp@obht}{}%
  {\PackageError{gp59}{Top-float height post-patch failed}{}}
\pretocmd{\@makecol}{\@gp@topht=\z@}{}%
  {\PackageError{gp59}{Margin overlay reset failed}{}}
\apptocmd{\@makecol}{%
  \ifvoid\@gp@marginoverlay\else
    \@gp@obht=\ht\@outputbox
    \@gp@obdp=\dp\@outputbox
    \setbox\@outputbox=\vbox to\@gp@obht{%
      \box\@outputbox
      \nointerlineskip
      \kern-\@gp@obht
      \kern-\@gp@obdp
      \ifPDFTeX\pdfliteral{q Q}\fi
      \vskip\@gp@topht
      \box\@gp@marginoverlay
      \vss
    }%
  \fi
}{}{\PackageError{gp59}{Margin overlay patch failed}{}}
\makeatother

\makeatletter
\newcount\@gp@parno
\newcount\@gp@maxpar
\newcount\@gp@oldnpar
\newcount\@gp@gen
\newcount\@gp@minwide \@gp@minwide=3000
\newcount\@gp@ratio
\newcount\@gp@i \newcount\@gp@j \newcount\@gp@s
\newcount\@gp@sum
\newcount\@gp@level
\newdimen\@gp@overhang
\newbox\@gp@ibox
\newif\if@gp@adaptive
\newif\if@gp@mainpar
\newif\if@gp@widebase
\newif\if@gp@wantwide
\newif\if@gp@openpar
\newcommand{\gpheadshift}{\ifdim\@mparbottom>\z@\hskip\@gp@overhang\fi}
\newcommand{\narrowmeasure}{\par\global\@gp@adaptivefalse}
\newcommand{\adaptivemeasure}{\par\global\@gp@adaptivetrue}
\newcommand{\@gp@setgen}[1]{\global\@gp@gen=#1\relax}
\newcommand{\@gp@npar}[1]{\global\@gp@oldnpar=#1\relax}
\newcommand{\@gp@flag}[1]{\global\@namedef{@gp@np@#1}{}}
\newcommand{\@gp@pn}[1]{\global\@namedef{@gp@pn@#1}{}}
\newcommand{\@gp@pb}[2]{\global\@namedef{@gp@pb@#1}{#2}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@pe}[2]{\global\@namedef{@gp@pe@#1}{#2}}
\newcommand{\@gp@rec}[4]{%
  \global\@namedef{@gp@rw@#1}{#2}\global\@namedef{@gp@rb@#1}{#3}%
  \global\@namedef{@gp@rl@#1}{#4}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@notehere}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@gp@parno}}\fi}
\newcommand{\@gp@notepage}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\AtBeginDocument{%
  \let\@gp@addmarginpar\@addmarginpar
  \def\@addmarginpar{\@gp@notepage\@gp@addmarginpar}}
\newcommand{\@gp@floatpage}{%
  \if@filesw\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\apptocmd{\@floatboxreset}{\@gp@floatpage}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: float patch failed}{}}
\newcommand{\@gp@noteup}[1]{%
  \begingroup
  \@tempdima=#1\relax
  \ifdim\@tempdima<\z@
    \@tempcnta=\@gp@parno
    \@whiledim\@tempdima<\z@\do{%
      \advance\@tempcnta\m@ne
      \ifnum\@tempcnta<\@ne \@tempdima=\z@
      \else
        \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@tempcnta}}\fi
        \@tempcntb=\@ne
        \ifcsname @gp@rl@\the\@tempcnta\endcsname
          \@tempcntb=\csname @gp@rl@\the\@tempcnta\endcsname\relax
        \fi
        \ifnum\@tempcntb<\@ne \@tempcntb=\@ne \fi
        \advance\@tempdima\@tempcntb\baselineskip
      \fi}%
  \fi
  \endgroup}
\pretocmd{\@savemarbox}{\@gp@notehere}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: margin note patch failed}{}}
\expandafter\pretocmd\csname\string\@footnotetext\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: sidenote patch failed}{}}
\expandafter\pretocmd\csname\string\marginnote\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: marginnote patch failed}{}}
\def\@textbottom{%
  \ifdim\@mparbottom>\z@ \vskip\z@\@plus.0001fil\@minus1fil
  \else \vskip\z@\@plus.0001fil \fi}
\newcommand{\@gp@scanpages}{%
  \@gp@i=\@ne
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@ifundefined{@gp@pb@\the\@gp@i}{}{%
      \@tempcnta=\@nameuse{@gp@pb@\the\@gp@i}\relax
      \@tempcntb=\@tempcnta
      \@ifundefined{@gp@pe@\the\@gp@i}{%
        \@ifundefined{@gp@pb@\the\numexpr\@gp@i+1\relax}{}{%
          \@tempcntb=\@nameuse{@gp@pb@\the\numexpr\@gp@i+1\relax}\relax}%
      }{\@tempcntb=\@nameuse{@gp@pe@\the\@gp@i}\relax}%
      \ifnum\@tempcntb>\numexpr\@tempcnta+3\relax
        \@tempcntb=\numexpr\@tempcnta+3\relax
      \fi
      \@whilenum\@tempcnta<\numexpr\@tempcntb+1\relax\do{%
        \@ifundefined{@gp@pn@\the\@tempcnta}{}{%
          \global\@namedef{@gp@pt@\the\@gp@i}{}}%
        \advance\@tempcnta\@ne}}%
    \advance\@gp@i\@ne}}
\newcommand{\@gp@closerun}{%
  \ifnum\@gp@s>\z@
    \ifnum\@gp@sum<\numexpr\@gp@minwide-\ifnum\@gp@gen>\@ne 300\else 0\fi\relax
      \@gp@j=\@gp@s
      \@whilenum\@gp@j<\@gp@i\do{%
        \global\@namedef{@gp@sn@\the\@gp@j}{}\advance\@gp@j\@ne}%
    \fi
  \fi
  \@gp@s=\z@ \@gp@sum=\z@}
\newcommand{\@gp@scanruns}{%
  \@gp@i=\@ne \@gp@s=\z@ \@gp@sum=\z@
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@tempswafalse
    \@ifundefined{@gp@np@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@pt@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@rb@\the\@gp@i}{}{%
      \ifnum\@nameuse{@gp@rb@\the\@gp@i}=\@ne \@tempswatrue\fi}%
    \ifnum\@gp@gen>\@ne
      \@ifundefined{@gp@rw@\the\@gp@i}{\@tempswatrue}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\z@ \@tempswatrue\fi}%
    \fi
    \if@tempswa
      \@gp@closerun
    \else
      \ifnum\@gp@s=\z@ \@gp@s=\@gp@i \fi
      \@ifundefined{@gp@rl@\the\@gp@i}{}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\@ne
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*\@gp@ratio\relax
        \else
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*100\relax
        \fi}%
    \fi
    \advance\@gp@i\@ne}%
  \@gp@closerun}
\AtBeginDocument{%
  \@gp@overhang=\dimexpr\marginparwidth+\marginparsep\relax
  \@gp@ratio=\numexpr\dimexpr\textwidth+\@gp@overhang\relax*100/\textwidth\relax
  \@gp@scanpages \@gp@scanruns
  \if@filesw
    \immediate\write\@auxout{\string\@gp@setgen{\ifnum\@gp@gen<\@ne 1\else 2\fi}}%
  \fi}
\AtEndDocument{%
  \if@filesw
    \immediate\write\@auxout{\string\@gp@npar{\the\@gp@parno}}%
    \ifnum\@gp@parno=\@gp@oldnpar\else
      \immediate\write\@auxout{\string\@gp@setgen{1}}%
    \fi
  \fi}
\AddToHook{cmd/section/before}{\global\@gp@adaptivetrue}
\AddToHook{para/before}{%
  \ifinner\@gp@mainparfalse\else
    \@gp@mainpartrue\global\advance\@gp@parno\@ne
  \fi}
\AddToHook{para/begin}{%
  \if@gp@mainpar
    \@gp@mainparfalse
    \@gp@wantwidefalse
    \gdef\@gp@bound{1}%
    \if@gp@adaptive
      \@gp@wantwidetrue
      \gdef\@gp@bound{0}%
      \ifnum\@gp@gen=\z@ \@gp@wantwidefalse \fi
      \@ifundefined{@gp@np@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@pt@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@sn@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \ifnum\@gp@gen>\@ne
        \@ifundefined{@gp@rw@\the\@gp@parno}{\@gp@wantwidefalse}{%
          \ifnum\@nameuse{@gp@rw@\the\@gp@parno}=\z@ \@gp@wantwidefalse\fi}%
      \fi
      \ifdim\dimexpr\pagetotal+3pt\relax<\@mparbottom
        \@gp@wantwidefalse \gdef\@gp@bound{1}%
      \fi
    \fi
    \xdef\@gp@cur{{\the\@gp@parno}{\if@gp@wantwide1\else0\fi}{\@gp@bound}}%
    \global\@gp@openpartrue
    \global\@gp@level=\currentgrouplevel
    \if@filesw
      \setbox\@gp@ibox\lastbox
      \edef\@gp@tmp{\write\@auxout{\string\@gp@pb{\the\@gp@parno}{\noexpand\the\c@page}}}%
      \@gp@tmp
      \ifvoid\@gp@ibox\else\box\@gp@ibox\fi
    \fi
    \if@gp@wantwide
      \if@gp@widebase\else
        \advance\hsize\@gp@overhang \advance\linewidth\@gp@overhang
        \@gp@widebasetrue
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \else
      \if@gp@widebase
        \advance\hsize-\@gp@overhang \advance\linewidth-\@gp@overhang
        \@gp@widebasefalse
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \fi
  \fi}
\AddToHook{para/end}{%
  \if@gp@openpar
    \ifnum\currentgrouplevel=\@gp@level
      \ifnum\lastnodetype>\m@ne
        \if@filesw
          \unskip
          \edef\@gp@tmp{\write\@auxout{\string\@gp@pe{\the\@gp@parno}{\noexpand\the\c@page}}}%
          \@gp@tmp
        \fi
      \fi
    \fi
  \fi}
\AddToHook{para/after}{%
  \ifinner\else
    \if@gp@openpar
      \global\@gp@openparfalse
      \if@filesw
        \edef\@gp@lines{\the\prevgraf}
        \immediate\write\@auxout{\string\@gp@rec\@gp@cur{\@gp@lines}}%
      \fi
    \fi
  \fi}
\makeatother
\expandafter\def\csname paper@AGLM19\endcsname{%
  Mari\'en Abreu, Jan Goedgebeur, Domenico Labbate and Giuseppe Mazzuoccolo.
  \href{https://doi.org/10.1002/jgt.22462}{\emph{Colourings of cubic graphs inducing isomorphic monochromatic subgraphs}}.
  J.~Graph Theory \textbf{92}(4) (2019), 415--444.
  Statement numbers refer to arXiv:1705.06928v2.}
\expandafter\def\csname paper@CH67\endcsname{%
  Gary Chartrand and Frank Harary.
  \href{https://www.numdam.org/item/AIHPB_1967__3_4_433_0/}{\emph{Planar permutation graphs}}.
  Ann. Inst. H. Poincar\'e Sect.~B \textbf{3}(4) (1967), 433--438.}
\expandafter\def\csname paper@EMT16\endcsname{%
  Louis Esperet, Giuseppe Mazzuoccolo and Michael Tarsi.
  \href{https://doi.org/10.4310/JOC.2016.v7.n2.a12}{\emph{The structure of graphs with circular flow number 5 or more, and the complexity of their recognition problem}}.
  J.~Comb. \textbf{7}(2--3) (2016), 453--479.}
\expandafter\def\csname paper@GMM20\endcsname{%
  Jan Goedgebeur, Davide Mattiolo and Giuseppe Mazzuoccolo.
  \href{https://doi.org/10.1016/j.disc.2020.112026}{\emph{Computational results and new bounds for the circular flow number of snarks}}.
  Discrete Math. \textbf{343}(10) (2020), 112026.}
\expandafter\def\csname paper@GMM21\endcsname{%
  Jan Goedgebeur, Davide Mattiolo and Giuseppe Mazzuoccolo.
  \href{https://doi.org/10.1002/jgt.22641}{\emph{A unified approach to construct snarks with circular flow number 5}}.
  J.~Graph Theory \textbf{97}(1) (2021), 47--69.}
\expandafter\def\csname paper@GRV26\endcsname{%
  Jan Goedgebeur, Jarne Renders and Steven Van Overberghe.
  \href{https://doi.org/10.1090/mcom/4247}{\emph{Generation of cycle permutation graphs and permutation snarks}}.
  Math. Comp., published online (2026).}
\expandafter\def\csname paper@GTZ98\endcsname{%
  Luis A. Goddyn, Michael Tarsi and Cun-Quan Zhang.
  \href{https://doi.org/10.1002/(SICI)1097-0118(199807)28:3<155::AID-JGT5>3.0.CO;2-J}{\emph{On $(k,d)$-colorings and fractional nowhere-zero flows}}.
  J.~Graph Theory \textbf{28}(3) (1998), 155--161.}
\expandafter\def\csname paper@HK56\endcsname{%
  Alan J. Hoffman and Joseph B. Kruskal.
  \href{https://doi.org/10.1515/9781400881987-014}{\emph{Integral boundary points of convex polyhedra}}.
  In \emph{Linear Inequalities and Related Systems} (H.~W. Kuhn and A.~W. Tucker, eds.), Princeton Univ. Press, 1956, 223--246.}
\expandafter\def\csname paper@J76\endcsname{%
  Fran\c{c}ois Jaeger.
  \href{https://doi.org/10.1090/S0002-9939-1976-0427156-5}{\emph{Balanced valuations and flows in multigraphs}}.
  Proc. Amer. Math. Soc. \textbf{55}(1) (1976), 237--242.}
\expandafter\def\csname paper@J88\endcsname{%
  Fran\c{c}ois Jaeger.
  \href{https://www.math.ucdavis.edu/~deloera/MISC/LA-BIBLIO/trunk/Jaeger2.pdf}{\emph{Nowhere-zero flow problems}}.
  In \emph{Selected Topics in Graph Theory}, Vol.~3 (L.~W. Beineke and R.~J. Wilson, eds.), Academic Press, London, 1988, 71--95.}
\expandafter\def\csname paper@LS08\endcsname{%
  Robert Luko\v{t}ka and Martin \v{S}koviera.
  \href{https://doi.org/10.1002/jgt.20320}{\emph{Real flow number and the cycle rank of a graph}}.
  J.~Graph Theory \textbf{59}(1) (2008), 11--16.}
\expandafter\def\csname paper@Moh03\endcsname{%
  Bojan Mohar.
  \href{https://users.fmf.uni-lj.si/mohar/Problems/P03034CircularFlowConjecture.html}{\emph{The strong circular 5-flow conjecture}}.
  Problem of the Month, March--April 2003.}
\expandafter\def\csname paper@MR06\endcsname{%
  Edita M\'a\v{c}ajov\'a and Andr\'e Raspaud.
  \href{https://doi.org/10.1002/jgt.20162}{\emph{On the strong circular 5-flow conjecture}}.
  J.~Graph Theory \textbf{52}(4) (2006), 307--316.}
\expandafter\def\csname paper@Tut54\endcsname{%
  William T. Tutte.
  \href{https://doi.org/10.4153/CJM-1954-010-9}{\emph{A contribution to the theory of chromatic polynomials}}.
  Canad. J.~Math. \textbf{6} (1954), 80--91.}
\expandafter\def\csname paper@U26a\endcsname{%
  Nikolay Ulyanov.
  \href{https://hexagonmath.org/2612.10671v1}{\emph{Graph Puzzles IV.9-preview: Frank number and bipartizing matchings of cycle permutation graphs}}.
  Hexagon preprint 2612.10671v1 (2026).}
\expandafter\def\csname paper@U26b\endcsname{%
  Nikolay Ulyanov.
  \href{https://hexagonmath.org/2612.00959v2}{\emph{Graph Puzzles V.1-preview: Circular flow numbers of cyclically $5$-edge-connected snarks}}.
  Hexagon preprint 2612.00959v2 (2026).}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\set}[1]{\{#1\}}
\newcommand{\subhd}[1]{\par\Needspace{4\baselineskip}\smallskip\noindent\textit{#1.}\enspace}
\crefname{equation}{}{}
\allowdisplaybreaks[2]
\newcommand{\divg}{\operatorname{div}}
\newcommand{\cut}[1]{\delta(#1)}
\newcommand{\lift}[1]{\widehat{#1}}
\newcommand{\sA}{\lambda_A}
\newcommand{\sB}{\lambda_B}
\newcommand{\Phic}{\Phi_c}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\pos}{\operatorname{pos}}
\newcommand{\bb}[1]{\text{\texttt{#1}}}
\newcommand{\word}[1]{\texttt{#1}}
\newcommand{\figtext}[1]{\par\vspace{2pt}\noindent\begingroup\small #1\par\endgroup\vspace{\medskipamount}}
\newcommand{\PS}{P^\circ}
\newcommand{\QS}{Q^\circ}

\title[Graph Puzzles V.9-preview: Circular flow numbers of permutation snarks]{Graph Puzzles V.9-preview: Circular flow numbers of permutation snarks}
\author{Nikolay Ulyanov + AI-Slop}
\date{30 December 2026}
\hypersetup{
  pdftitle={Graph Puzzles V.9-preview: Circular flow numbers of permutation snarks},
  pdfsubject={The sharp bound 9/2 for cycle permutation graphs other than the Petersen graph},
  pdfauthor={Nikolay Ulyanov + AI-Slop},
  colorlinks=true,
  linkcolor=blue!50!black,
  citecolor=blue!50!black,
  urlcolor=blue!50!black
}
\begin{document}
\selectlanguage{english}
\maketitle
Nikolay Ulyanov\textsuperscript{*} + AI-Slop%
\marginnote{\textsuperscript{*}{\scriptsize\href{mailto:ulyanick@gmail.com}{ulyanick@gmail.com}}}\par

\begin{abstract}
\noindent\newthought{Abstract. }
A cycle permutation graph is a cubic graph whose vertices are covered by two
disjoint induced circuits. A permutation snark is such a graph with no
$3$-edge-colouring. We prove that every cycle permutation graph $G$ other
than the Petersen graph has a circular nowhere-zero $9/2$-flow. If $G$ is a
permutation snark, its circular flow number therefore lies in $(4,9/2]$. An
$18$-vertex Blanu\v{s}a snark attains the upper bound. When $G$ is
cyclically $5$-edge-connected, we use Jaeger's theorem to reduce the problem
to assigning signs $\pm1$ to the vertices so that nine times the absolute
sum on any vertex set is at most five times the number of edges leaving it.
We choose a matching that misses two vertices and whose deletion leaves a
bipartite graph. The resulting bipartition can violate the inequality only
on a cyclic cut of size five separating the missed vertices. In a
hypothetical counterexample we choose a smallest shore among all cyclic cuts
of size five with more than five vertices on each side. The
$3$-edge-colourings of the opposite shore leave two cases. We resolve both
by sliding a pairing of consecutive vertices along a circuit. We then treat
cyclic cuts of size four by induction, joining partial flows modulo~$9$.
\end{abstract}
\noindent\rule{\linewidth}{0.4pt}

\Needspace{7\baselineskip}
\section{Introduction}\label{sec:intro}

\narrowmeasure
The graphs under study are finite and simple. A \emph{circuit} is a
connected $2$-regular subgraph. For a real number $r\ge2$, a \emph{circular
nowhere-zero $r$-flow} on a graph is an orientation of its edges together
with an assignment of real values in $[1,r-1]$ to the edges such that, at
every vertex, the values on the incoming edges and on the outgoing edges
have the same sum. The \emph{circular flow number} $\Phic(G)$ of a
bridgeless graph $G$ with at least one edge is the infimum of the numbers
$r$ for which $G$ has such a flow. Goddyn, Tarsi and Zhang~\bothcite{GTZ98}
showed that this infimum is attained and rational, and that its ceiling is
the least integer $k\ge2$ for which $G$ has a nowhere-zero $k$-flow. Tutte's
$5$-flow conjecture~\bothcite{Tut54} thus asserts that $\Phic(G)\le5$ for
every such graph $G$. A cubic graph with a nowhere-zero $4$-flow has a
$3$-edge-colouring \citep[p.~83]{Tut54}, so a bridgeless cubic graph without a
$3$-edge-colouring has circular flow number greater than~$4$. A \emph{snark}
is a connected cubic graph of girth at least five and cyclic
edge-connectivity at least four that has no $3$-edge-colouring.

The Petersen graph has circular flow number~$5$, a well-known fact that
Luko\v{t}ka and \v{S}koviera~\bothcite{LS08} record as their
Corollary~2.6. Mohar~\bothcite{Moh03} conjectured that every other snark has
circular flow number less than~$5$. M\'a\v{c}ajov\'a and
Raspaud~\bothcite{MR06} disproved this by constructing infinitely many
cyclically $4$-edge-connected snarks with circular flow number~$5$, and
Esperet, Mazzuoccolo and Tarsi~\bothcite{EMT16} and Goedgebeur, Mattiolo and
Mazzuoccolo~\bothcite{GMM21} constructed further such snarks. The latter
authors asked whether the Petersen graph is the only cyclically
$5$-edge-connected snark with circular flow number~$5$
\citep[Problem~6.3]{GMM21}.

We study this question, and the values of the circular flow number in
general, for a classical family that contains the Petersen graph. A
\emph{cycle permutation graph} is a cubic graph $G$ whose vertex set is the
union of two disjoint sets that induce circuits, the \emph{rims}. The
remaining edges form a perfect matching between the rims and are called
\emph{spokes}. The rims have the same length $n$, so $G$ has $2n$ vertices.
It is connected and bridgeless, since each spoke lies on a circuit formed
with another spoke and paths on the two rims. Chartrand and
Harary~\bothcite{CH67} introduced this construction. A cycle permutation
graph with no $3$-edge-colouring is a \emph{permutation snark}. The Petersen
graph is the smallest one, and Goedgebeur, Renders and
Van Overberghe~\bothcite{GRV26} generated all permutation snarks with at
most $46$ vertices. The two rims form a $2$-factor with two circuits, and
Jaeger~\bothcite{J88} proved that a bridgeless cubic graph with such a
$2$-factor has a nowhere-zero $5$-flow \citep[p.~89, (iii) and Theorem~8.1]{J88}. Hence $\Phic(G)\le5$ for every cycle
permutation graph $G$. Our main theorem improves this bound for all of them
but one.

\Needspace{5\baselineskip}
\begin{theorem}\label{thm:main}
Every cycle permutation graph other than the Petersen graph has a circular
nowhere-zero $9/2$-flow.
\end{theorem}

The theorem requires no hypothesis on the cyclic edge-connectivity, and the
bound $9/2$ is best possible. Goedgebeur, Mattiolo and
Mazzuoccolo~\bothcite{GMM20} constructed permutation snarks $S_k$ on $8k+2$
vertices with circular flow number $4+1/k$ for every $k\ge1$
\citep[Theorem~4.2 and the following remark]{GMM20}. Here $S_1$ is the
Petersen graph, and $S_2$ is a Blanu\v{s}a snark on $18$ vertices with
circular flow number $9/2$. The snark $S_2$ is a dot product of two copies
of the Petersen graph \citep[Section~4.1]{GMM20}, and it has a cyclic cut
with four edges. For permutation snarks without such a cut we propose the
following conjecture.

\Needspace{5\baselineskip}
\begin{conjecture}\label{conj:notninehalves}
No cyclically $5$-edge-connected permutation snark has circular flow
number $9/2$.
\end{conjecture}

Together with \Cref{thm:main} the conjecture asserts that every cyclically
$5$-edge-connected permutation snark other than the Petersen graph has
circular flow number less than $9/2$. Among all cyclically
$5$-edge-connected snarks the value $9/2$ does occur, by Theorem~1.1
of~\bothcite{U26b}. For permutation snarks the theorem takes the
following form.

\Needspace{5\baselineskip}
\begin{corollary}\label{cor:main}
Every permutation snark $G$ other than the Petersen graph satisfies
$4<\Phic(G)\le9/2$. In particular the Petersen graph is the only
permutation snark with circular flow number~$5$, and no permutation snark
has a circular flow number in the open interval from $9/2$ to~$5$.
\end{corollary}

Within the class of cycle permutation graphs the corollary answers the
question of Goedgebeur, Mattiolo and Mazzuoccolo in a stronger form.

The proof of \Cref{thm:main} rests on a theorem of Jaeger~\bothcite{J76} on
balanced valuations. A \emph{signing} of a graph $G$ is a function
$s\colon V(G)\to\set{+1,-1}$, and we write $s(X)=\sum_{v\in X}s(v)$ for a
set $X$ of vertices and $\cut X$ for the set of edges with exactly one end
in $X$. By Jaeger's theorem a cubic graph has a circular nowhere-zero
$9/2$-flow as soon as it has a signing $s$ with
\begin{equation}\label{eq:intro-balance}
  9\,\abs{s(X)}\le5\,\abs{\cut X}\qquad\text{for every }X\subseteq V(G)
\end{equation}
(\Cref{pre:jaeger}). Taking $X=V(G)$ gives equally many positive and
negative vertices. Any three vertices inducing at least two edges have at
most five edges leaving them, so they cannot all have the same sign. Thus no
vertex has two neighbours of its own sign. Signings with these two
properties are known as $2$-bisections. Abreu, Goedgebeur, Labbate and
Mazzuoccolo~\bothcite{AGLM19} proved that every cycle permutation graph
other than the Petersen graph has a $2$-bisection
\citep[Theorem~2.12]{AGLM19}. A $2$-bisection also arises from a matching:
by Theorem~1.4 of~\bothcite{U26a} every such graph $G$ has a matching $M$
with $n-1$ edges for which $G-M$ is bipartite, and the two classes of the
bipartition form a $2$-bisection by \Cref{sg:ineq}(ii). \Cref{thm:main} asks
for much more, because
\eqref{eq:intro-balance} constrains every edge cut. The main part of the
paper proves the following theorem.

\Needspace{5\baselineskip}
\begin{theorem}\label{thm:cyc5}
Every cyclically $5$-edge-connected cycle permutation graph other than
the Petersen graph has a signing $s$ with
$9\abs{s(X)}\le5\abs{\cut X}$ for every set $X$ of vertices.
\end{theorem}

We sketch the proof. If the rims have even length, then the graph has a
$3$-edge-colouring and a signing is obtained from it directly, so let the
rims have odd length $n$. The starting point is a matching $M$ with $n-1$
edges for which $G-M$ is bipartite \citep[Theorem~1.4]{U26a}. The two
classes of the bipartition define a signing $s$ that changes sign along
every edge outside $M$. For such a
signing we have $2\abs{s(X)}\le\abs{\cut X}+1$ for every set $X$, and
\eqref{eq:intro-balance} can fail only if $\cut X$ is a cyclic cut with five
edges, both shores of this cut have more than five vertices, and the cut
separates the two vertices missed by $M$ (\Cref{sec:pre}). In a
hypothetical counterexample we choose a smallest shore $X$ among all
cyclic cuts of size five with more than five vertices on each side,
independently of $M$. No such cut divides $X$. This forces a parity rule
for the two cyclic orders of the spokes inside $X$ (\Cref{sec:ac}).

We compare the $3$-edge-colourings of the shores $X$ and $Y$, including the
five cut edges. Each colouring gives one colour to three cut edges and uses
the other two colours once each. We record the pair of edges bearing these
two colours. No pair occurs on both shores, since we could then combine the
colourings. Retaining two colour classes on $Y$ gives paths and even
circuits along which signs can alternate. On $X$ we seek a matching that
misses at most two vertices, uses precisely the discarded cut edges and
leaves a bipartite graph. If we can make the signs opposite across each
retained cut edge, we obtain a balanced signing of $G$ or a
$3$-edge-colouring. With the parity rule inside $X$, this test leaves only
two possibilities for the pairs on $Y$. They form a triangle or a circuit of
length four (\Cref{sec:pal,sec:table}).

We replace $Y$ by a vertex and an edge in the first case and by a path
with three vertices in the second. Either replacement gives a cycle
permutation graph other than the Petersen graph, so we again have a
matching as above. To carry its signing back to $G$ we pair consecutive
terms of an odd sequence, moving the unpaired term two places at a time.
At a step where the end of an alternating path changes, the two pairings
together provide the required signs (\Cref{sec:slide,sec:tri,sec:sq}).

\Cref{sec:fc} deduces \Cref{thm:main} from \Cref{thm:cyc5} by induction. A
cyclic cut of size four in a permutation snark gives two smaller
permutation snarks by closing the rims of its shores. We construct partial
flows with opposite boundary values in $\Z/9\Z$ and join them across the
cut. When a closure is the Petersen graph we give the partial flows
explicitly. We pass between real flows and flows with values in $\Z/9\Z$ by
the integrality theorem of Hoffman and Kruskal~\bothcite{HK56} and by the
lifting of flows with values in $\R/r\Z$ to real flows
\citep[Proposition~10]{EMT16}.

\Cref{sec:pre} collects the notation and the facts on cuts and signings
used throughout. \Cref{sec:ac,sec:pal,sec:table,sec:slide,sec:tri,sec:sq}
prove \Cref{thm:cyc5}, and \Cref{sec:fc} proves \Cref{thm:main} and
\Cref{cor:main}.

\clearpage
\adaptivemeasure

\section{Signings and their obstructions}\label{sec:pre}

This section fixes the notation for cycle permutation graphs and contains
the two constructions of signings on which the proof of \Cref{thm:cyc5}
rests. For both constructions we determine the sets that can violate the
resulting signing.

\subhd{Cuts}
For a set $X$ of vertices of a graph $G$, the set of edges with exactly one
end in $X$ is denoted by $\cut X$, and we say that these edges \emph{leave}
$X$. When we speak of the cut $\cut X$, the set $X$ is non-empty and
proper, and $X$ and its complement are the \emph{shores} of the cut. A cut
is \emph{cyclic} if both shores induce subgraphs containing circuits, and
$G$ is \emph{cyclically $k$-edge-connected} if each of its cyclic cuts has
at least $k$ edges. A circuit of length five is a \emph{pentagon}. For two sets $X$ and $Y$ of vertices an edge-by-edge
count gives the inequalities
\begin{equation}\label{eq:submod}
\begin{aligned}
  \abs{\cut{X\cap Y}}+\abs{\cut{X\cup Y}}&\le\abs{\cut X}+\abs{\cut Y},\\
  \abs{\cut{X\setminus Y}}+\abs{\cut{Y\setminus X}}&\le\abs{\cut X}+\abs{\cut Y}.
\end{aligned}
\end{equation}
The first lemma counts the edges that leave a set inducing a forest.

\Needspace{5\baselineskip}
\begin{lemma}\label{pre:forest}
Let $X$ be a set of $m$ vertices of a cubic graph that induces a forest
with $r$ components. Then $\abs{\cut X}=m+2r$.
\end{lemma}

\begin{proof}
The forest has $m-r$ edges, so $\abs{\cut X}=3m-2(m-r)$.
\end{proof}

\subhd{Cycle permutation graphs}
Throughout the paper $G$ is a cycle permutation graph with rims $A$ and
$B$ of length $n$. The two ends of a spoke receive the same \emph{label},
the set of labels is $L$, so that $\abs L=n$, and $A_u$ and $B_u$ denote the
vertices with label $u$ on $A$ and on $B$. We call them the vertices
\emph{over}~$u$. Each rim induces a cyclic order of the labels, and the two
cyclic orders determine $G$. Two labels are \emph{adjacent on} a rim if the
vertices over them on that rim are adjacent, and an \emph{interval} of a
rim is a non-empty proper set of labels that are consecutive on it. When
the rims are directed, $\sA(u)$ and $\sB(u)$ denote the successors of the
label $u$ on $A$ and on $B$, and $d_A(u,v)\in\set{0,1,\dots,n-1}$ is the
number of steps from $u$ forward to $v$ along $A$, the \emph{forward
distance}, and $d_B(u,v)$ is defined in the same way. An edge of $A$
directed from $u$ to $v$ has the forward distance $d_B(u,v)$ \emph{on
$B$}, and an edge of $B$ directed from $u$ to $v$ has the forward
distance $d_A(u,v)$ on $A$. For $u\ne v$ we
have $d_A(u,v)+d_A(v,u)=n$. Hence, when $n$ is odd, $d_A(u,v)$ and
$d_A(v,u)$ have different parities, and reversing the direction of a rim
changes the parity of every forward distance between distinct labels.
For a set $X$ of vertices a label $u$ is \emph{full} in $X$ if $A_u,B_u\in X$, and it
is \emph{split} by $X$ if exactly one of the two vertices lies in $X$.

The next lemma collects basic properties of cyclically
$5$-edge-connected cycle permutation graphs.

\Needspace{5\baselineskip}
\begin{lemma}\label{pre:basic}
Let $G$ be a cyclically $5$-edge-connected cycle permutation graph. Then
$n\ge5$, and $G$ has girth at least five, so no two labels are adjacent on
both rims. If $n=5$, then $G$ is the Petersen graph. If $n$ is even, then
$G$ has a $3$-edge-colouring.
\end{lemma}

\begin{proof}
The $n$ spokes form a cyclic cut, so $n\ge5$. Let $Z$ be a circuit of
length $k\le4$ and $X=V(Z)$. Each vertex of $Z$ is incident with one edge
outside $Z$, so $\abs{\cut X}\le k$. The complement of $X$ has $2n-k$
vertices and induces at least $\tfrac12(3(2n-k)-k)=3n-2k\ge2n-k$ edges,
hence it contains a circuit, and $\cut X$ is a cyclic cut with at most four
edges. This contradiction shows that $G$ has girth at least five. Two
labels adjacent on both rims would give a circuit of length four.

Let $n=5$. Regarded as pairs of labels, the edges of $A$ form a pentagon on the
five labels, and the edges of $B$ form a pentagon that shares no pair
with it.
The complement of a pentagon in the complete graph on five vertices is a
pentagon, so the edges of $B$ are exactly the pairs of labels not adjacent
on $A$, which is the description of the Petersen graph. For even $n$ we
colour the edges of each rim alternately with two colours and the spokes
with the third.
\end{proof}

\subhd{Signings and edge functions}
A \emph{signing} of $G$ is a function $s\colon V(G)\to\set{+1,-1}$, and
$s(X)=\sum_{v\in X}s(v)$ for a set $X$ of vertices. A vertex $v$ is
\emph{positive} if $s(v)=1$ and \emph{negative} otherwise. An \emph{edge
function} $\xi$ assigns a real number $\xi(v,w)$ to every ordered pair of
adjacent vertices so that $\xi(w,v)=-\xi(v,w)$. Its \emph{divergence} at a
vertex $v$ is $\divg\xi(v)=\sum_w \xi(v,w)$, the sum over the neighbours $w$ of
$v$, and for a set $X$ of vertices we write
\[
  \xi(X)=\sum_{v\in X,\ w\notin X}\xi(v,w)=\sum_{v\in X}\divg\xi(v),
\]
where the first sum is over the edges $vw$ leaving $X$. The second
equality holds because the two terms of an edge with both ends in $X$
cancel. If $\abs{\xi(v,w)}\le1$ for all edges, then
$\abs{\xi(X)}\le\abs{\cut X}$.

The proof of \Cref{thm:cyc5} is by contradiction, and the next definition
names the signings we look for and the graphs that have to be excluded.

\Needspace{5\baselineskip}
\begin{definition}\label{pre:counter}
A signing $s$ of a cubic graph is \emph{balanced} if
$9\abs{s(X)}\le5\abs{\cut X}$ for every set $X$ of vertices, and a set $X$
with $9\abs{s(X)}>5\abs{\cut X}$ \emph{violates} $s$. A
\emph{counterexample} is a cyclically $5$-edge-connected cycle permutation
graph, other than the Petersen graph, that has no balanced signing.
\end{definition}

Thus \Cref{thm:cyc5} states that there is no counterexample. The next lemma
is the link between balanced signings and flows.

\Needspace{5\baselineskip}
\begin{lemma}[Jaeger {\citep[Proposition~4]{J76}}]\label{pre:jaeger}
A cubic graph with a balanced signing has an orientation and an integer
flow with all values in $\set{2,\dots,7}$, and hence a circular
nowhere-zero $9/2$-flow.
\end{lemma}

\begin{proof}
If $s$ is balanced, then $w=\tfrac95s$ satisfies
$\abs{\sum_{v\in X}w(v)}\le\abs{\cut X}$ for all $X$, so $w$ is a balanced
valuation in the sense of Jaeger with values $\pm(q+p)/(q-p)$ for $p=2$
and $q=7$. Since $s(v)\equiv\deg(v)\pmod 2$ at every vertex,
\citep[Theorem~4.9]{J88} gives an orientation and an integer flow with
values in $\set{2,\dots,7}$. Division by $2$ gives values in
$[1,\tfrac72]$, and $\tfrac72=\tfrac92-1$.
\end{proof}

The next lemma records the first properties of a counterexample.

\Needspace{5\baselineskip}
\begin{lemma}\label{pre:odd}
A counterexample has no $3$-edge-colouring. The length $n$ of its rims is
odd, and $n\ge7$.
\end{lemma}

\begin{proof}
Let $G$ be a cubic graph with a $3$-edge-colouring, and let $M$ be one of
the colour classes. The other two classes form circuits of even length
that cover all vertices, so there is a signing $s$ with $s(v)=-s(w)$ for
every edge $vw$ outside $M$. For adjacent vertices $v$ and $w$ put
$\xi(v,w)=s(v)$ if $vw\notin M$ and $\xi(v,w)=0$ if $vw\in M$. This is an edge
function, and $\divg\xi(v)=2s(v)$ at every vertex, because exactly two of
the three edges at $v$ lie outside $M$. Hence
$2\abs{s(X)}=\abs{\xi(X)}\le\abs{\cut X}$ for every set $X$, and $s$ is
balanced. Thus a counterexample has no $3$-edge-colouring. By
\Cref{pre:basic} its rims have odd length $n\ge5$, and $n\ne5$ because it
is not the Petersen graph.
\end{proof}

The next lemma describes the cyclic cuts with five edges.

\Needspace{5\baselineskip}
\begin{lemma}\label{pre:fivecut}
Let $G$ be a cyclically $5$-edge-connected cycle permutation graph with
$n\ge7$, and let $\cut X$ be a cyclic cut with five edges.
\begin{enumerate}
\item No two edges of $\cut X$ have a common end.
\item The cut contains two edges of each rim and exactly one spoke.
\item Each shore induces a path on each rim. If $I$ is the set of labels
that are full in $X$ and $t$ is the label of the spoke in the cut, then
the labels of the two paths of $X$ form the sets $I$ and $I\cup\set t$.
\item On the path of $X$ whose labels form $I\cup\set t$, both neighbours
of the vertex over $t$ have labels in $I$. In particular $\abs I\ge2$.
\end{enumerate}
\end{lemma}

\begin{proof}
Suppose that a vertex $v\in X$ is incident with at least two edges of the
cut. Then $v$ lies on no circuit of the subgraph induced by $X$, so $X\setminus\set v$
and its complement still induce subgraphs containing circuits, and
$\abs{\cut{X\setminus\set v}}\le5-2+1$. This contradicts the cyclic
$5$-edge-connectivity and proves (i), since the same argument applies to
the other shore.

By \citep[Lemma~2.5(i)]{U26a} a cyclic cut contains at least two edges of
each rim or consists of all $n$ spokes. Here $n\ge7$, and a circuit meets a
cut in an even number of edges, so $\cut X$ contains exactly two edges of
each rim and one spoke. This is (ii). The two edges of a rim in the cut
divide the rim into two paths, one in each shore, and exactly one label,
the label $t$ of the spoke in the cut, is split by $X$. This gives (iii).
In (iv) the vertex over $t$ on that path is incident with the spoke in the
cut, so by (i) its two neighbours on the rim lie in $X$, and their labels
are different from $t$ and therefore full in $X$.
\end{proof}

We call $t$ the \emph{split label} of the cut and the path whose labels
form $I\cup\set t$ the \emph{long path} of the shore $X$. The other shore
has the same split label, and its long path lies on the other rim.

\subhd{Signings along matchings}
The first construction of signings uses a matching of $G$ that leaves two
vertices uncovered, and the second uses one matching on each rim. The
following definition fixes the first construction.

\Needspace{5\baselineskip}
\begin{definition}\label{sg:def}
Let $G$ be a cubic graph, and let $M$ be a matching of $G$ that covers all vertices of $G$ except exactly two. The two uncovered vertices are called the \emph{exposed} vertices of $M$. An \emph{alternating pair} is a pair $(M,s)$ in which $M$ is such a matching and $s$ is a signing of $G$ with $s(v)=-s(w)$ for every edge $vw$ of $G$ outside $M$. For a vertex set $U$ we write $h(U)$ for the sum of the values of $s$ at the exposed vertices contained in $U$.
\end{definition}

Every cycle permutation graph other than the Petersen graph admits an
alternating pair. Indeed, \citep[Theorem~1.4]{U26a} gives a matching $M$
missing two vertices such that $G-M$ is bipartite, and its bipartition
supplies the signs.

Both constructions lead to the inequality $2\abs{s(U)}\le\abs{\cut{U}}+1$. The next lemma lists the violations that this inequality permits.

\Needspace{5\baselineskip}
\begin{lemma}\label{sg:arith}
Let $G$ be a cyclically $5$-edge-connected cubic graph, let $s$ be a signing of $G$, and let $U$ be a vertex set with $2\abs{s(U)}\le\abs{\cut{U}}+1$. If $U$ violates $s$, then $\abs{\cut{U}}=5$ and $\abs{s(U)}=3$.
\end{lemma}

\begin{proof}
Put $b=\abs{\cut{U}}$ and $d=\abs{s(U)}$, so that $2d\le b+1$ and $9d>5b$. Then $10b<18d\le 9b+9$, and hence $b<9$. If $b=0$, then $d=0$ and there is no violation.

Suppose that $1\le b\le 2$. By \Cref{pre:forest}, a non-empty vertex set that induces a forest is left by at least three edges. Hence both $U$ and its complement induce subgraphs containing circuits, and $\cut{U}$ is a cyclic cut with fewer than five edges. This is impossible, and therefore $3\le b\le 8$.

Counting the edges at the vertices of $U$ gives $b\equiv 3\abs{U}\equiv\abs{U}\equiv d\pmod 2$. The largest integer $d$ with $d\le (b+1)/2$ and $d\equiv b\pmod 2$ is $1,2,3,2,3,4$ for $b=3,4,5,6,7,8$, respectively. The corresponding values of $9d$ are $9,18,27,18,27,36$, and those of $5b$ are $15,20,25,30,35,40$. Thus $9d>5b$ holds only for $b=5$ and $d=3$.
\end{proof}

We now apply this to alternating pairs. The next lemma is the basic inequality for them.

\Needspace{5\baselineskip}
\begin{lemma}\label{sg:ineq}
Let $(M,s)$ be an alternating pair of a cubic graph $G$.
\begin{enumerate}
\item Every vertex set $U$ satisfies
\begin{equation}\label{eq:sg-basic}
\abs{2s(U)+h(U)}\le\abs{\cut{U}}-\abs{M\cap\cut{U}} .
\end{equation}
\item The two exposed vertices have opposite signs, and $s(V(G))=0$.
\item Every vertex set $U$ satisfies $2\abs{s(U)}\le\abs{\cut{U}}+1$.
\item If $G$ is cyclically $5$-edge-connected and $U$ violates $s$, then $\abs{\cut{U}}=5$ and $\abs{s(U)}=3$.
\end{enumerate}
\end{lemma}

\begin{proof}
For adjacent vertices $v$ and $w$ put $\xi(v,w)=s(v)$ if $vw\notin M$ and $\xi(v,w)=0$ if $vw\in M$. Since $s(w)=-s(v)$ for every edge $vw$ outside $M$, we have $\xi(w,v)=-\xi(v,w)$, and $\xi$ is an edge function. A vertex covered by $M$ is incident with two edges outside $M$, and an exposed vertex is incident with three. Therefore $\divg\xi(v)=2s(v)$ if $v$ is covered by $M$, and $\divg\xi(v)=3s(v)$ if $v$ is exposed. Summing over $U$ we obtain
\begin{equation}\label{eq:sg-identity}
2s(U)+h(U)=\sum_{v\in U}\divg\xi(v)=\xi(U)=\sum_{v\in U,\;w\notin U}\xi(v,w) .
\end{equation}
The last sum has one term for every edge of $\cut{U}$. The term is $0$ for an edge of $M$ and $\pm1$ for every other edge. This proves (i).

For $U=V(G)$ the right-hand side of \eqref{eq:sg-identity} is $0$, so $h(V(G))=-2s(V(G))$. The number of vertices of a cubic graph is even, so $s(V(G))$ is even and $h(V(G))$ is divisible by $4$. As a sum of two signs, $h(V(G))$ is one of $-2,0,2$. Hence $h(V(G))=0$ and $s(V(G))=0$, which is (ii).

By (ii) we have $\abs{h(U)}\le1$ for every $U$, and (iii) follows from (i). Part (iv) follows from (iii) and \Cref{sg:arith}.
\end{proof}

The case of equality in this lemma gives precise information about a violating set. The next lemma records it.

\Needspace{5\baselineskip}
\begin{lemma}\label{sg:violating}
Let $G$ be a cyclically $5$-edge-connected cubic graph, let $(M,s)$ be an alternating pair of $G$, and let $U$ be a vertex set with $s(U)>0$ that violates $s$. Then the following statements hold.
\begin{enumerate}
\item $\abs{\cut{U}}=5$ and $s(U)=3$.
\item The negative exposed vertex lies in $U$, and the positive exposed vertex lies outside $U$.
\item No edge of $\cut{U}$ belongs to $M$. Every edge $vw$ of $\cut{U}$ with $v\in U$ and $w\notin U$ satisfies $s(v)=+1$ and $s(w)=-1$.
\item Neither exposed vertex is incident with an edge of $\cut{U}$.
\item $\cut{U}$ is a cyclic cut.
\end{enumerate}
\end{lemma}

\begin{proof}
Part (i) is \Cref{sg:ineq}(iv) together with $s(U)>0$. By \eqref{eq:sg-basic} we have
\[
6+h(U)\le 5-\abs{M\cap\cut{U}} ,
\]
and $h(U)\ge-1$ by \Cref{sg:ineq}(ii). Hence $h(U)=-1$ and $M\cap\cut{U}=\emptyset$. The first equality is (ii). With the edge function $\xi$ from the proof of \Cref{sg:ineq}, the identity \eqref{eq:sg-identity} gives $\xi(U)=6-1=5$. This is a sum of five terms, each equal to $\pm1$, so every edge $vw$ of $\cut{U}$ with $v\in U$ and $w\notin U$ satisfies $s(v)=\xi(v,w)=+1$. Since $vw\notin M$, we also have $s(w)=-1$. This proves (iii).

The exposed vertex in $U$ is negative, and by (iii) all ends in $U$ of edges of $\cut{U}$ are positive. The exposed vertex outside $U$ is positive, and all ends outside $U$ of edges of $\cut{U}$ are negative. This proves (iv).

It remains to prove (v). Suppose that one of the two shores $U$ and $V(G)\setminus U$ induces a forest with $m$ vertices and $r$ components. By \Cref{pre:forest} we have $m+2r=5$ with $1\le r\le m$, so $m=3$ and $r=1$, and the shore induces a path with three vertices. The sum of $s$ on this shore is $3$ or $-3$, because $s(V(G))=0$. Hence its three vertices have the same sign, and both edges of the path belong to $M$. These two edges share a vertex, which contradicts that $M$ is a matching. Therefore both shores contain circuits.
\end{proof}

A cyclic cut with five edges is \emph{substantial} if both of its shores
have more than five vertices. The next lemma shows that the cut of a
violating set is of this kind.

\Needspace{5\baselineskip}
\begin{lemma}\label{sg:substantial}
Let $G$ be a cyclically $5$-edge-connected cycle permutation graph with
$n\ge7$, let $(M,s)$ be an alternating pair of $G$, and let $U$ be a set
that violates $s$. Then $\cut U$ is a substantial cut, and exactly one of
the two exposed vertices of $M$ lies in $U$.
\end{lemma}

\begin{proof}
By \Cref{sg:ineq} we have $\abs{s(U)}=3$ and $s(V(G))=0$. Hence the
complement of $U$ violates $s$ as well, and we may assume that $s(U)>0$. By
\Cref{sg:violating} the cut $\cut U$ is a cyclic cut with five edges, and
$U$ contains exactly one exposed vertex. Let $W$ be one of the two shores.
It contains a circuit, which has length at least five by \Cref{pre:basic}.
Suppose that $\abs W=5$. Then the circuit is a pentagon through all
vertices of $W$, and since $\abs{s(W)}=3$, four of its vertices have the
same sign. The fifth vertex lies on two edges of the pentagon, and each of
the other three edges joins two vertices of the same sign. Every edge
whose ends have the same sign belongs to $M$, and two of these three edges
share a vertex. This contradicts that $M$ is a matching. Hence
$\abs W>5$.
\end{proof}

Most of our alternating pairs are obtained from paths of labels. The next definition describes the construction.

\Needspace{5\baselineskip}
\begin{definition}\label{sg:labelpath}
Let $G$ be a cycle permutation graph. A \emph{label path} is a sequence $a_0,a_1,\ldots,a_k$ of distinct labels with $k\ge1$, together with rim edges $e_1,\ldots,e_k$, such that $e_i$ joins vertices with labels $a_{i-1}$ and $a_i$ for $1\le i\le k$, and consecutive edges $e_i$ and $e_{i+1}$ lie on different rims. The \emph{matching of the label path} consists of $e_1,\ldots,e_k$ and of the spokes of all labels different from $a_0,\ldots,a_k$. The \emph{lifted path} of the label path is the path of $G$ formed by the spokes of $a_0,\ldots,a_k$ and the edges $e_1,\ldots,e_k$. We say that an alternating pair $(M,s)$ is \emph{given by} the label path if $M$ is the matching of the label path.
\end{definition}

Since consecutive edges of a label path lie on different rims, the edges $e_i$ and $e_{i+1}$ cover both vertices over $a_i$ for $0<i<k$. The edge $e_1$ covers one vertex over $a_0$, and the edge $e_k$ covers one vertex over $a_k$. The set $M$ is therefore a matching. Its exposed vertices are the vertex over $a_0$ on the rim not containing $e_1$ and the vertex over $a_k$ on the rim not containing $e_k$. The lifted path contains all vertices over $a_0,\ldots,a_k$, its edges are alternately spokes outside $M$ and rim edges in $M$, and its two ends are the exposed vertices. A signing $s$ forms an alternating pair with $M$ if and only if the two vertices over $a_i$ have opposite signs for $0\le i\le k$ and the signs alternate along every rim edge different from $e_1,\ldots,e_k$. There is no condition on the spokes of the other labels or on the edges $e_1,\ldots,e_k$.

The next lemma shows that a violating cut meets the lifted path in a single edge.

\Needspace{5\baselineskip}
\begin{lemma}\label{sg:path}
Let $G$ be a cyclically $5$-edge-connected cycle permutation graph with $n\ge7$. Let $(M,s)$ be an alternating pair given by a label path $a_0,\ldots,a_k$, and let $P$ be the lifted path, traversed from the negative exposed vertex to the positive exposed vertex. Let $U$ be a vertex set with $s(U)>0$ that violates $s$. Then exactly one edge of $P$ belongs to $\cut{U}$. This edge is the spoke of a label $a_i$ with $0<i<k$, and $a_i$ is the only label split by $U$. The end of this spoke that is reached first on $P$ is positive. This end and all vertices preceding it on $P$ lie in $U$, and all later vertices of $P$ lie outside $U$.
\end{lemma}

\begin{proof}
By \Cref{sg:violating}(ii), the path $P$ starts in $U$ and ends outside $U$. Hence it contains an edge of $\cut{U}$. By \Cref{sg:violating}(iii), no edge of $\cut{U}$ belongs to $M$, so every edge of $P$ in $\cut{U}$ is a spoke. By \Cref{sg:violating}(v) and \Cref{pre:fivecut}(ii), the cut $\cut{U}$ contains exactly one spoke. Thus $P$ has exactly one edge in $\cut{U}$, and the label of this edge is the only label split by $U$. The vertices of $P$ up to the first end of this edge lie in $U$, and the later ones lie outside $U$. The first end is positive by \Cref{sg:violating}(iii). The spokes of $a_0$ and $a_k$ are incident with the exposed vertices, so they do not belong to $\cut{U}$ by \Cref{sg:violating}(iv). Hence the label of the edge is $a_i$ with $0<i<k$.
\end{proof}

The second construction starts from two labels, which are called \emph{roots} and are allowed to coincide. Let $n$ be odd, and let $x$ and $y$ be labels. The path $A-A_x$ has $n-1$ vertices, which is an even number, so it has a unique perfect matching. We denote by $Q_A(x)$ the set of the pairs of labels $uv$ for which $A_uA_v$ belongs to this matching. When $A$ is directed, $Q_A(x)$ pairs consecutive labels beginning with the successor of $x$. In the same way, $Q_B(y)$ is the set of the pairs $uv$ for which $B_uB_v$ belongs to the unique perfect matching of the path $B-B_y$. The next lemma describes the union of these two matchings on $L$.

\Needspace{5\baselineskip}
\begin{lemma}\label{sg:union}
Let $G$ be a cyclically $5$-edge-connected cycle permutation graph with $n$ odd, let $x$ and $y$ be labels, and let $Q$ be the graph on $L$ with edge set $Q_A(x)\cup Q_B(y)$. If $x\ne y$, then one component of $Q$ is a path of even length with ends $x$ and $y$. If $x=y$, then this label is an isolated vertex of $Q$. All other components of $Q$ are circuits of even length. In particular, there are signings $\sigma\colon L\to\{+1,-1\}$ with $\sigma(x)=\sigma(y)=+1$ and $\sigma(u)=-\sigma(v)$ for every edge $uv$ of $Q$, and the signs on each circuit of $Q$ can be reversed independently.
\end{lemma}

\begin{proof}
By \Cref{pre:basic} no two labels are adjacent on both rims, so $Q_A(x)$ and $Q_B(y)$ are disjoint. Every label different from $x$ is incident with exactly one edge of $Q_A(x)$, and every label different from $y$ is incident with exactly one edge of $Q_B(y)$. The label $x$ is incident with no edge of $Q_A(x)$, and $y$ is incident with no edge of $Q_B(y)$. If $x=y$, this label is isolated and all others have degree two. If $x\ne y$, the labels $x$ and $y$ have degree one and all others have degree two, so the component of $x$ is a path from $x$ to $y$. In every component the edges alternate between $Q_A(x)$ and $Q_B(y)$. Hence all circuits have even length. The path from $x$ to $y$ begins with an edge of $Q_B(y)$ and ends with an edge of $Q_A(x)$, so its length is even. Therefore $Q$ is bipartite, and $x$ and $y$ receive the same sign in every signing of $L$ that alternates along the path.
\end{proof}

We call the component of $Q$ containing the roots the \emph{root path}. The next lemma is the two-root test.

\Needspace{5\baselineskip}
\begin{lemma}\label{sg:tworoot}
Let $G$ be a cyclically $5$-edge-connected cycle permutation graph with $n$ odd and $n\ge7$. Let $x$ and $y$ be labels, and let $\sigma\colon L\to\{+1,-1\}$ satisfy $\sigma(x)=\sigma(y)=+1$ and $\sigma(u)=-\sigma(v)$ for every pair $uv$ in $Q_A(x)\cup Q_B(y)$. Suppose that $\sigma(x')=-1$ for some neighbour $x'$ of $x$ on $A$, and $\sigma(y')=-1$ for some neighbour $y'$ of $y$ on $B$. Then the signing $s$ with $s(A_u)=\sigma(u)$ and $s(B_u)=-\sigma(u)$ for all $u\in L$ is balanced.
\end{lemma}

\begin{proof}
Let $U$ be a vertex set. Let $m$ be the number of spokes in $\cut{U}$, and let $q$ be the number of edges of $\cut{U}$ that belong to the perfect matchings of $A-A_x$ and $B-B_y$ defining $Q_A(x)$ and $Q_B(y)$. Then $m+q\le\abs{\cut{U}}$.

The two vertices over a label have opposite signs. Hence a full label contributes $0$ to $s(U)$ and a split label contributes $\pm1$, which gives
\begin{equation}\label{eq:sg-m}
\abs{s(U)}\le m .
\end{equation}
The two ends of every edge of the two matchings also have opposite signs. Such an edge contributes $0$ to $s(U)$ if both or none of its ends lie in $U$, and $\pm1$ if exactly one of them does. The only vertices not covered by the two matchings are $A_x$ and $B_y$, with $s(A_x)=+1$ and $s(B_y)=-1$. Their total contribution to $s(U)$ is $0$, $+1$ or $-1$. Hence
\begin{equation}\label{eq:sg-q}
\abs{s(U)}\le q+1 .
\end{equation}
Adding \eqref{eq:sg-m} and \eqref{eq:sg-q} we obtain $2\abs{s(U)}\le m+q+1\le\abs{\cut{U}}+1$.

Suppose that $U$ violates $s$. By \Cref{sg:arith} we have $\abs{\cut{U}}=5$ and $\abs{s(U)}=3$. Then $m\ge3$ and $q\ge2$, so $m=3$ and $q=2$. A cyclic cut with five edges contains exactly one spoke by \Cref{pre:fivecut}(ii), so $\cut{U}$ is not cyclic. Thus $U$ or its complement induces a forest. Since $s(V(G))=0$, we may replace $U$ by its complement if necessary and assume that $U$ induces a forest, with $m'$ vertices and $r$ components. By \Cref{pre:forest} we have $m'+2r=5$ with $1\le r\le m'$, so $m'=3$ and $r=1$, and $U$ induces a path with three vertices. As $\abs{s(U)}=3$, these three vertices have the same sign. The ends of a spoke have opposite signs, so the path contains no spoke, and its vertices are consecutive on one rim.

Suppose first that this rim is $A$, and let $A_w$ be the middle vertex of the path. Both edges of the path join vertices of the same sign, so neither belongs to the perfect matching of $A-A_x$. These are the two edges of $A$ at $A_w$. Hence $A_w$ is not covered by the matching, and $w=x$. Then both neighbours of $x$ on $A$ have the same sign as $x$, which is $+1$. This contradicts $\sigma(x')=-1$. If the rim is $B$, the same argument shows that the middle vertex is $B_y$ and that both neighbours of $y$ on $B$ have the value $\sigma(y)=+1$, which contradicts $\sigma(y')=-1$. Hence no set violates $s$, and $s$ is balanced.
\end{proof}

\section{Finding a shore that cannot be split}\label{sec:ac}

In this section we use label paths with three labels. They lead to a
parity condition at every label for which no such path gives an
alternating pair. We apply the condition to pentagons and to cyclic cuts
with five edges that have a shore of seven vertices, and we then choose a
shore of a substantial cut that no other substantial cut divides. The
following definition introduces the label paths in question.

\Needspace{5\baselineskip}
\begin{definition}\label{ac:def}
Let $G$ be a cyclically $5$-edge-connected cycle permutation graph with $n$ odd. Let $t$ be a label, let $x$ be a neighbour of $t$ on $B$, and let $y$ be a neighbour of $t$ on $A$. The triple $(x,t,y)$ is called a \emph{choice} at $t$. It is \emph{admissible} if the distance from $A_t$ to $A_x$ in the path $A-A_tA_y$ and the distance from $B_t$ to $B_y$ in the path $B-B_tB_x$ are both even. The label $t$ is \emph{active} if there is an admissible choice at $t$, and \emph{inactive} otherwise.
\end{definition}

The definition does not depend on directions of the rims. Admissible choices correspond to the good configurations of \citep[Definition~2.7 and Proposition~2.8]{AGLM19}. In their notation, direct $A$ from $A_y$ to $A_t$ and $B$ from $B_t$ to $B_x$, and take $(a_r,a_{r+1},a)=(A_y,A_t,A_x)$ and $(b_s,b_{s+1},b)=(B_t,B_x,B_y)$. The labels $x$ and $y$ are distinct by \Cref{pre:basic}, so every choice $(x,t,y)$ is a label path with the rim edges $B_xB_t$ and $A_tA_y$. The exposed vertices of its matching are $A_x$ and $B_y$, and its lifted path has the vertices
\begin{equation}\label{eq:ac-lift}
B_y,\ A_y,\ A_t,\ B_t,\ B_x,\ A_x
\end{equation}
in this order. The path $A-A_tA_y$ has $n$ vertices and ends $A_t$ and $A_y$. Since $n$ is odd, there is a unique signing of $A$ that alternates along this path and is positive at both of its ends. Similarly, there is a unique signing of $B$ that alternates along the path $B-B_tB_x$ and is negative at both of its ends $B_t$ and $B_x$. The two signings together form the \emph{signing of the choice} $(x,t,y)$. The next lemma explains the notion of an admissible choice.

\Needspace{5\baselineskip}
\begin{lemma}\label{ac:signing}
Let $G$ be a cyclically $5$-edge-connected cycle permutation graph with $n$ odd, let $(x,t,y)$ be a choice at a label $t$, let $M$ be the matching of the label path $(x,t,y)$, and let $s$ be the signing of the choice. Then $(M,s)$ is an alternating pair if and only if the choice is admissible. In this case the positive exposed vertex is $A_x$ and the negative exposed vertex is $B_y$.
\end{lemma}

\begin{proof}
The signs alternate along all rim edges except $A_tA_y$ and $B_tB_x$, which belong to $M$. The spokes outside $M$ are those of $t$, $x$ and $y$. The spoke of $t$ has $s(A_t)=+1$ and $s(B_t)=-1$. Since $s(B_x)=-1$, the ends of the spoke of $x$ have opposite signs if and only if $s(A_x)=+1$. This holds if and only if the distance from $A_t$ to $A_x$ in $A-A_tA_y$ is even. Since $s(A_y)=+1$, the ends of the spoke of $y$ have opposite signs if and only if $s(B_y)=-1$. This holds if and only if the distance from $B_t$ to $B_y$ in $B-B_tB_x$ is even. These are the two conditions of \Cref{ac:def}, and they give the stated signs at $A_x$ and $B_y$.
\end{proof}

In a counterexample the signing of an admissible choice is violated by some set. The next lemma describes these sets.

\Needspace{5\baselineskip}
\begin{lemma}\label{ac:blocked}
Let $G$ be a counterexample, let $(x,t,y)$ be an admissible choice at a label $t$, and let $s$ be the signing of this choice. Then there is a vertex set $U$ with $s(U)>0$ that violates $s$. Every such set $U$ has the following properties.
\begin{enumerate}
\item $\cut{U}$ is a cyclic cut with five edges, and $t$ is the only label split by $U$.
\item $A_t,A_y,B_y\in U$ and $B_t,B_x,A_x\notin U$.
\item Both neighbours of $t$ on $A$ are full in $U$, and both neighbours of $t$ on $B$ are full in $V(G)\setminus U$.
\item $\abs{U}\equiv\abs{V(G)\setminus U}\equiv3\pmod4$. In particular, neither shore of the cut induces a pentagon, and each shore has at least seven vertices.
\end{enumerate}
\end{lemma}

\begin{proof}
By \Cref{ac:signing} the signing $s$ belongs to an alternating pair given by the label path $(x,t,y)$. Since $G$ is a counterexample, $s$ is not balanced, so some set violates $s$. As $s(V(G))=0$, its complement violates $s$ for the same pair, and one of the two sets has a positive sum. Let $U$ be any violating set with $s(U)>0$.

Part (i) follows from \Cref{sg:violating} and \Cref{sg:path}, because $t$ is the only internal label of the label path. The lifted path, traversed from the negative exposed vertex $B_y$ to the positive exposed vertex $A_x$, is \eqref{eq:ac-lift}. By \Cref{sg:path} its only edge in $\cut{U}$ is $A_tB_t$, which gives (ii). By (ii), the path induced by $U$ on $A$ and the path induced by $V(G)\setminus U$ on $B$ both contain the vertex over the split label $t$. Hence (iii) follows from \Cref{pre:fivecut}(iv), applied to both shores.

Let $I$ be the set of labels that are full in $U$. By \Cref{pre:fivecut}(iii) and (ii), the set $U$ induces on $A$ a path $P_A$ with label set $I\cup\{t\}$ and on $B$ a path with label set $I$. Each end of $P_A$ is incident with an edge of $\cut{U}$ on $A$, so it is positive by \Cref{sg:violating}(iii). The path $P_A$ contains the edge $A_tA_y$, whose ends are both positive, and the signs alternate along all its other edges. Removing this edge splits $P_A$ into two paths. Each of them alternates in sign and has positive ends, so each has an odd number of vertices. Thus $\abs{I}+1$ is even, and $\abs{U}=2\abs{I}+1\equiv3\pmod4$. Since $n$ is odd, $\abs{V(G)\setminus U}=2n-\abs{U}\equiv2-3\equiv3\pmod4$. In particular neither shore has five vertices. Both shores contain circuits, which have length at least $5$ by \Cref{pre:basic}. Hence both shores have at least seven vertices.
\end{proof}

The next lemma is the parity rule for inactive labels.

\Needspace{5\baselineskip}
\begin{lemma}\label{ac:parity}
Let $G$ be a cyclically $5$-edge-connected cycle permutation graph with $n$ odd, let both rims be directed, and let $t$ be a label. Then $t$ is inactive if and only if the following three conditions hold.
\begin{enumerate}
\item $d_A(t,\sB(t))\equiv d_A(\sB^{-1}(t),t)\pmod2$.
\item $d_B(t,\sA(t))\equiv d_B(\sA^{-1}(t),t)\pmod2$.
\item $d_A(t,\sB(t))\not\equiv d_B(t,\sA(t))\pmod2$.
\end{enumerate}
In words, the incoming and the outgoing edge at $t$ on each rim have the same parity of forward distance on the opposite rim, and the common parity for the edges of $A$ differs from the common parity for the edges of $B$.
\end{lemma}

\begin{proof}
Put $N_A=\{\sA(t),\sA^{-1}(t)\}$ and $N_B=\{\sB(t),\sB^{-1}(t)\}$. The choices at $t$ are the triples $(x,t,y)$ with $x\in N_B$ and $y\in N_A$. We express the two conditions of \Cref{ac:def} by forward distances.

If $y=\sA(t)$, the path $A-A_tA_y$ leaves $A_t$ against the direction of $A$, and the distance from $A_t$ to $A_x$ in it is $d_A(x,t)$. If $y=\sA^{-1}(t)$, the path leaves $A_t$ in the direction of $A$, and the distance is $d_A(t,x)$. Since $n$ is odd, $d_A(x,t)=n-d_A(t,x)$ is even if and only if $d_A(t,x)$ is odd. Hence for every $x\in N_B$ there is exactly one $y\in N_A$ for which the first condition holds, namely $y=\varphi(x)$ with
\[
\varphi(x)=\begin{cases}\sA(t)&\text{if }d_A(t,x)\text{ is odd},\\ \sA^{-1}(t)&\text{if }d_A(t,x)\text{ is even}.\end{cases}
\]
In the same way, the distance from $B_t$ to $B_y$ in $B-B_tB_x$ is $d_B(y,t)$ if $x=\sB(t)$ and $d_B(t,y)$ if $x=\sB^{-1}(t)$. Hence for every $y\in N_A$ there is exactly one $x\in N_B$ for which the second condition holds, namely $x=\psi(y)$ with
\[
\psi(y)=\begin{cases}\sB(t)&\text{if }d_B(t,y)\text{ is odd},\\ \sB^{-1}(t)&\text{if }d_B(t,y)\text{ is even}.\end{cases}
\]
The choice $(x,t,y)$ is admissible if and only if $y=\varphi(x)$ and $x=\psi(y)$. Therefore $t$ is inactive if and only if the map $\psi\circ\varphi\colon N_B\to N_B$ has no fixed point.

If $\varphi$ is constant with value $y_0$, then $x_0=\psi(y_0)$ satisfies $\psi(\varphi(x_0))=\psi(y_0)=x_0$. If $\psi$ is constant with value $x_0$, then $\psi(\varphi(x_0))=x_0$. In both cases $\psi\circ\varphi$ has a fixed point. Hence $t$ is inactive if and only if $\varphi$ and $\psi$ are bijections and $\psi\circ\varphi$ is not the identity of the two-element set $N_B$.

The map $\varphi$ is a bijection if and only if $d_A(t,\sB(t))$ and $d_A(t,\sB^{-1}(t))$ have different parities. Since $d_A(\sB^{-1}(t),t)=n-d_A(t,\sB^{-1}(t))$ and $n$ is odd, this is condition (i). Similarly, $\psi$ is a bijection if and only if (ii) holds. Suppose that (i) and (ii) hold. If $d_A(t,\sB(t))$ is odd, then $\varphi$ maps $\sB(t)$ to $\sA(t)$ and $\sB^{-1}(t)$ to $\sA^{-1}(t)$. If it is even, then $\varphi$ maps $\sB(t)$ to $\sA^{-1}(t)$ and $\sB^{-1}(t)$ to $\sA(t)$. Likewise, $\psi$ maps $\sA(t)$ to $\sB(t)$ and $\sA^{-1}(t)$ to $\sB^{-1}(t)$ if $d_B(t,\sA(t))$ is odd, and it maps $\sA(t)$ to $\sB^{-1}(t)$ and $\sA^{-1}(t)$ to $\sB(t)$ if $d_B(t,\sA(t))$ is even. Consequently $\psi\circ\varphi$ is the identity if and only if $d_A(t,\sB(t))$ and $d_B(t,\sA(t))$ have the same parity. Thus $t$ is inactive if and only if (i), (ii) and (iii) hold.
\end{proof}

We apply the parity rule first to a pentagon of $G$. When $n\ge7$, a pentagon cannot be a rim and contains a positive even number of spokes. Since consecutive edges cannot both be spokes, it contains exactly two spokes, and after interchanging the rims if necessary it has two edges on $A$ and one edge on $B$. The next lemma determines the parities at the two labels whose spokes it contains.

\Needspace{5\baselineskip}
\begin{lemma}\label{ac:pentagon}
Let $G$ be a counterexample with directed rims. Let the labels be numbered $0,1,\ldots,n-1$ in the forward order of $A$, and suppose that $\sB(0)=2$. Then $d_B(0,1)$ is odd, and the labels $0$ and $2$ are inactive.
\end{lemma}

\begin{proof}
Put $r=d_B(0,1)$, $u=\sB^{-1}(0)$ and $v=\sB(2)$. Thus $B$ contains the consecutive labels $u,0,2,v$, and these four labels are distinct because $n\ge7$. By \Cref{pre:basic} the label $1$, which is adjacent to $0$ and to $2$ on $A$, is adjacent to neither of them on $B$.

\subhd{A symmetry} We reverse the directions of both rims and give the label $i$ the new number $2-i$ modulo $n$. The new numbers increase in the new forward direction of $A$. The labels $0$ and $2$ exchange their numbers, and $1$ keeps its number. On the reversed rim $B$ the successor of the old label $2$ is the old label $0$, so the hypothesis $\sB(0)=2$ holds again in the new numbering. The labels $u$ and $v$ exchange their roles, as do the labels $n-1$ and $3$. The new value of $r$ is the old forward distance $d_B(1,2)$. Since $d_B(2,1)=r-1$, it is equal to $n-(r-1)=n+1-r$, which has the same parity as $r$ because $n$ is odd. Active labels, admissible choices and their signings do not depend on the directions of the rims. Hence every statement proved below for the label $0$ gives a corresponding statement for the label $2$.

\subhd{Admissible choices at $0$ and at $2$} Suppose that $(x,0,y)$ is an admissible choice at $0$. Let $s$ be its signing, and let $X$ be a set with $s(X)>0$ that violates $s$, which exists by \Cref{ac:blocked}. By \Cref{ac:blocked}(iii) the labels $1$ and $n-1$ are full in $X$, and the labels $2$ and $u$ are full in $V(G)\setminus X$. Hence the edge $A_1A_2$ belongs to $\cut{X}$, and $s(A_1)=+1$ by \Cref{sg:violating}(iii). If $y=n-1$, then $A_0A_1$ is an edge of the path $A-A_0A_y$, along which $s$ alternates, and $s(A_0)=+1$ gives $s(A_1)=-1$, a contradiction. Therefore $y=1$. The path $A-A_0A_1$ leaves $A_0$ against the direction of $A$, and the distance from $A_0$ to $A_2$ in it is $n-2$, which is odd. By \Cref{ac:def} we have $x\ne2$, and therefore $x=u$. The path $B-B_0B_u$ leaves $B_0$ in the direction of $B$, and the distance from $B_0$ to $B_1$ in it is $r$. By \Cref{ac:def} the number $r$ is even.

Thus, if $0$ is active, then $r$ is even and the only admissible choice at $0$ is $(u,0,1)$. By the symmetry, if $2$ is active, then $r$ is even and the only admissible choice at $2$ is $(v,2,1)$. It follows that both labels are inactive if $r$ is odd. It remains to exclude that $r$ is even.

\subhd{The case of even $r$} Suppose that $r$ is even. We have $d_A(0,\sB(0))=2$ and $d_B(0,\sA(0))=r$, which are both even. Hence condition (iii) of \Cref{ac:parity} fails at the label $0$, and $0$ is active. By the symmetry, $2$ is active as well. Let $s_0$ and $s_2$ be the signings of the admissible choices $(u,0,1)$ and $(v,2,1)$. Let $X$ and $Y$ be sets with $s_0(X)>0$ and $s_2(Y)>0$ that violate $s_0$ and $s_2$, respectively. By \Cref{ac:blocked}, the only label split by $X$ is $0$, and the only label split by $Y$ is $2$. Moreover,
\begin{gather*}
A_0,A_1,B_1\in X,\quad B_0\notin X,\quad\text{and $2$ and $u$ are full in }V(G)\setminus X,\\
A_2,A_1,B_1\in Y,\quad B_2\notin Y,\quad\text{and $0$ and $v$ are full in }V(G)\setminus Y .
\end{gather*}

We first show that $\abs{X\cap Y}\ge6$. The vertex $B_1$ is the negative exposed vertex for both signings. By \Cref{sg:violating}(iv) it is incident with no edge of $\cut{X}$ and with no edge of $\cut{Y}$, so both neighbours of $B_1$ on $B$ lie in $X\cap Y$. Their labels are different from $0$ and $2$, so they are split neither by $X$ nor by $Y$. Hence these two labels and the label $1$ are full in both $X$ and $Y$, and $X\cap Y$ has at least six vertices.

Next we show that $Z=V(G)\setminus (X\cup Y)$ has at least six vertices. The vertices $B_0$ and $B_2$ lie in $Z$ by the displayed properties. The path $B-B_0B_u$ begins with $B_0,B_2,B_v$, and $s_0$ alternates along it with $s_0(B_0)=-1$. Hence $s_0(B_2)=+1$. We have $B_2\notin X$. If $B_v$ were in $X$, then $B_vB_2$ would be an edge of $\cut{X}$ whose end outside $X$ is positive, contrary to \Cref{sg:violating}(iii). Thus $B_v\notin X$. The label $v$ is different from $0$, so it is not split by $X$, and it is full in $V(G)\setminus X$. It is also full in $V(G)\setminus Y$. By the symmetry, $u$ is full in $V(G)\setminus Y$, and it is full in $V(G)\setminus X$ by the displayed properties. Therefore $Z$ contains the four vertices over $u$ and $v$ together with $B_0$ and $B_2$.

Both $X\cap Y$ and $Z$ have an even number of vertices. The labels different from $0$ and $2$ are split by neither $X$ nor $Y$, so each of the sets $X\cap Y$ and $Z$ contains both or none of the two vertices over such a label. No vertex over $0$ lies in $Y$ and no vertex over $2$ lies in $X$, so $X\cap Y$ contains no vertex over $0$ or $2$. The set $Z$ contains exactly the vertices $B_0$ and $B_2$ over these two labels, since $A_0\in X$ and $A_2\in Y$. Because $G$ is cubic, the cuts $\cut{X\cap Y}$ and $\cut{Z}$ have an even number of edges.

Let $W$ be one of the sets $X\cap Y$ and $Z$. If $W$ induces a forest, then $\abs{\cut{W}}\ge6+2=8$ by \Cref{pre:forest}. Otherwise $W$ contains a circuit. The complement of $W$ contains $V(G)\setminus X$ if $W=X\cap Y$, and it contains $X$ if $W=Z$. In both cases the complement contains a circuit, because $\cut{X}$ is a cyclic cut. Hence $\cut{W}$ is a cyclic cut. It has at least five edges, and since their number is even, it has at least six. By \eqref{eq:submod} we obtain
\[
12\le\abs{\cut{X\cap Y}}+\abs{\cut{Z}}=\abs{\cut{X\cap Y}}+\abs{\cut{X\cup Y}}\le\abs{\cut{X}}+\abs{\cut{Y}}=10 ,
\]
a contradiction. Hence $r$ is odd, and the labels $0$ and $2$ are inactive.
\end{proof}

A cyclic cut with five edges can have a shore that induces a pentagon. A shore of such a cut has an odd number of vertices, and the next lemma excludes the next possible size.

\Needspace{5\baselineskip}
\begin{lemma}\label{ac:seven}
Let $G$ be a counterexample. Then no cyclic cut with five edges of $G$ has a shore with exactly seven vertices.
\end{lemma}

\begin{proof}
Suppose that $X$ is a shore with seven vertices of a cyclic cut with five edges. Let $I_X$ be the set of labels that are full in $X$. By \Cref{pre:fivecut} exactly one label is split by $X$, so $\abs{I_X}=3$, and $X$ induces a path with four vertices on one rim and a path with three vertices on the other. After interchanging the names of the rims we may assume that the path with four vertices lies on $A$. By \Cref{pre:fivecut}(iv) the split label is not the label of an end of this path. We direct $A$ so that the split label is the second label of the path, and we number the labels $0,1,\ldots,n-1$ in the forward order of $A$ so that the path has the labels $0,1,2,3$. Then $1$ is the split label, and $I_X=\{0,2,3\}$ is the label set of the path on $B$. The labels $2$ and $3$ are adjacent on $A$, so they are not adjacent on $B$ by \Cref{pre:basic}. Hence $0$ is the middle label of the path on $B$, and we direct $B$ so that $3,0,2$ occur in this order. Put $k=\sB(2)$ and $x=\sB(1)$. The rim $B$ has the form
\[
3,\,0,\,2,\,k,\,\ldots,\,1,\,x,\,\ldots .
\]

\subhd{The labels $k$ and $x$} The labels $1$ and $2$ are adjacent on $A$, so $k\ne1$ by \Cref{pre:basic}. Since $3$, $0$ and $2$ are consecutive on $B$, we also have $k\notin\{0,2,3\}$ and $x\notin\{0,1,2\}$. If $x=3$, then $B_1B_3$ belongs to $\cut{X}$, because $B_3\in X$ and $B_1\notin X$. The spoke $A_1B_1$ also belongs to $\cut{X}$, and these two edges share the vertex $B_1$. This contradicts \Cref{pre:fivecut}(i). Hence $k\ge4$ and $x\ge4$. Moreover, $k\ne x$ since $\sB$ is injective.

\subhd{Parities} Put $l=d_B(3,1)$. We have $\sB(0)=2$, so \Cref{ac:pentagon} applies. It shows that $d_B(0,1)=l-1$ is odd, and hence $l$ is even. It also shows that the label $2$ is inactive. The edge from $0$ to $2$ on $B$ has forward distance $d_A(0,2)=2$, so \Cref{ac:parity}(i) at the label $2$ shows that $d_A(2,k)=k-2$ is even. Hence $k$ is even.

\subhd{The case of even $x$} Suppose that $x$ is even. We use the two-root test with the root $x$ on $A$ and the root $0$ on $B$. The labels following $x$ in the forward order of $A$ are $x+1,\ldots,n-1,0,1,2,3,\ldots,x-1$. The number $n-1-x$ of labels from $x+1$ to $n-1$ is even. Therefore $Q_A(x)$ pairs these labels among themselves, and it contains the pairs $01$ and $23$. The set $Q_B(0)$ pairs the labels at forward distances $2i-1$ and $2i$ from $0$ on $B$ for $1\le i\le(n-1)/2$. Since $d_B(0,1)$ is odd, $Q_B(0)$ contains the pair $1x$. Hence the root path has the labels $x,1,0$ in this order.

The label $x-1\ge3$ is a neighbour of $x$ on $A$ and does not belong to the root path. By \Cref{sg:union} it lies on a circuit of $Q_A(x)\cup Q_B(0)$, and there is a signing $\sigma$ as in \Cref{sg:union} with $\sigma(x-1)=-1$. The neighbours of $0$ on $B$ are $2$ and $3$. They form a pair of $Q_A(x)$, so they have opposite signs, and one of them is negative. By \Cref{sg:tworoot} the graph $G$ has a balanced signing, which is impossible in a counterexample.

\subhd{The case of odd $x$} Suppose that $x$ is odd. We use the label path
\[
k,\,2,\,3,\,0,\,1,\,x
\]
with the rim edges $B_kB_2$, $A_2A_3$, $B_3B_0$, $A_0A_1$ and $B_1B_x$. The six labels are distinct, and the edges lie alternately on $B$ and on $A$. Let $M$ be the matching of this label path. Its exposed vertices are $A_k$ and $A_x$.

We define a signing $s$ as follows. On $A$ put $s(A_0)=s(A_1)=+1$, and let the signs alternate along the path $A-A_0A_1$. This is possible since $n$ is odd. For $1\le i\le n-1$ the sign of $A_i$ is $+1$ if $i$ is odd and $-1$ if $i$ is even. In particular,
\[
s(A_0)=s(A_1)=s(A_3)=s(A_x)=+1,\qquad s(A_2)=s(A_k)=-1 .
\]
On $B$ put
\[
s(B_3)=s(B_0)=s(B_1)=s(B_x)=-1,\qquad s(B_2)=s(B_k)=+1 .
\]
The edges of $B$ outside $M$ are $B_0B_2$, the edges of the path from $B_k$ to $B_1$ in the direction of $B$, and the edges of the path from $B_x$ to $B_3$ in the direction of $B$. The two ends of $B_0B_2$ have opposite signs. The path from $B_k$ to $B_1$ has length $l-3$, which is odd, and its ends have opposite signs. The path from $B_x$ to $B_3$ has length $n-(l+1)$, which is even, and its ends have the same sign. Hence the signs on $B$ can be completed so that they alternate along these two paths. The displayed values show that the two vertices over each of the labels $k,2,3,0,1,x$ have opposite signs. Thus $(M,s)$ is an alternating pair given by the label path. The negative exposed vertex is $A_k$, and the positive exposed vertex is $A_x$.

Since $G$ is a counterexample and $s(V(G))=0$, there is a set $U$ with $s(U)>0$ that violates $s$. The lifted path, traversed from $A_k$ to $A_x$, is
\[
A_k,\,B_k,\,B_2,\,A_2,\,A_3,\,B_3,\,B_0,\,A_0,\,A_1,\,B_1,\,B_x,\,A_x .
\]
By \Cref{sg:path} exactly one of its edges belongs to $\cut{U}$, and this edge is the spoke of one of the labels $2,3,0,1$. We exclude the first three.
\begin{itemize}
\item If it is the spoke of $2$, then $B_2\in U$ and $A_2,B_0\notin U$. The edges $B_2A_2$ and $B_2B_0$ of $\cut{U}$ share the vertex $B_2$, contrary to \Cref{pre:fivecut}(i).
\item If it is the spoke of $3$, then $A_2\in U$ and $A_1\notin U$. Hence $A_2A_1$ is an edge of $\cut{U}$ whose end in $U$ is negative, contrary to \Cref{sg:violating}(iii).
\item If it is the spoke of $0$, then its end reached first is $B_0$, which is negative. This contradicts \Cref{sg:path}.
\end{itemize}
Hence the spoke of $1$ belongs to $\cut{U}$, and $1$ is the only label split by $U$. The vertices of the lifted path from $A_k$ to $A_1$ lie in $U$, and $B_1,B_x,A_x$ do not.

\subhd{The intervals of $U$} Let $I$ be the set of labels that are full in $U$, and let $N=L\setminus(I\cup\{1\})$ be the set of labels that are full in $V(G)\setminus U$. Then $0,2,3,k\in I$ and $x\in N$. By \Cref{pre:fivecut}(iii) and $A_1\in U$, the set $U$ induces on $A$ a path with label set $I\cup\{1\}$ and on $B$ a path with label set $I$. The ends of both paths are incident with edges of $\cut{U}$, so they are positive by \Cref{sg:violating}(iii).

The path on $A$ contains $A_0,A_1,A_2,A_3$. Suppose that it contains $p$ vertices before $A_0$ and $q$ vertices after $A_3$, so that its labels are
\[
n-p,\ldots,n-1,\ 0,\,1,\,2,\,3,\ 4,\ldots,3+q .
\]
The signs alternate from $A_0$ backwards to the first vertex and from $A_3$ forwards to the last vertex. Since $A_0$, $A_3$ and both ends are positive, $p$ and $q$ are even. Hence $\abs{I}+1=4+p+q$ is even, and $\abs{N}=n-(\abs{I}+1)$ is odd.

The path on $B$ contains $B_3,B_0,B_2,B_k$, which are consecutive on $B$, and it contains neither $B_1$ nor $B_x$. The signs therefore alternate from $B_3$ backwards to its first vertex and from $B_k$ forwards to its last vertex. Since $B_3$ is negative and the first vertex is positive, the distance between them is odd, and the distance from the first vertex to $B_0$ is even. Since $B_k$ and the last vertex are positive, the distance between them is even, and the distance from $B_0$ to the last vertex is even as well.

\subhd{The second pair of roots} Let $w=4+q$ be the label following the last label of the path on $A$. It belongs to $N$. We use the two-root test with the root $w$ on $A$ and the root $0$ on $B$. In the forward order of $A$ the label $w$ is followed first by the remaining $\abs{N}-1$ labels of $N$ and then by the labels of $I\cup\{1\}$ in the order displayed above. Since $\abs{N}-1$ and $p$ are even, $Q_A(w)$ pairs the labels of $N\setminus\{w\}$ among themselves and the labels of $I\cup\{1\}$ among themselves, and it contains the pairs $01$ and $23$. It follows that $Q_A(w)$ pairs the labels of $I\setminus\{0\}$ among themselves.

The matching $Q_B(0)$ pairs consecutive labels beginning with the successor $2$ of $0$ and ending with the predecessor $3$ of $0$. The labels of $I$ after $0$ on $B$ are even in number, and so are those before $0$, by the parities of the two distances found above. Hence $Q_B(0)$ also pairs the labels of $I\setminus\{0\}$ among themselves. Since neither $w$ nor $0$ belongs to $I\setminus\{0\}$, this set is the vertex set of a union of circuits of $Q_A(w)\cup Q_B(0)$, and it is disjoint from the root path.

The predecessor $3+q$ of $w$ on $A$ belongs to $I\setminus\{0\}$. By \Cref{sg:union} there is a signing $\sigma$ as in that lemma with $\sigma(3+q)=-1$. The neighbours $2$ and $3$ of $0$ on $B$ form a pair of $Q_A(w)$, so one of them is negative. By \Cref{sg:tworoot} the graph $G$ has a balanced signing, which is impossible in a counterexample. This contradiction completes the proof.
\end{proof}

\subhd{The smallest shore}
A set $Z$ of vertices of a cubic graph satisfies
$\abs Z\equiv\abs{\cut Z}\pmod2$, so both shores of a cyclic cut with five
edges have odd order. By \Cref{ac:seven} neither of them has seven
vertices in a counterexample. Hence both shores of a substantial cut of a
counterexample have at least nine vertices. Every counterexample $G$ has a
substantial cut. Indeed, \citep[Theorem~1.4]{U26a} gives an alternating
pair $(M,s)$ of $G$, the signing $s$ is not balanced, and the cut of a set
that violates $s$ is substantial by \Cref{sg:substantial}. We say that a
cut $\cut Z$ \emph{splits} a set $X$ of vertices if both $X\cap Z$ and
$X\setminus Z$ are non-empty. The next definition fixes the set $X$ for
the rest of the proof of \Cref{thm:cyc5}.

\Needspace{5\baselineskip}
\begin{definition}\label{loc:region}
Let $G$ be a counterexample. We fix a shore $X$ with the smallest number
of vertices among all shores of all substantial cuts of $G$, and we write
$Y=V(G)\setminus X$. The set of labels that are full in $X$ is denoted by
$I$, and the split label of the cut $\cut X$ is denoted by $t$.
\end{definition}

By \Cref{pre:fivecut} the set $X$ induces a path on each rim. One of these
paths has the label set $I$ and the other has the label set
$I\cup\set t$. Since $\abs X=2\abs I+1\ge9$, we have $\abs I\ge4$. The
next lemma is the property for which $X$ was chosen.

\Needspace{5\baselineskip}
\begin{lemma}\label{loc:nosplit}
Let $G$ be a counterexample, and let $X$ be as in \Cref{loc:region}. Then no substantial cut of $G$ splits $X$.
\end{lemma}

\begin{proof}
Suppose that $\cut Z$ is a substantial cut that splits $X$. We write $\overline{X}$ and $\overline{Z}$ for the complements of $X$ and $Z$ in $V(G)$. The sets $X\cap Z$ and $X\cap\overline Z$ are non-empty. If $\overline X\cap Z$ were empty, then $Z$ would be a proper subset of $X$, and $Z$ would be a shore of a substantial cut with fewer vertices than $X$. This contradicts the choice of $X$. If $\overline X\cap\overline Z$ were empty, then $\overline Z$ would be a proper subset of $X$, with the same contradiction. Hence all four corners
\[
 X\cap Z,\qquad X\cap\overline Z,\qquad\overline X\cap Z,\qquad\overline X\cap\overline Z
\]
are non-empty.

The sets $X$, $\overline X$, $Z$ and $\overline Z$ have odd order, and each of them is the union of two corners. Hence exactly one of the corners $X\cap Z$ and $X\cap\overline Z$ is odd, and a corner has the same parity as the opposite corner. The hypotheses do not change when $Z$ is replaced by $\overline Z$, so we may assume that $C_1=X\cap Z$ and $C_4=\overline X\cap\overline Z$ have odd order and that $C_2=X\cap\overline Z$ and $C_3=\overline X\cap Z$ have even order.

Every vertex $v$ has a neighbour in its own corner. By \Cref{pre:fivecut}(i) no two edges of $\cut X$ share a vertex, and the same holds for $\cut Z$. Hence at most one of the three edges at $v$ belongs to $\cut X$ and at most one belongs to $\cut Z$. The third edge at $v$ belongs to neither cut, so it joins $v$ to a vertex of the same corner. Consequently every component of the subgraph induced by a corner has at least two vertices.

We next bound the boundaries of the corners. Let $C_i$ be a corner. Then $\abs{\cut{C_i}}\equiv\abs{C_i}\pmod2$. If $C_i$ induces a forest with $m$ vertices and $r$ components, then $m\ge2r$, and $\abs{\cut{C_i}}=m+2r\ge4$ by \Cref{pre:forest}. Equality holds only for $r=1$ and $m=2$, which means that $C_i$ consists of two adjacent vertices. If $C_i$ induces a subgraph with a circuit, then its complement contains $X$ or $\overline X$, and both of these induce subgraphs with circuits because $\cut X$ is a cyclic cut. In this case $\cut{C_i}$ is a cyclic cut, and $\abs{\cut{C_i}}\ge5$ because $G$ is cyclically $5$-edge-connected. Taking the parity into account, we obtain
\[
 \abs{\cut{C_1}}\ge5,\qquad\abs{\cut{C_4}}\ge5,\qquad\abs{\cut{C_2}}\ge4,\qquad\abs{\cut{C_3}}\ge4,
\]
where the last two numbers are even, and where a value four for $C_2$ or $C_3$ occurs only for a pair of adjacent vertices.

We apply the submodular inequality \eqref{eq:submod} to the pair $X,Z$ and to the pair $X,\overline Z$. Since $\cut{X\cup Z}=\cut{C_4}$ and $\cut{X\cup\overline Z}=\cut{C_3}$, this gives
\begin{align*}
 \abs{\cut{C_1}}+\abs{\cut{C_4}}&\le\abs{\cut X}+\abs{\cut Z}=10,\\
 \abs{\cut{C_2}}+\abs{\cut{C_3}}&\le\abs{\cut X}+\abs{\cut{\overline Z}}=10 .
\end{align*}
The first inequality gives $\abs{\cut{C_1}}=\abs{\cut{C_4}}=5$. In the second inequality both summands are even and at least four, and they are not both at least six. Hence one of $C_2$ and $C_3$ has a boundary of four edges and consists of two adjacent vertices.

If $\abs{C_2}=2$, then $X=C_1\cup C_2$ and $\abs{C_1}=\abs X-2$. If $\abs{C_3}=2$, then $Z=C_1\cup C_3$ and $\abs{C_1}=\abs Z-2$. The shores $X$ and $Z$ of substantial cuts have at least nine vertices, so $\abs{C_1}\ge7$ in both cases. If $C_1$ induced a forest, then \Cref{pre:forest} would give $\abs{\cut{C_1}}\ge7+2=9$, which is false. Hence $C_1$ induces a subgraph with a circuit. Its complement contains $\overline X$, which has at least nine vertices and induces a subgraph with a circuit. Therefore $\cut{C_1}$ is a cyclic cut with five edges both of whose shores have more than five vertices. It is a substantial cut, and its shore $C_1$ is a proper subset of $X$ because $C_2$ is non-empty. This contradicts the choice of $X$.
\end{proof}

The second consequence of the choice of $X$ concerns the five vertices of
$X$ that are incident with edges of $\cut X$. The next lemma shows that
they are far apart.

\Needspace{5\baselineskip}
\begin{lemma}\label{loc:terminals}
Let $G$ be a counterexample, and let $X$ be as in \Cref{loc:region}. Then
no two of the five vertices of $X$ that are incident with edges of
$\cut X$ are adjacent.
\end{lemma}

\begin{proof}
By \Cref{pre:fivecut}(i) each of these five vertices is incident with
exactly one edge of $\cut X$. Suppose that two of them, $v$ and $w$, are
adjacent, and put $X'=X\setminus\set{v,w}$. Each of $v$ and $w$ has exactly
one neighbour in $X'$, so $\abs{\cut{X'}}=5-2+2=5$, and
$\abs{X'}=\abs X-2\ge7$. A set of at least seven vertices that induces a
forest is left by at least nine edges by \Cref{pre:forest}, so $X'$
induces a subgraph with a circuit. Its complement contains $Y$ and induces
a subgraph with a circuit as well. Hence $\cut{X'}$ is a cyclic cut with
five edges both of whose shores have more than five vertices, and its
shore $X'$ has fewer vertices than $X$. This contradicts the choice of
$X$.
\end{proof}

The absence of substantial cuts that split $X$ determines the behaviour of the labels that are full in $X$. The next lemma states that they are inactive and that the parity rule holds with the same parities at all of them.

\Needspace{5\baselineskip}
\begin{lemma}\label{loc:inactive}
Let $G$ be a counterexample, let $X$ and $I$ be as in \Cref{loc:region}, and let both rims be directed. Then the following hold.
\begin{enumerate}
\item Every label in $I$ is inactive.
\item The forward distances on $B$ of all edges of $A$ that have at least one end in $I$ have the same parity. The forward distances on $A$ of all edges of $B$ that have at least one end in $I$ have the same parity, and this parity is different from the first one.
\item Reversing the direction of one rim changes both parities in (ii). Hence the direction of one rim can be chosen so that the edges of $A$ incident with $I$ have odd forward distance on $B$ and the edges of $B$ incident with $I$ have even forward distance on $A$, and it can also be chosen so that the edges of $A$ incident with $I$ have even forward distance on $B$ and the edges of $B$ incident with $I$ have odd forward distance on $A$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Suppose that a label $u\in I$ is active, and consider the alternating pair given by an admissible choice at $u$. By \Cref{ac:blocked} there is a set $Z$ of positive sum that violates its signing. By the same lemma the cut $\cut Z$ is a cyclic cut with five edges, it splits the label $u$, and the orders of its shores are congruent to $3$ modulo $4$. Hence no shore has five vertices, and $\cut Z$ is a substantial cut. Both $A_u$ and $B_u$ lie in $X$, and exactly one of them lies in $Z$, so $\cut Z$ splits $X$. This contradicts \Cref{loc:nosplit}.

(ii) By (i) and \Cref{ac:parity}, at every label $u\in I$ the two edges of $A$ have forward distances on $B$ of the same parity $\epsilon_A(u)$, the two edges of $B$ have forward distances on $A$ of the same parity $\epsilon_B(u)$, and $\epsilon_A(u)\ne\epsilon_B(u)$. If two labels $u,v\in I$ are consecutive on the rim $A$, then the edge $uv$ of $A$ has only one forward distance on $B$, and its parity is equal to both $\epsilon_A(u)$ and $\epsilon_A(v)$. Hence $\epsilon_A(u)=\epsilon_A(v)$, and therefore $\epsilon_B(u)=\epsilon_B(v)$ as well. The same conclusion holds for two labels of $I$ that are consecutive on $B$. One of the two rims contains a path with the label set $I$ by \Cref{pre:fivecut}(iii). Hence all labels of $I$ are connected by steps between consecutive labels of $I$ on one rim, so $\epsilon_A$ and $\epsilon_B$ are constant on $I$. Every edge considered in (ii) has an end in $I$, so its parity is the constant value of $\epsilon_A$ or $\epsilon_B$.

(iii) Suppose that the direction of $B$ is reversed. For an edge of $A$ directed from $u$ to $v$ the forward distance on $B$ changes from $d_B(u,v)$ to $d_B(v,u)=n-d_B(u,v)$. An edge of $B$ directed from $u$ to $v$ is now directed from $v$ to $u$, and its forward distance on $A$ changes from $d_A(u,v)$ to $d_A(v,u)=n-d_A(u,v)$. Since $n$ is odd, all these parities change. The argument for the rim $A$ is the same.
\end{proof}

All signings of the later sections belong to alternating pairs, and the
last lemma of this section states the two conditions under which we use
them.

\Needspace{5\baselineskip}
\begin{lemma}\label{loc:safe}
Let $G$ be a counterexample, let $X$ and $Y$ be as in \Cref{loc:region},
and let $(M,s)$ be an alternating pair of $G$. Then neither of the
following two conditions holds.
\begin{enumerate}
\item Each of the two exposed vertices of $M$ lies in $X$, or is adjacent
to a vertex of $X$, or is joined by a spoke to a vertex that $M$ matches
with a vertex of $X$.
\item No spoke with both ends in $Y$ belongs to $M$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $G$ is a counterexample, some set $U$ violates $s$. By
\Cref{sg:ineq} we have $s(V(G))=0$, so the complement of $U$ violates $s$
as well, and we may assume that $s(U)>0$. By \Cref{sg:substantial} the cut
$\cut U$ is substantial, and by \Cref{loc:nosplit} it does not split $X$.
Hence $X$ is contained in one of the two shores of $\cut U$.

Suppose that (i) holds. By \Cref{sg:violating}(iii) and (iv) the cut
$\cut U$ contains no edge of $M$ and no edge incident with an exposed
vertex. Let $h$ be an exposed vertex. If $h\in X$, then $h$ lies in the
shore that contains $X$. If $h$ is adjacent to a vertex $x\in X$, then
the edge $hx$ is not in the cut, so $h$ lies in the same shore as $x$. If
the spoke at $h$ ends at a vertex $h'$ and $M$ contains an edge $h'x$ with
$x\in X$, then neither the spoke $hh'$ nor the edge $h'x$ is in the cut,
and again $h$ lies in the same shore as $x$. Thus both exposed vertices
lie in the shore that contains $X$. This contradicts
\Cref{sg:violating}(ii).

Suppose that (ii) holds, and let $W$ be the shore of $\cut U$ that is
disjoint from $X$. Then $W\subseteq Y$ and $\abs{s(W)}=3$. By
\Cref{pre:fivecut} exactly one label is split by $W$. For every other
label with a vertex in $W$ both vertices over it lie in $W$, hence in $Y$.
Its spoke is therefore not in $M$, and its two vertices have opposite
signs. It follows that $\abs{s(W)}\le1$, a contradiction.
\end{proof}

\section{Colourings at the five exits}\label{sec:pal}

Throughout \Cref{sec:pal,sec:table,sec:slide,sec:tri,sec:sq} the graph $G$
is a counterexample, and $X$, $Y$, $I$ and $t$ are as in \Cref{loc:region}.
We put $k=\abs I$, and we let $J\in\set{0,1}$ be the residue of $k$
modulo~$2$. Recall that $n$ is odd and that $k\ge4$. In this section we
describe the position of $X$ in $G$ by a small number of parities, and we
introduce the objects on the two shores from which signings of $G$ are
assembled.

\subhd{The frame}
By \Cref{pre:fivecut} the set $X$ induces a path on each rim, one with $k$
and one with $k+1$ vertices. We name the rims so that the path on $A$ has an
odd number of vertices, and we call $A$ \emph{row~$0$} and $B$
\emph{row~$1$}. For $z\in\set{0,1}$ we write $X_z$ and $Y_z$ for the paths
induced by $X$ and by $Y$ on row~$z$. Thus $\abs{X_0}$ is odd and
$\abs{X_1}$ is even, and since $n$ is odd, $\abs{Y_0}$ is even and
$\abs{Y_1}$ is odd. The vertices over the split label $t$ are denoted by
$t_X\in X$ and $t_Y\in Y$. The path with $k+1$ vertices is the one that
contains $t_X$. It is $X_0$ if $k$ is even and $X_1$ if $k$ is odd, so
$t_X$ lies on row~$J$ and $t_Y$ lies on row~$1-J$.

By \Cref{loc:inactive}(iii) we can direct the two rows so that
\begin{equation}\label{eq:step}
\begin{minipage}{0.86\linewidth}
every edge of row~$z$ with at least one end over a label of $I$ has a
forward distance of parity $1-z$ on row~$1-z$, for $z=0$ and $z=1$.
\end{minipage}
\end{equation}
If both rows are reversed, then each edge is traversed in the opposite
direction and each forward distance is measured in the opposite direction,
so the forward distances of all edges are unchanged. By
\Cref{loc:inactive}(iii) the reversal of a single row destroys
\eqref{eq:step}. Hence exactly two pairs of directions satisfy
\eqref{eq:step}, and each of them is obtained from the other by reversing
both rows. A pair of directions with \eqref{eq:step} is called a
\emph{frame}. Until the end of \Cref{sec:sq} a frame is fixed, and it is
specified further in \Cref{sec:table}.

In a frame the vertices of each row are numbered $0,1,\dots,n-1$ in the
forward direction, beginning with the first vertex of the path $X_z$. The
number of a vertex $v$ is its \emph{position} $\pos(v)$. Thus $X_z$ consists
of the vertices at the positions $0,1,\dots,\abs{X_z}-1$ of row~$z$, and
$Y_z$ consists of the remaining ones. Suppose that $v$ is the successor of
$u$ on row~$z$, that the label of $u$ or the label of $v$ lies in $I$, and
that $u'$ and $v'$ are the vertices of row~$1-z$ with the labels of $u$ and
of $v$. The forward distance of the edge $uv$ on row~$1-z$ is
$\pos(v')-\pos(u')$ if this number is positive and $\pos(v')-\pos(u')+n$
otherwise. Since $n$ is odd, \eqref{eq:step} takes the form
\begin{equation}\label{eq:wrap}
  \pos(v')\equiv\pos(u')+(1-z)+\omega\pmod2,
  \qquad\omega=\begin{cases}1&\text{if }\pos(v')<\pos(u'),\\0&\text{otherwise.}\end{cases}
\end{equation}

\subhd{Exits and terminals}
The five edges of $\cut X$ are called \emph{exits}. Exit~$0$ is the edge of
row~$0$ that ends at the first vertex of $X_0$, and exit~$1$ is the edge of
row~$0$ that begins at the last vertex of $X_0$. Exits $2$ and $3$ are
defined in the same way for row~$1$, and exit~$4$ is the spoke of $t$. For
$0\le i\le4$ the ends of exit~$i$ are denoted by $x_i\in X$ and $y_i\in Y$,
and these ten vertices are the \emph{terminals}. In particular $x_4=t_X$ and
$y_4=t_Y$. By \Cref{pre:fivecut}(i) the ten terminals are distinct. The
positions of the terminals on the rows are
\begin{equation}\label{eq:termpos}
\begin{gathered}
 \pos(x_0)=\pos(x_2)=0,\qquad\pos(x_1)=\abs{X_0}-1,\qquad\pos(x_3)=\abs{X_1}-1,\\
 \pos(y_1)=\abs{X_0},\qquad\pos(y_3)=\abs{X_1},\qquad\pos(y_0)=\pos(y_2)=n-1 .
\end{gathered}
\end{equation}
Thus $x_0$, $x_1$, $x_2$, $y_0$, $y_2$ and $y_3$ have even positions and
$x_3$ and $y_1$ have odd positions.

For $i\le3$ the terminal $x_i$ is different from $t_X$, so its label lies in
$I$, and the other vertex with this label lies in $X$ on the other row. We
call it the \emph{mate} of $x_i$ and denote it by $x_i'$. By
\Cref{loc:terminals} no two of the terminals $x_0,\dots,x_4$ are adjacent.
Hence the labels of $x_0,x_1,x_2,x_3$ are distinct, no mate $x_i'$ is a
terminal, and $t_X$ is not adjacent to an end of the path that contains it.
In the same way the label of $y_i$ is different from $t$ for $i\le3$, and
the \emph{mate} $y_i'$ of $y_i$ is the other vertex with this label, which
lies in $Y$. For the shore $Y$ we have no analogue of \Cref{loc:terminals},
and a mate $y_i'$ may be one of the terminals $y_0,\dots,y_3$.

\Needspace{12\baselineskip}
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth, every node/.style={font=\small}]
\fill[ink!5,rounded corners=5pt](-.22,-.38)rectangle(5.42,1.54);
\fill[accent!5,rounded corners=5pt](6.48,-.38)rectangle(10.47,1.54);
\foreach \y/\a/\b in {1.15/0/1,0/2/3}{
 \draw[ink,very thick,->] (0,\y)--(2.35,\y);
 \draw[ink,very thick](2.35,\y)--(5.2,\y);
 \draw[accent,very thick,->] (6.7,\y)--(8.7,\y);
 \draw[accent,very thick](8.7,\y)--(10.25,\y);
 \draw[thin](-.54,\y)--(0,\y) (5.2,\y)--(5.74,\y) (6.16,\y)--(6.7,\y) (10.25,\y)--(10.79,\y);
 \node[left] at (-.53,\y){$\a$};
 \node[right]at(10.8,\y){$\a$};
 \node at (5.95,\y){$\b$};
 \foreach \x in {0,5.2,6.7,10.25}\fill(\x,\y)circle(1.7pt);
}
\node[ink] at (2.6,.57){$X$};
\node[accent] at (8.47,.57){$Y$};
\draw[black,thick,densely dashed] (3.85,0)--(3.85,.58)--(7.39,.58)--(7.39,1.15);
\fill (3.85,0)circle(1.7pt) (7.39,1.15)circle(1.7pt);
\node[fill=white,inner sep=1.5pt] at(5.95,.58){$4$};
\node[above]at (7.39,1.15){$t_Y$};
\node[below]at(3.85,0){$t_X$};
\end{tikzpicture}
\end{center}
\figtext{\textbf{The two shores and the five exits for $J=1$.} The upper
row is row~$0$ and the lower row is row~$1$, both directed from left to
right. The dashed line is exit~$4$. The spokes with both ends in one shore
are not drawn.}

\subhd{Patterns}
A signing of $G$ of the kind used in \Cref{sec:pre} is assembled from two
pieces, one on each shore. The next definition describes such a piece.

\Needspace{5\baselineskip}
\begin{definition}\label{pal:pattern}
Let $Z$ be one of the shores $X$ and $Y$. A \emph{pattern} on $Z$ is a pair
$(K,s)$ with the following properties. The set $K$ consists of edges with
both ends in $Z$ and of exits, and every vertex of $Z$ is incident with at
least two edges of $K$. The function $s\colon Z\to\set{+1,-1}$ satisfies
$s(v)=-s(w)$ for every edge $vw$ of $K$ with both ends in $Z$. The edges of
$K$ are the \emph{retained} edges of the pattern. A vertex of $Z$ that is
incident with three retained edges is a \emph{hole}, and a pattern without
holes is \emph{hole-free}. For a retained exit~$i$, the value of $s$ at the
terminal of exit~$i$ in $Z$ is the \emph{sign of the pattern at exit~$i$}.
\end{definition}

If $(K,s)$ is a pattern, then so is $(K,-s)$. Every vertex of $Z$ is
incident with at most one edge that is not retained. Let exit~$i$ be not
retained in a pattern $(K,s)$ on $Z$. Then the terminal of exit~$i$ in $Z$
is incident with exactly two retained edges. If we add exit~$i$ to $K$, we
obtain a pattern with the same signs in which this terminal is a hole, and
the other holes are unchanged. We say that the new pattern is obtained by
\emph{releasing} exit~$i$. Conversely, if the terminal of a retained
exit~$i$ is a hole, then removing exit~$i$ from $K$ gives a pattern in which
this terminal is not a hole.

In a hole-free pattern every vertex of $Z$ is incident with exactly two
retained edges. The retained edges therefore form circuits in $Z$ and paths
in $Z$ whose first and last edges are retained exits. We call them the
circuits and the paths of the pattern, and the \emph{order} of a path is the
number of its vertices in $Z$. The signs alternate along the circuits and
along the paths. Hence every circuit has even length. A path of odd order
has the same sign at its two exits, and a path of even order has opposite
signs at its two exits. The number of retained exits is twice the number of
paths.

Two patterns $(K_X,s_X)$ on $X$ and $(K_Y,s_Y)$ on $Y$ \emph{fit} if the
same exits are retained in both and there is $\epsilon\in\set{+1,-1}$ with
$s_Y(y_i)=\epsilon\,s_X(x_i)$ for every retained exit~$i$. A hole $h$ of a
pattern on $Y$ is \emph{near $X$} if $h$ is a terminal, or if the spoke at
$h$ joins $h$ to a terminal $y_i$ of an exit~$i$ that is not retained. A
pattern on $Y$ is \emph{safe} if each of its holes is near $X$, or if it
retains every spoke with both ends in $Y$. In particular a hole-free pattern
on $Y$ is safe. The next lemma is the form in which \Cref{loc:safe} is used
from now on.

\Needspace{5\baselineskip}
\begin{lemma}\label{pal:glue}
There do not exist a pattern on $X$ and a safe pattern on $Y$ that fit and
have at most two holes in total.
\end{lemma}

\begin{proof}
Let $(K_X,s_X)$ and $(K_Y,s_Y)$ be patterns on $X$ and on $Y$ that fit and
have at most two holes in total. Replacing $s_Y$ by $-s_Y$ if necessary, we
may assume that $s_Y(y_i)=-s_X(x_i)$ for every retained exit~$i$. Let $M$ be
the set of the edges of $G$ outside $K_X\cup K_Y$, and let $s$ be the
signing of $G$ that agrees with $s_X$ on $X$ and with $s_Y$ on $Y$. An exit
belongs to $M$ if and only if it is retained in neither pattern, because
the same exits are retained in both. Every vertex is incident with at most
one edge of $M$, so $M$ is a matching, and the vertices not covered by $M$
are the holes of the two patterns. The signing $s$ changes sign along every
edge outside $M$. For edges inside a shore this is part of
\Cref{pal:pattern}, and for a retained exit it holds by the choice of the
sign of $s_Y$.

The number of vertices of $G$ is even, so the number of holes is $0$ or
$2$. If there is no hole, then $M$ is a perfect matching, and the edges
outside $M$ form circuits along which $s$ alternates. These circuits have
even length. Colouring their edges alternately with two colours and the
edges of $M$ with a third colour gives a $3$-edge-colouring of $G$, which
contradicts \Cref{pre:odd}. Hence there are exactly two holes, and $(M,s)$
is an alternating pair of $G$ whose exposed vertices are the two holes.

By \Cref{loc:safe} neither of the conditions (i) and (ii) of that lemma
holds for $(M,s)$. A vertex of $Y$ that is adjacent to a vertex of $X$ is a
terminal. A vertex of $Y$ that $M$ matches with a vertex of $X$ is a
terminal $y_i$ of an exit~$i$ in $M$, which is an exit that is not retained.
Since condition (i) fails, some exposed vertex lies in $Y$ and is not near
$X$. Since condition (ii) fails, some spoke with both ends in $Y$ belongs to
$M$ and is therefore not retained. Thus $(K_Y,s_Y)$ is not safe.
\end{proof}

\subhd{Colourings and palettes}
Let $Z$ be one of the two shores. A \emph{colouring} of $Z$ assigns one of
three colours to every edge with both ends in $Z$ and to every exit in such
a way that the three edges at every vertex of $Z$ receive different
colours. In a colouring of $Z$ the edges of each colour cover every vertex
of $Z$ exactly once. An edge inside $Z$ covers two vertices and an exit
covers one. Since $\abs Z$ is odd, each colour occurs on an odd number of
exits. Hence one colour occurs on three exits and each of the other two
colours on one exit. The first colour is the \emph{majority colour}, and
the two exits that carry the other two colours form the \emph{pair} of the
colouring. We write $ij$ for the pair $\set{i,j}$. The \emph{palette} of $Z$
is the set of the pairs of all colourings of $Z$. We denote the palette of
$Y$ by $P$ and the palette of $X$ by $Q$, and we regard both as graphs on
the vertex set $\set{0,1,2,3,4}$. For a palette $T$ and an exit~$i$ we write
$N_T(i)$ for the set of the exits $j$ with $ij\in T$. The first lemma on
palettes records four pairs that are always present.

\Needspace{5\baselineskip}
\begin{lemma}\label{pal:base}
We have $04,14\in Q$ and $24,34\in P$, and the palettes $P$ and $Q$ are
disjoint.
\end{lemma}

\begin{proof}
Suppose that $ij\in P\cap Q$. Take colourings of $X$ and of $Y$ with the
pair $ij$, and permute the colours on $Y$ so that the two colourings agree
on the exits $i$ and $j$. Then they agree on the other three exits as well,
which carry the third colour in both. Together they form a
$3$-edge-colouring of $G$, which contradicts \Cref{pre:odd}.

In $X$ we give the third colour to all spokes with both ends in $X$ and to
exit~$4$. On each row we colour the edges of the path $X_z$ and the two
exits at its ends alternately with the first two colours. These are
$\abs{X_z}+1$ edges, so the two exits of row~$0$ receive different colours
and the two exits of row~$1$ receive the same colour, say $c$. The result
is a colouring of $X$. Its majority colour is $c$, and its pair consists of
exit~$4$ and of the exit of row~$0$ that does not have the colour $c$.
Since we may start the alternation on row~$0$ with either colour, both $04$
and $14$ belong to $Q$. The same construction in $Y$, where $\abs{Y_0}$ is
even and $\abs{Y_1}$ is odd, gives $24,34\in P$.
\end{proof}

A colouring of a shore gives two kinds of hole-free patterns. The next
lemma describes them.

\Needspace{5\baselineskip}
\begin{lemma}\label{pal:fromcol}
Let $Z$ be one of the two shores, let $T$ be its palette, and let $ij\in T$.
\begin{enumerate}
\item There is a hole-free pattern on $Z$ in which exactly the exits $i$ and
$j$ are retained. It has the same sign at these two exits.
\item There is an exit $z\in N_T(i)$ different from $j$ with the following
property. Let $u$ and $u'$ be the two exits different from $i$, $j$ and
$z$. For every choice of $\epsilon,\delta\in\set{+1,-1}$ there is a
hole-free pattern on $Z$ in which exactly the four exits different from $i$
are retained and which has the sign $\epsilon$ at $j$ and at $z$, the sign
$\delta$ at $u$ and the sign $-\delta$ at $u'$.
\end{enumerate}
In particular no vertex of the graph $T$ has degree one.
\end{lemma}

\begin{proof}
Let $\varphi$ be a colouring of $Z$ with the pair $ij$. Let $\alpha$ and
$\beta$ be the colours of the exits $i$ and $j$, and let $\gamma$ be the
majority colour.

(i) Let $K$ be the set of the edges of colour $\alpha$ or $\beta$. Every
vertex of $Z$ is incident with exactly two edges of $K$, and the only exits
in $K$ are $i$ and $j$. Hence the edges of $K$ form circuits and one path
that begins with exit~$i$ and ends with exit~$j$. The two colours alternate
along the circuits and along the path. The circuits therefore have even
length, and there is a function $s$ that changes sign along every edge of
$K$ inside $Z$. The pair $(K,s)$ is a hole-free pattern. The first and the
last edge of its path have different colours, so the path has an even
number of edges and an odd order, and $s$ has the same value at its two
terminals.

(ii) Let $K$ be the set of the edges of colour $\beta$ or $\gamma$. As
before, the edges of $K$ form circuits of even length and paths, and the
exits in $K$ are the four exits different from $i$. The path that begins
with exit~$j$, of colour $\beta$, ends with an exit~$z$ of colour $\gamma$.
It has an even number of edges and an odd order. The other path joins the
two remaining exits $u$ and $u'$, which both have the colour $\gamma$, and
it has an even order. A function $s$ that changes sign along every edge of
$K$ inside $Z$ can be chosen independently on the two paths. It has the
same value at the terminals of $j$ and $z$ and opposite values at the
terminals of $u$ and $u'$, which gives the four patterns. If we interchange
the colours $\beta$ and $\gamma$ along the path from exit~$j$ to exit~$z$,
we obtain a colouring of $Z$ in which exit~$z$ is the only exit of colour
$\beta$ and exit~$i$ is the only exit of colour $\alpha$. Hence $iz\in T$.
In particular $i$ has at least two neighbours in $T$ whenever it has one.
\end{proof}

Conversely, hole-free patterns give colourings. The next lemma states this
for patterns with two and with four retained exits.

\Needspace{5\baselineskip}
\begin{lemma}\label{pal:tocol}
Let $Z$ be one of the two shores, let $T$ be its palette, and let $(K,s)$ be
a hole-free pattern on $Z$.
\begin{enumerate}
\item If exactly the exits $i$ and $j$ are retained, then $ij\in T$.
\item If exactly the four exits different from $i$ are retained, then one
of the two paths of the pattern has odd order and the other has even
order. The two exits of the path of odd order both belong to $N_T(i)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Every vertex of $Z$ is incident with exactly one edge that is not retained.
We give the third colour to all these edges, including the exits that are
not retained. The retained edges form circuits of even length and paths,
and we colour the edges of each circuit and of each path alternately with
the first two colours. This is a colouring $\varphi$ of $Z$.

(i) The third colour occurs on three exits. Hence it is the majority
colour, and the pair of $\varphi$ is $ij$.

(ii) The third colour occurs on exit~$i$ only. Hence one of the first two
colours occurs on three of the four retained exits, and the other occurs
on a single exit~$j$, so that $ij\in T$. The path that contains exit~$j$
ends with an exit~$z$ of the other colour. This path has an even number of
edges and an odd order, and the other path joins two exits of the same
colour and has an even order. Interchanging the first two colours along the
path from $j$ to $z$ gives a colouring with the pair $iz$, so $iz\in T$.
\end{proof}

We use the following terms for the signs of a pattern. A pattern with three
retained exits is \emph{uniform} if its signs at these exits are equal.
Otherwise the exit whose sign differs from the other two is its
\emph{minority}. A pattern with four retained exits has the
\emph{minority}~$u$ if its sign at exit~$u$ differs from its signs at the
other three retained exits, which are equal. In this language
\Cref{pal:fromcol}(ii) provides, for $ij\in T$, an exit $z\in N_T(i)$
different from $j$ such that each of the two exits outside $\set{i,j,z}$ is
the minority of a hole-free pattern on $Z$ that retains the four exits
different from~$i$.

\section{The terminal calculation}\label{sec:table}

In this section we determine the palette $P$ of $Y$. The frame enters
through six parities. Let $a$, $b$, $c$ and $d$ be the residues modulo~$2$
of the positions of the mates $x_0'$, $x_1'$, $x_2'$ and $x_3'$, and let
$p$ and $r$ be the residues modulo~$2$ of $\pos(t_X)$ and $\pos(t_Y)$. The
mates $x_0'$ and $x_1'$ lie on row~$1$ and the mates $x_2'$ and $x_3'$ lie
on row~$0$. The result of the section is the following proposition.

\Needspace{5\baselineskip}
\begin{proposition}\label{tab:class}
The frame can be chosen so that one of the following two statements holds.
\begin{enumerate}
\item $J=0$, $p=1$, $r=0$ and $P=\set{23,24,34}$.
\item $J=1$, $p=r=0$, $(b,c,d)=(1,0,1)$ and $P=\set{02,03,24,34}$. Moreover
$\set{01,04,14}\subseteq Q$ and $N_Q(0)=\set{1,4}$.
\end{enumerate}
\end{proposition}

In case (i) the graph $P$ is a triangle and in case (ii) it is a circuit of
length four, and we speak of the \emph{triangle case} and of the
\emph{four-cycle case}. The proof of the proposition occupies the whole
section. Signs are written as bits, $0$ for $+1$ and $1$ for $-1$, and all
calculations with bits are modulo~$2$. For a statement $\mathcal S$ we write
$[\mathcal S]$ for the bit that is $1$ if $\mathcal S$ holds and $0$
otherwise. A triple $(J,p,r)$ and a quadruple $(a,b,c,d)$ are also written
as words such as \word{011} and \word{0100}. The first lemma restricts the
triple $(J,p,r)$.

\Needspace{5\baselineskip}
\begin{lemma}\label{tab:frame}
The frame can be chosen so that $(J,p,r)$ is one of the five triples
\word{001}, \word{010}, \word{011}, \word{100} and \word{110}.
\end{lemma}

\begin{proof}
Let $J=1$. Then $t_Y$ lies on row~$0$, and the path $X_0$ has $k$ vertices,
where $k$ is odd. If both rows are reversed, the new position of a vertex
of row~$0$ at the old position $j$ is congruent to $k-1-j$ modulo~$n$. For
$t_Y$ we have $j\ge k$, so its new position is $n+k-1-j$, and the parity of
its position changes because $n+k-1$ is odd. Hence one of the two frames
has $r=0$.

Let $J=0$, and suppose that $p=r=0$. Then $t_X$ lies on $X_0$, which
consists of the positions $0,\dots,k$ of row~$0$, and $t_Y$ lies on $Y_1$,
which consists of the positions $k,\dots,n-1$ of row~$1$. Here $k$ is even.
We apply the two-root test of \Cref{sg:tworoot} with both roots equal to
$t$. The perfect matching of the path $A-t_X$ pairs consecutive vertices
beginning with the successor of $t_X$. The path passes first through the
$k-\pos(t_X)$ vertices of $X_0$ after $t_X$, then through the $n-k-1$
vertices of $Y_0$, and then through the $\pos(t_X)$ vertices of $X_0$
before $t_X$. These three numbers are even. Hence every pair of $Q_A(t)$
consists of two labels of $I$ or of two labels outside $I\cup\set t$. The
path $B-t_Y$ passes through the $n-1-\pos(t_Y)$ vertices of $Y_1$ after
$t_Y$, then through the $k$ vertices of $X_1$, and then through the
$\pos(t_Y)-k$ vertices of $Y_1$ before $t_Y$. These numbers are even as
well, and every pair of $Q_B(t)$ has the same property. By \Cref{sg:union}
the label $t$ is an isolated vertex of the graph with edge set
$Q_A(t)\cup Q_B(t)$, and every other component is a circuit, which lies
inside $I$ or outside $I\cup\set t$. By \Cref{pre:fivecut}(iv), applied to
both shores, the neighbours of $t$ on $A$ belong to $I$, and the neighbours
of $t$ on $B$ do not. Let $x'$ be a neighbour of $t$ on $A$ and $y'$ a
neighbour of $t$ on $B$. They lie on different circuits, so by
\Cref{sg:union} there is a function $\sigma$ as in \Cref{sg:tworoot} with
$\sigma(x')=\sigma(y')=-1$. By \Cref{sg:tworoot} the graph $G$ has a
balanced signing, which is impossible in a counterexample. Hence
$(p,r)\ne(0,0)$ for $J=0$.
\end{proof}

From now on the frame is chosen as in \Cref{tab:frame}. For $J=1$ this
determines the frame, and for $J=0$ we choose one of the two frames.

\subhd{Signs along the rows}
For a bit $B$ let $\sigma_B$ be the function on $X$ whose bit at a vertex
$v$ is $\pos(v)$ if $v$ lies on row~$0$ and $\pos(v)+B$ if $v$ lies on
row~$1$. It changes sign along every edge of the paths $X_0$ and $X_1$. By
\eqref{eq:termpos} and the definition of the six parities, the bits of
$\sigma_B$ at the terminals and at the mates are
\begin{equation}\label{eq:words}
\begin{array}{c|ccccc|cccc}
 \text{vertex}&x_0&x_1&x_2&x_3&x_4&x_0'&x_1'&x_2'&x_3'\\ \hline
 \text{bit}&0&0&B&1+B&p+JB&a+B&b+B&c&d
\end{array}
\end{equation}
The first test uses colourings of $Y$ whose pair consists of two exits on
the rims.

\Needspace{5\baselineskip}
\begin{lemma}\label{tab:two}
The palette $P$ does not contain the pair $01$ if $c\ne d$, the pair $02$
if $(b,d)=(1,0)$, the pair $03$ if $(b,c)=(0,0)$, the pair $12$ if
$(a,d)=(1,0)$, and the pair $13$ if $(a,c)=(0,0)$.
\end{lemma}

\begin{proof}
Let $ij\in P$ with $i<j\le3$, and let $u$ and $u'$ be the other two exits
among $0,1,2,3$. Let $K$ consist of the edges of the paths $X_0$ and $X_1$,
of the exits $i$ and $j$, and of the spokes at $x_u$ and at $x_{u'}$. Every
vertex of $X$ is incident with at least two edges of $K$. The vertices
incident with three are the mates $x_u'$ and $x_{u'}'$, since these are not
terminals. The pair $(K,\sigma_B)$ is a pattern if and only if $\sigma_B$
changes sign along the two spokes in $K$. By \Cref{pal:fromcol}(i) there is
a hole-free pattern on $Y$ that retains exactly the exits $i$ and $j$ and
has equal signs at them. If $(K,\sigma_B)$ is a pattern with equal signs at
$i$ and $j$, then the two patterns fit and have two holes in total, which
contradicts \Cref{pal:glue}. Hence, for both values of $B$, the following
three conditions do not hold together: the bits at $x_i$ and $x_j$ are
equal, the bits at $x_u$ and $x_u'$ differ, and the bits at $x_{u'}$ and
$x_{u'}'$ differ.

We evaluate this with \eqref{eq:words}. For $ij=01$ the first condition
holds, and the other two read $B\ne c$ and $1+B\ne d$. They hold for $B=d$
if $c\ne d$. For $ij=02$ the first condition gives $B=0$, and the other two
read $b=1$ and $d=0$. For $ij=03$ we have $B=1$, and the conditions are
$b=0$ and $c=0$. For $ij=12$ we have $B=0$, and the conditions are $a=1$
and $d=0$. For $ij=13$ we have $B=1$, and the conditions are $a=0$ and
$c=0$.
\end{proof}

\subhd{Four retained exits}
The second test uses patterns on $X$ that retain four exits. Let $i\le3$.
We write $i=2g+e$ with $g,e\in\set{0,1}$, so that $x_i$ lies on row~$g$ and
has a position of parity $ge$ by \eqref{eq:termpos}. Let $m=x_i'$ be the
mate of $x_i$, which lies on row~$1-g$, and let $h$ be the parity of
$\pos(m)$. Thus $h$ is $a$, $b$, $c$ or $d$ for $i=0,1,2,3$. Let $K_i$
consist of the edges of the paths $X_0$ and $X_1$, of the four exits
different from $i$, and of the spoke $x_im$. Every vertex of $X$ is incident
with at least two edges of $K_i$, and the vertices incident with three are
$m$ and $t_X$.

Let $w$ be one of the vertices $m$ and $t_X$, let $z$ be its row, and let
$w^\circ$ be a neighbour of $w$ on row~$z$. Both neighbours lie in $X$,
because $w$ is not an end of $X_z$. The set
\[
  K_i(w,w^\circ)=\bigl(K_i\setminus\set{ww^\circ}\bigr)\cup\set{\text{the spoke at }w^\circ}
\]
is called a \emph{step from $w$}. The step is \emph{forward} if $w^\circ$ is
the successor of $w$ and \emph{backward} otherwise. The vertex $w^\circ$ is
not the terminal $x_i$, since $m$ and $x_i$ lie on different rows and
$t_X$ is not adjacent to a terminal. If $w^\circ$ is the other one of the
two vertices $m$ and $t_X$, then the spoke at $w^\circ$ already belongs to
$K_i$, and every vertex of $X$ is incident with exactly two edges of the
step. Otherwise $w^\circ$ has a mate in $X$. In this case every vertex of
$X$ is incident with at least two edges of the step, and those incident
with three are the mate of $w^\circ$ and the other one of the vertices $m$
and $t_X$. The next lemma lists the patterns that we obtain from $K_i$ and
from its steps.

\Needspace{5\baselineskip}
\begin{lemma}\label{tab:rules}
Let $i\le3$, and let $g$, $e$, $h$ and $m$ be as above. Each of the
following patterns on $X$ retains exactly the four exits different from
$i$ and has at most two holes.
\begin{enumerate}
\item For $B=1+ge+h$ the pair $(K_i,\sigma_B)$ is a pattern. Its bits at
$x_0,\dots,x_4$ are
\begin{equation}\label{eq:base-word}
  0,\quad0,\quad B,\quad1+B,\quad p+JB .
\end{equation}
\item Let $B=1+ge+h+[i\in\set{1,2}]$. There is a pattern whose bits at
$x_0,\dots,x_4$ are obtained from \eqref{eq:base-word} by adding $1$ at
$x_1$ if $g=1$, by adding $1$ at $x_3$ if $g=0$, and by adding $1$ at $x_4$
if $t_X$ lies on the row of $m$ at a larger position than $m$.
\item Let $B=1+J+p+r$, and suppose that
\begin{equation}\label{eq:rule3}
  B=1+ge+h+[g=J]\,e+[g\ne J]\,[\pos(m)>\pos(t_X)] .
\end{equation}
Then for each bit $\phi$ there is a pattern whose bits at $x_0,\dots,x_4$
are obtained from \eqref{eq:base-word} by adding $1$ at $x_1$ if $J=0$, by
adding $1$ at $x_3$ if $J=1$, and by adding $\phi$ at $x_4$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The function $\sigma_B$ changes sign along the edges of $X_0$ and
$X_1$. By \eqref{eq:words}, or directly from the definition, its bits at
$x_i$ and at $m$ are $ge+gB$ and $h+(1-g)B$. They differ if and only if
$B=1+ge+h$.

For (ii) and (iii) we consider a step $K_i(w,w^\circ)$ from a vertex $w$ of
row~$z$, and a bit $B$. For a vertex $v$ of $X$ let $f(v)=1$ if $v$ lies on
row~$z$ and its position is at least the larger of the positions of $w$ and
$w^\circ$, and let $f(v)=0$ otherwise. Let $s$ be the function on $X$ whose
bit at $v$ is the bit of $\sigma_B$ plus $f(v)$. It changes sign along all
edges of $X_0$ and $X_1$ except $ww^\circ$, whose two ends have the same
bit. Hence the step and $s$ form a pattern if and only if $s$ changes sign
along the spoke $x_im$ and, when $w^\circ$ has a mate in $X$, along the
spoke at $w^\circ$. The first condition is
\begin{equation}\label{eq:B}
  B=1+ge+h+f(x_i)+f(m) .
\end{equation}
Suppose that $w^\circ$ has a mate $v$ in $X$, and let $w'$ be the vertex of
row~$1-z$ with the label of $w$. The label of $w^\circ$ lies in $I$, so
\eqref{eq:wrap} applies to the edge $ww^\circ$ and gives
\begin{equation}\label{eq:newmate}
  \pos(v)\equiv\pos(w')+(1-z)+\omega\pmod2 ,
\end{equation}
where $\omega=[\pos(v)<\pos(w')]$ for a forward step and
$\omega=[\pos(v)>\pos(w')]$ for a backward step. The vertex $v$ lies on
row~$1-z$, so its bit is $\pos(v)+(1-z)B$, and the second condition
requires that this bit differs from the bit of $w^\circ$, which is the bit
of $w$.

(ii) Let $w=m$, so that $z=1-g$ and $w'=x_i$, and let the step be forward
for $i\in\set{0,3}$ and backward for $i\in\set{1,2}$. The terminal $x_i$
does not lie on row~$z$, so $f(x_i)=0$, and $f(m)=1$ exactly for a backward
step. Hence \eqref{eq:B} is the equation for $B$ in the statement. Suppose
that $w^\circ$ has a mate $v$ in $X$. Then $v$ lies on the path $X_g$ and is
different from $x_i$, which is the first vertex of this path if $e=0$ and
the last one if $e=1$. Hence $\omega=e$ for a forward step and
$\omega=1+e$ for a backward step, and in both cases $\omega=g$ by the choice
of the direction. By \eqref{eq:newmate} the bit of $v$ is
$ge+g+\omega+gB=ge+gB$, the bit of $x_i$. It differs from the bit of $m$ by
\eqref{eq:B}, and $m$ and $w^\circ$ have the same bit. Thus the step and $s$
form a pattern in all cases. We have $f(x_0)=f(x_2)=0$, and $f(x_1)=1$ if
and only if the step lies on row~$0$, that is, if $g=1$. Similarly
$f(x_3)=1$ if and only if $g=0$. Finally $f(t_X)=1$ if and only if $t_X$
lies on row~$z$ at a position larger than that of $m$. For a forward step
the larger position of the step is $\pos(m)+1$, and for a backward step it
is $\pos(m)$, and $t_X\ne m$.

(iii) Let $w=t_X$, so that $z=J$ and $w'=t_Y$. Let the step be forward for
$\phi=0$ and backward for $\phi=1$, so that $f(t_X)=\phi$. The vertex $x_i$
lies on row~$J$ at a position larger than those of $t_X$ and its neighbours
if and only if $g=J$ and $e=1$. The vertex $m$ lies on row~$J$ if and only
if $g\ne J$, and then $f(m)=[\pos(m)>\pos(t_X)]$ for both directions. Hence
\eqref{eq:B} is \eqref{eq:rule3}. Suppose that $w^\circ$ has a mate $v$ in
$X$. The position of $t_Y$ is larger than all positions of vertices of
$X$ on its row, so $\omega=1+\phi$. By \eqref{eq:newmate} the bit of $v$ is
$r+(1-J)+1+\phi+(1-J)B$, and the bit of $t_X$ is $p+JB+\phi$. Their sum is
$r+J+B+p$, which is $1$ by the choice of $B$. Thus the step and $s$ form a
pattern in all cases. The values of $f$ at $x_0,\dots,x_3$ are found as in
(ii), with $J$ as the row of the step.
\end{proof}

For $i\le3$ let $D_i$ be the set of the exits $u$ such that one of the
patterns of \Cref{tab:rules} for this $i$ has the minority $u$. The next
lemma is the test that these sets provide.

\Needspace{5\baselineskip}
\begin{lemma}\label{tab:D}
Let $i\le3$. For every $j\in N_P(i)$ there is an exit $z\in N_P(i)$
different from $j$ with $D_i\subseteq\set{j,z}$.
\end{lemma}

\begin{proof}
Let $z$ be the exit given by \Cref{pal:fromcol}(ii) for the shore $Y$ and
the pair $ij$. Suppose that $u\in D_i$ and $u\notin\set{j,z}$. By
\Cref{pal:fromcol}(ii) there is a hole-free pattern on $Y$ that retains the
four exits different from $i$ and has the minority $u$. By the definition
of $D_i$ there is a pattern on $X$ with at most two holes that retains the
same exits and has the same minority. The two patterns fit, which
contradicts \Cref{pal:glue}.
\end{proof}

Let $N=N_P(i)$. If $N$ is empty, \Cref{tab:D} is no condition. If $N$ has
two elements, it states that $D_i\subseteq N$. If $N$ has more than two
elements, it states that $D_i\subseteq N$ and that $D_i$ has at most one
element. By \Cref{pal:fromcol} the set $N$ does not have exactly one
element. The sets $D_i$ are determined by $(J,p,r)$, by $h$ and, when
$m$ and $t_X$ lie on the same row, by the order of these two vertices on
their row. The next lemma evaluates them.

\Needspace{5\baselineskip}
\begin{lemma}\label{tab:Dtable}
For each of the five triples $(J,p,r)$ of \Cref{tab:frame}, each $i\le3$ and
each value of $h$, the set $D_i$ contains at least one of the sets listed in
the following table. A string lists the elements of a set, a dash denotes
the empty set, and a slash separates two sets.
\end{lemma}
\begin{center}
\begin{tabular}{cc@{\hspace{20pt}}cccc}
\toprule
\(Jpr\)&\(h\)&\(D_0\)&\(D_1\)&\(D_2\)&\(D_3\)\\
\midrule
\word{001}&0&2&23&0&1\\
           &1&23&3&03/13&02/12\\
\addlinespace[3pt]
\word{010}&0&1&34&4&4\\
           &1&24&0&--&--\\
\addlinespace[3pt]
\word{011}&0&13&4&04/14&04/14\\
           &1&4&02&1&0\\
\addlinespace[3pt]
\word{100}&0&--&4&4&1\\
           &1&3&03/34&34&04\\
\addlinespace[3pt]
\word{110}&0&2&02/24&03&24\\
           &1&--&0&1&2\\
\bottomrule
\end{tabular}
\end{center}

\begin{proof}
Each entry is obtained by evaluating the three parts of \Cref{tab:rules}.
Part (i) gives one word of five bits, part (ii) gives one word, and part
(iii) gives two words if \eqref{eq:rule3} holds and none otherwise. From
each word we delete the bit at $x_i$, and we record the exit $u$ if the bit
at $x_u$ differs from the other three, which are equal. If $m$ and $t_X$
lie on different rows, that is, if $g=J$, the result is the set $D_i$. If
they lie on the same row, we carry out the evaluation for both orders of
$m$ and $t_X$ on this row. When the two results are equal, or one contains
the other, the table lists the smaller one. Otherwise it lists both.

We carry this out for two entries. Let $(J,p,r)=\word{011}$, $i=2$ and
$h=0$. Here $g=1$ and $e=0$, and both $m$ and $t_X$ lie on row~$0$. Part (i)
has $B=1$ and the word $\word{00101}$. Deleting the bit at $x_2$ leaves
$\word{0001}$, which gives the minority~$4$. Part (ii) has $B=0$, and its
word is $\word{01011}$ if $t_X$ precedes $m$ and $\word{01010}$ otherwise.
After deletion these are $\word{0111}$, with the minority~$0$, and
$\word{0110}$, with no minority. In part (iii) we have $B=1+J+p+r=1$, and
the right-hand side of \eqref{eq:rule3} is $1+[\pos(m)>\pos(t_X)]$. Thus
\eqref{eq:rule3} holds if and only if $m$ precedes $t_X$, and then the
words are $\word{01101}$ and $\word{01100}$. After deletion they are
$\word{0101}$, with no minority, and $\word{0100}$, with the minority~$1$.
Hence $D_2=\set{1,4}$ if $m$ precedes $t_X$ and $D_2=\set{0,4}$ otherwise,
and the entry is $04/14$.

Let $(J,p,r)=\word{100}$, $i=3$ and $h=1$. Here $g=e=1$, the mate $m$ lies
on row~$0$ and $t_X$ lies on row~$1$. Part (i) has $B=1$ and the word
$\word{00101}$, which becomes $\word{0011}$ and has no minority. Part (ii)
has $B=1$ and the word $\word{01101}$, which becomes $\word{0111}$ and gives
the minority~$0$. In part (iii) we have $B=0$, and the right-hand side of
\eqref{eq:rule3} is $1+1+1+1=0$. The two words are $\word{00000}$ and
$\word{00001}$, and the second gives the minority~$4$. Hence
$D_3=\set{0,4}$. The remaining entries are found in the same way.
\end{proof}

\subhd{The possible palettes}
By \Cref{pal:base} we have $24,34\in P$ and $04,14\in Q$, and since $P$ and
$Q$ are disjoint, neither palette contains another pair with the exit~$4$.
We put $P^\circ=P\setminus\set{24,34}$ and $Q^\circ=Q\setminus\set{04,14}$.
These are disjoint sets of pairs of exits among $0,1,2,3$. The next lemma
lists the possibilities.

\Needspace{5\baselineskip}
\begin{lemma}\label{tab:nineteen}
The set $P^\circ$ is one of the eleven sets in the first column of the
table that follows \eqref{eq:nbrs}, and $Q^\circ$ is one of the sets listed
with it in the second column, where a slash separates two possibilities. If
$P^\circ=\set{23}$, then $Q^\circ$ is not restricted here.
\end{lemma}

\begin{proof}
By \Cref{pal:fromcol} no vertex of $P$ or of $Q$ has degree one. In $P$ the
vertices $2$ and $3$ are adjacent to $4$. Hence each of them has a further
neighbour in $P$, and the vertices $0$ and $1$ do not have exactly one
neighbour in $P$. In $Q$ the vertices $0$ and $1$ are adjacent to $4$.
Hence each of them has a further neighbour in $Q$, and the vertices $2$ and
$3$ do not have exactly one neighbour in $Q$. We call the pairs $02$, $03$,
$12$ and $13$ the \emph{cross pairs}.

Suppose first that $01\in Q$. Then $0$ has no or two neighbours in $P$, so
$02$ and $03$ both belong to $P$ or both do not, and the same holds for
$12$ and $13$. If $P$ contains no cross pair, then $23\in P$, because $2$
has a further neighbour. This gives $P^\circ=\set{23}$. If $P$ contains
$02$ and $03$ but not $12$ and $13$, then $Q^\circ$ consists of $01$ and of
some of the pairs $12$, $13$ and $23$, of which $23$ is available only if
$23\notin P$. The vertex $2$ does not have exactly one neighbour in $Q$, so
$12$ and $23$ both belong to $Q$ or both do not, and the same holds for
$13$ and $23$ at the vertex~$3$. Hence $P^\circ=\set{02,03}$ with
$Q^\circ=\set{01}$ or $Q^\circ=\set{01,12,13,23}$, or
$P^\circ=\set{02,03,23}$ with $Q^\circ=\set{01}$. The case that $P$ contains
$12$ and $13$ but not $02$ and $03$ is symmetric. If $P$ contains all four
cross pairs, then $Q^\circ$ consists of $01$ and possibly $23$, and $23$
alone would give the vertex~$2$ exactly one neighbour in $Q$. Hence
$Q^\circ=\set{01}$, and $P^\circ$ consists of the cross pairs with or
without $23$.

Suppose next that $01\in P$. Then $0$ has a neighbour among $2$ and $3$ in
$P$, and also in $Q$, and the same holds for $1$. Hence, for each of the
vertices $0$ and $1$, one of its two cross pairs lies in $P$ and the other
in $Q$. If $02,13\in P$ and $03,12\in Q$, then $2$ has the neighbour $1$ in
$Q$ and needs a second one, so $23\in Q$. The case $03,12\in P$ and
$02,13\in Q$ is symmetric. If $02,12\in P$ and $03,13\in Q$, then $3$ needs
a further neighbour in $P$, so $23\in P$. The case $03,13\in P$ and
$02,12\in Q$ is symmetric. This gives the four rows of the table with
$01\in P^\circ$.

Suppose finally that $01$ lies in neither palette. Then $0$ has a neighbour
among $2$ and $3$ in $Q$. So at most one of the pairs $02$ and $03$ lies in
$P$, and therefore none does. The same holds for $12$ and $13$. Hence $P$
contains no cross pair, and $P^\circ=\set{23}$ as before.
\end{proof}

For the eleven sets $P^\circ$ the neighbourhoods $N_P(i)$ of the exits
$i\le3$ in $P=P^\circ\cup\set{24,34}$ are as follows, where a string
again lists the elements of a set.
\begin{equation}\label{eq:nbrs}
\begin{array}{l|cccc}
 P^\circ&N_P(0)&N_P(1)&N_P(2)&N_P(3)\\ \hline
 23&\emptyset&\emptyset&34&24\\
 02,03&23&\emptyset&04&04\\
 12,13&\emptyset&23&14&14\\
 01,02,13&12&03&04&14\\
 01,03,12&13&02&14&04\\
 02,03,23&23&\emptyset&034&024\\
 12,13,23&\emptyset&23&134&124\\
 01,02,12,23&12&02&0134&24\\
 01,03,13,23&13&03&34&0124\\
 02,03,12,13&23&23&014&014\\
 02,03,12,13,23&23&23&0134&0124
\end{array}
\end{equation}
For a given set $P^\circ$ and a given triple $(J,p,r)$, \Cref{tab:D} and
\Cref{tab:Dtable} restrict each of the bits $a$, $b$, $c$ and $d$
separately, since $D_i$ depends on $(a,b,c,d)$ only through its entry $h$
for the exit~$i$. We call a value of $h$ \emph{permitted} for the exit~$i$ if $N_P(i)$ is
empty, or if one of the sets listed in \Cref{tab:Dtable} is contained in
$N_P(i)$ and, in case $N_P(i)$ has more than two elements, has at most one
element. Since $D_i$ contains one of the listed sets, \Cref{tab:D} shows
that the actual value of $h$ is permitted. The next table records the result. Each entry is a word
$abcd$ in which a star stands for a bit that may take both values, and a
dash means that for some $i$ no value of $h$ is permitted.
\begin{center}
\begingroup\small\setlength{\tabcolsep}{3.35pt}
\begin{tabular}{llccccc}
\toprule
\(\PS\)&\(\QS\)&\word{001}&\word{010}&\word{011}&\word{100}&\word{110}\\
\midrule
\(23\)&any&--&\word{****}&--&--&--\\
\(02,03\)&\(01\,/\,01,12,13,23\)&--&--&--&\word{**01}&--\\
\(12,13\)&\(01\,/\,01,02,03,23\)&--&--&--&--&--\\
\(01,02,13\)&\(03,12,23\)&\word{0100}&\word{01**}&--&\word{0100}&--\\
\(01,03,12\)&\(02,13,23\)&--&\word{01**}&\word{01**}&--&--\\
\(02,03,23\)&\(01\)&--&--&--&--&--\\
\(12,13,23\)&\(01\)&--&--&--&--&--\\
\(01,02,12,23\)&\(03,13\)&--&\word{01**}&--&--&\word{**1*}\\
\(01,03,13,23\)&\(02,12\)&--&\word{01**}&--&\word{*1*0}&--\\
\(02,03,12,13\)&\(01\)&\word{**00}&--&--&--&--\\
\(02,03,12,13,23\)&\(01\)&\word{**00}&--&--&--&--\\
\bottomrule
\end{tabular}
\endgroup
\end{center}

For example, let $P^\circ=\set{02,03}$ and $(J,p,r)=\word{100}$. By
\eqref{eq:nbrs} the four neighbourhoods are $\set{2,3}$, $\emptyset$,
$\set{0,4}$ and $\set{0,4}$. For $i=0$ the sets of \Cref{tab:Dtable} are
$\emptyset$ and $\set3$, and both values of $a$ are permitted. For $i=1$
there is no condition. For $i=2$ the sets are $\set4$ for $c=0$ and
$\set{3,4}$ for $c=1$, so only $c=0$ is permitted. For $i=3$ the sets are
$\set1$ for $d=0$ and $\set{0,4}$ for $d=1$, so only $d=1$ is permitted.
This gives the entry $\word{**01}$.

We now combine the table with \Cref{tab:two}. The next lemma states what
remains.

\Needspace{5\baselineskip}
\begin{lemma}\label{tab:survivors}
One of the statements \textup{(i)} and \textup{(ii)} of \Cref{tab:class}
holds, or $P^\circ$, $(J,p,r)$ and $(a,b,c,d)$ are as in one of the nine
rows of the table that follows \Cref{tab:reverse}.
\end{lemma}

\begin{proof}
We go through the rows of the table above. If $P^\circ=\set{23}$, then
$(J,p,r)=\word{010}$, which is statement (i).

Let $P^\circ=\set{02,03}$. Then $(J,p,r)=\word{100}$ and $(c,d)=(0,1)$.
Since $03\in P$, \Cref{tab:two} excludes $(b,c)=(0,0)$, so $b=1$. By
\Cref{tab:nineteen} we have $01\in Q$. The pairs $02$ and $03$ belong to
$P$ and therefore not to $Q$, so $N_Q(0)=\set{1,4}$. This is statement (ii).

Let $P^\circ=\set{01,02,13}$. By \Cref{tab:two} we have $c=d$ because of the
pair $01$, we do not have $(b,d)=(1,0)$ because of $02$, and we do not have
$(a,c)=(0,0)$ because of $13$. The word $\word{0100}$ has $(b,d)=(1,0)$ and
is excluded. For $(J,p,r)=\word{010}$ we have $(a,b)=(0,1)$, hence $d=1$ and
$c=1$, and the word is $\word{0111}$.

Let $P^\circ=\set{01,03,12}$. The pair $01$ gives $c=d$, and the pairs $03$
and $12$ give no restriction when $(a,b)=(0,1)$. Hence the word is
$\word{0100}$ or $\word{0111}$, for $(J,p,r)=\word{010}$ and for
$(J,p,r)=\word{011}$.

Let $P^\circ=\set{01,02,12,23}$. The pair $01$ gives $c=d$, the pair $02$
excludes $(b,d)=(1,0)$, and the pair $12$ excludes $(a,d)=(1,0)$. For
$(J,p,r)=\word{010}$ we have $(a,b)=(0,1)$, so $d=1$ and the word is
$\word{0111}$. For $(J,p,r)=\word{110}$ we have $c=1$, hence $d=1$, and $a$
and $b$ are not restricted.

Let $P^\circ=\set{01,03,13,23}$. The pair $01$ gives $c=d$, the pair $03$
excludes $(b,c)=(0,0)$, and the pair $13$ excludes $(a,c)=(0,0)$. For
$(J,p,r)=\word{010}$ we have $(a,b)=(0,1)$, so $c=1$ and the word is
$\word{0111}$. For $(J,p,r)=\word{100}$ we have $b=1$ and $d=0$, hence
$c=0$ and $a=1$, and the word is $\word{1100}$.

In the last two rows we have $(c,d)=(0,0)$ and $02,03\in P$. The pair $02$
excludes $b=1$ and the pair $03$ excludes $b=0$, so these rows do not
occur. The rows with $P^\circ=\set{12,13}$, $\set{02,03,23}$ and
$\set{12,13,23}$ have no entry.
\end{proof}

\subhd{Interchanging the shores}
The nine remaining cases are excluded by the same tests with the roles of
$X$ and $Y$ interchanged. We call row~$1$ with its direction the \emph{new
row~$0$}, and row~$0$ with the reversed direction the \emph{new row~$1$}.
The path $Y_1$ on the new row~$0$ has an odd number of vertices and begins
with $y_3$ and ends with $y_2$. The path $Y_0$ on the new row~$1$ has an
even number of vertices, and in the reversed direction it begins with $y_0$
and ends with $y_1$. On each new row the \emph{new position} of a vertex is
counted from $0$ in the new direction, beginning with the first vertex of
the path of $Y$. We renumber the exits by
\begin{equation}\label{eq:theta}
  \theta(3)=0,\qquad\theta(2)=1,\qquad\theta(0)=2,\qquad\theta(1)=3,\qquad\theta(4)=4,
\end{equation}
so that the exits with the new numbers $0$ and $1$ are those at the first
and at the last vertex of $Y$ on the new row~$0$, and the exits with the
new numbers $2$ and $3$ are those at the first and at the last vertex of
$Y$ on the new row~$1$. Let $T$ be the palette $Q$ in the new numbering,
that is, the set of the pairs $\theta(i)\theta(j)$ with $ij\in Q$, and let
$T^\circ=T\setminus\set{24,34}$. Let $a'$, $b'$, $c'$ and $d'$ be the
parities of the new positions of the mates of the terminals in $Y$ of the
exits with the new numbers $0,1,2,3$, and let $p'$ be the parity of the new
position of $t_Y$. The number of labels that are full in $Y$ is $n-k-1$,
which has the parity $J$, and $t_Y$ lies on the new row~$J$. The next lemma
transfers the tests of this section to the shore $Y$.

\Needspace{5\baselineskip}
\begin{lemma}\label{tab:reverse}
We have $(a',b',c',d',p')=(d,1-c,a,1-b,r)$. Moreover, \Cref{tab:two} holds
with $P$ replaced by $T$ and $(a,b,c,d)$ replaced by $(a',b',c',d')$. For
an exit with the new number $i\le3$ write $i=2g+e$ with $g,e\in\set{0,1}$,
let $h'$ be the entry of $(a',b',c',d')$ for $i$, and let $B=1+ge+h'$. If
$N_T(i)$ is not empty and the four bits obtained from
\begin{equation}\label{eq:rev-word}
  0,\quad0,\quad B,\quad1+B,\quad p'+JB
\end{equation}
by deleting the bit at the new number $i$ have a minority $u$, then
$u\in N_T(i)$.
\end{lemma}

\begin{proof}
A new position on the new row~$0$ is the old position minus $\abs{X_1}$,
and a new position on the new row~$1$ is $n-1$ minus the old position.
Both $\abs{X_1}$ and $n-1$ are even, so new and old positions of vertices of
$Y$ have the same parity. In particular $p'=r$. The four edges of the rims
in $\cut X$ have an end in $X$, whose label lies in $I$, so \eqref{eq:wrap}
applies to them. The exit with the new number $0$ is exit~$3$, the edge of
row~$1$ from $x_3$ to $y_3$. Its forward distance on row~$0$ is even, and
the mate of $y_3$ has a larger position on row~$0$ than $x_3'$. Hence the
position of the mate of $y_3$ has the parity $d$. The exit with the new
number $1$ is exit~$2$, the edge of row~$1$ from $y_2$ to $x_2$. Here the
position decreases on row~$0$, so $c\equiv\pos(y_2')+1$ and $b'=1-c$. The
exit with the new number $2$ is exit~$0$, the edge of row~$0$ from $y_0$ to
$x_0$. Its forward distance on row~$1$ is odd and the position decreases,
so $a\equiv\pos(y_0')+1+1$ and $c'=a$. The exit with the new number $3$ is
exit~$1$, from $x_1$ to $y_1$, with odd forward distance on row~$1$ and
increasing position, so $d'=1-b$.

For a bit $B$ let $\sigma'_B$ be the function on $Y$ whose bit at a vertex
is its new position on the new row~$0$ and its new position plus $B$ on the
new row~$1$. It changes sign along the edges of $Y_0$ and $Y_1$. Its bits at
the terminals in $Y$, in the order of the new numbers, are
\eqref{eq:rev-word}, and its bits at the mates of the first four of them
are $a'+B$, $b'+B$, $c'$ and $d'$. This is the table \eqref{eq:words} with
primes.

Let $ij\in T$ with $i<j\le3$ in the new numbering, and let $u$ and $u'$ be
the other two new numbers among $0,1,2,3$. Let $K$ consist of the edges of
$Y_0$ and $Y_1$, of the exits $i$ and $j$, and of the spokes at the
terminals in $Y$ of the exits $u$ and $u'$. Every vertex of $Y$ is incident
with at least two edges of $K$. By \Cref{pre:fivecut}(iv) the vertex $t_Y$
is not an end of its path, so it is incident with exactly two. A vertex
incident with three edges of $K$ is therefore joined by a spoke to the
terminal of $u$ or of $u'$, and these exits are not retained. Hence, if
$\sigma'_B$ changes sign along the spokes of $K$, then $(K,\sigma'_B)$ is a
pattern on $Y$ with at most two holes, each of which is near $X$. This
includes the case that the terminals of $u$ and $u'$ are joined by a spoke,
where the pattern is hole-free. By \Cref{pal:fromcol}(i), applied to $X$
and to the pair of $Q$ that corresponds to $ij$, there is a hole-free
pattern on $X$ that retains the same two exits and has equal signs at them.
By \Cref{pal:glue} the two patterns do not fit. The evaluation is the one
in the proof of \Cref{tab:two}.

Let now $i\le3$ be a new number, and let $K$ consist of the edges of $Y_0$
and $Y_1$, of the four exits different from $i$, and of the spoke at the
terminal of $i$ in $Y$. For $B=1+ge+h'$ the function $\sigma'_B$ changes
sign along this spoke, and $(K,\sigma'_B)$ is a pattern on $Y$. Its holes
are $t_Y$, which is a terminal, and the mate of the terminal of $i$. Both
are near $X$, so the pattern is safe. Suppose that it has a minority $u$,
and let $j\in N_T(i)$. Let $z$ be the exit given by \Cref{pal:fromcol}(ii)
for the shore $X$ and the pair of $Q$ that corresponds to $ij$, in the new
numbering. If $u\notin\set{j,z}$, then that lemma gives a hole-free pattern
on $X$ that retains the four exits different from $i$ and has the minority
$u$. It fits $(K,\sigma'_B)$, which contradicts \Cref{pal:glue}. Hence
$u\in\set{j,z}\subseteq N_T(i)$.
\end{proof}

The next table lists the nine cases of \Cref{tab:survivors}. In each row
with a star the star stands for both bits. The fourth column contains the
set $T^\circ$, which is determined by $Q^\circ$ and hence by $P^\circ$. In
the last column a pair $ij$ means that $ij\in T$ and that $(a',b',c',d')$
satisfies the condition that \Cref{tab:two} excludes for this pair. An
entry $i\to u$ means that $N_T(i)$ is not empty and does not contain $u$,
and that the four bits in \Cref{tab:reverse} have the minority $u$.
Thus \Cref{tab:reverse} excludes every row except the fourth. We treat
that row separately in the proof of \Cref{tab:class} below.
\begin{center}
\begingroup\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{lcccl}
\toprule
\(\PS\)&\(Jpr\)&\(abcd\)&\(T^\circ\)&reverse test\\
\midrule
\(01,02,13\)&\word{010}&\word{0111}&\(01,02,13\)&\(0\to3\)\\
\(01,03,12\)&\word{010}&\word{0100}&\(01,03,12\)&\(0\to2\)\\
\(01,03,12\)&\word{01*}&\word{0111}&\(01,03,12\)&\(12\)\\
\(01,03,12\)&\word{011}&\word{0100}&\(01,03,12\)&below\\
\(01,02,12,23\)&\word{010}&\word{0111}&\(02,03\)&\(03\)\\
\(01,02,12,23\)&\word{110}&\word{0*11}&\(02,03\)&\(03\)\\
\(01,02,12,23\)&\word{110}&\word{1*11}&\(02,03\)&\(2\to3\)\\
\(01,03,13,23\)&\word{010}&\word{0111}&\(12,13\)&\(12\)\\
\(01,03,13,23\)&\word{100}&\word{1100}&\(12,13\)&\(2\to3\)\\
\bottomrule
\end{tabular}
\endgroup
\end{center}

We check two rows. In the first row $Q^\circ=\set{03,12,23}$, and
\eqref{eq:theta} turns these pairs into $02$, $13$ and $01$. By
\Cref{tab:reverse} we have $(a',b',c',d',p')=(1,0,0,0,0)$. For $i=0$ we
obtain $B=0$, and the bits \eqref{eq:rev-word} are $\word{00010}$. Deleting
the first bit leaves $\word{0010}$, with the minority~$3$, and
$N_T(0)=\set{1,2}$ does not contain $3$. In the third row
$(a',b',c',d')=(1,0,0,0)$, and $12\in T$ together with $(a',d')=(1,0)$ is
excluded. The other rows with a reverse test are checked in the same way.

\Needspace{5\baselineskip}
\begin{proof}[Proof of \Cref{tab:class}]
By \Cref{tab:survivors} and by the table it remains to exclude the case
$P^\circ=\set{01,03,12}$, $(J,p,r)=\word{011}$ and
$(a,b,c,d)=\word{0100}$. Here $N_P(2)=\set{1,4}$. Let $i=2$, so that
$g=1$, $e=0$ and $h=c=0$. The mate $m=x_2'$ lies on row~$0$ at an even
position, and $t_X$ lies on row~$0$ at an odd position.

Suppose that $t_X$ precedes $m$. By \Cref{tab:rules}(ii) with $B=0$ there
is a pattern on $X$ with at most two holes that retains the exits
$0,1,3,4$ and has the bits $\word{01011}$ at $x_0,\dots,x_4$. Its minority
is $0$, so $0\in D_2$. This contradicts \Cref{tab:D}, since
$0\notin N_P(2)$.

Suppose that $m$ precedes $t_X$. Let $m^-$ be the predecessor of $m$ and
$t^+$ the successor of $t_X$ on row~$0$. The four vertices $m^-$, $m$,
$t_X$ and $t^+$ are distinct, and $m^-$ and $t^+$ have mates $v_1$ and
$v_2$ in $X$, which lie on row~$1$. Let $K$ be obtained from $K_2$ by
removing the edges $m^-m$ and $t_Xt^+$ and by adding the spokes at $m^-$
and at $t^+$. Every vertex of $X$ is incident with at least two edges of
$K$, and those incident with three are $v_1$ and $v_2$. Let $s$ be the
function on $X$ whose bit at a vertex $v$ is $\pos(v)$ on row~$1$ and
$\pos(v)+f_1(v)+f_2(v)$ on row~$0$, where $f_1(v)=[\pos(v)\ge\pos(m)]$ and
$f_2(v)=[\pos(v)>\pos(t_X)]$. It changes sign along all edges of $X_0$ and
$X_1$ except $m^-m$ and $t_Xt^+$, whose ends have equal bits. The bits of
$x_2$ and $m$ are $0$ and $1$. As in the proof of \Cref{tab:rules}, we
obtain from \eqref{eq:newmate} that $\pos(v_1)\equiv0+1+1$ and
$\pos(v_2)\equiv r+1+1$. Thus $v_1$ has the bit $0$ and $v_2$ has the bit
$1$, while $m^-$ has the bit $1$ of $m$ and $t^+$ has the bit of $t_X$,
which is $p+1=0$. Hence $(K,s)$ is a pattern on $X$ with two holes that
retains the exits $0,1,3,4$. Its bits at $x_0,x_1,x_3,x_4$ are $0$, $0$,
$1$ and $0$, so it has the minority~$3$. Let $z$ be the exit given by
\Cref{pal:fromcol}(ii) for the shore $Y$ and the pair $21\in P$. Since
$z\in N_P(2)$ and $z\ne1$, we have $z=4$, and there is a hole-free pattern
on $Y$ that retains the exits $0,1,3,4$ and has the minority~$3$. It fits
$(K,s)$, which contradicts \Cref{pal:glue}. This completes the proof.
\end{proof}

\section{Sliding consecutive pairs}\label{sec:slide}

The two cases of \Cref{tab:class} are settled with the help of a lemma on
pairings of a sequence of odd length. The lemma does not refer to the graph
$G$. We prove it first and then explain how it produces patterns.

Let $m\ge1$, and let $W=(w_0,w_1,\dots,w_{2m})$ be a sequence of distinct
elements. For an even index $i$ let $L_i$ be the set of the pairs of
consecutive elements that remain when $w_i$ is omitted,
\[
  L_i=\set{w_0w_1,\ w_2w_3,\ \dots,\ w_{i-2}w_{i-1}}\cup
      \set{w_{i+1}w_{i+2},\ \dots,\ w_{2m-1}w_{2m}} .
\]
Let $F$ be a set of disjoint pairs of elements of $W$ that covers all
elements except three, and let $D$ be the set of these three elements. For
a set $L$ of pairs we write $F+L$ for the multigraph on $W$ whose edges are
the pairs of $F$ and the pairs of $L$, where a pair that belongs to both
sets gives two parallel edges. Two parallel edges form a circuit of
length two. The next lemma describes the components of $F+L_i$ and the
way in which they change with $i$.

\Needspace{5\baselineskip}
\begin{lemma}[Sliding pairings]\label{sl:sliding}
Let $W$, $F$, $D$ and the sets $L_i$ be as above.
\begin{enumerate}
\item For every even $i$ the component of $w_i$ in $F+L_i$ is a path from
$w_i$ to an element $\rho_i$ of $D$, of length zero if $w_i\in D$. One
further component is a path, which joins the two elements of
$D\setminus\set{\rho_i}$. All other components are circuits of even length.
\item The sequence $\rho_0,\rho_2,\dots,\rho_{2m}$ is not constant.
\item Let $i<2m$ be even with $\rho_i\ne\rho_{i+2}$. In the multigraph
$F+(L_i\cup L_{i+2})$ the component of $w_{i+1}$ is a tree, and all other
components are circuits of even length. In the tree the paths from
$w_{i+1}$ to $\rho_i$ and to $\rho_{i+2}$ have odd length, and the path
from $w_{i+1}$ to the third element of $D$ has even length, possibly zero.
Hence there is a function $\sigma\colon W\to\set{+1,-1}$ that changes sign
along every edge of this multigraph and satisfies $\sigma(w_{i+1})=+1$, and
every such function is $-1$ at $\rho_i$ and at $\rho_{i+2}$ and $+1$ at the
third element of $D$.
\item Let $j$ be odd with $w_j\in D$, and suppose that
$\rho_{j-1}\ne w_j$. Then $\rho_{j-1}$ and $\rho_{j+1}$ are the two
elements of $D$ different from $w_j$.
\end{enumerate}
\end{lemma}

For an even index $i$ we write $R_i$ for the path of (i) from $w_i$ to
$\rho_i$ and $O_i$ for the path of (i) that joins the two elements of
$D\setminus\set{\rho_i}$. We call an even index $i$ as in (iii) a \emph{change}, with the
\emph{centre} $w_{i+1}$ and the \emph{changing values} $\rho_i$ and
$\rho_{i+2}$. In (iv) the index $j-1$ is a change with the centre $w_j$.

\Needspace{12\baselineskip}
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small}]
\tikzset{row/.style={ink,line width=1.2pt},fixed/.style={accent,line width=1pt,densely dashed}}
\draw[row](-4.75,0)--(-3.55,0) (-1.65,0)--(0,0)--(1.65,0) (3.55,0)--(4.75,0);
\draw[fixed](-3.55,0)--(-1.65,0) (1.65,0)--(3.55,0) (0,0)--(0,-.8);
\draw[row](0,-.8)--(0,-1.55);
\foreach \x in {-4.75,-3.55,-1.65,1.65,3.55,4.75}{\fill[ink] (\x,0)circle(1.8pt);}
\fill[ink](0,-.8)circle(1.8pt) (0,-1.55)circle(1.8pt);
\fill[accent](0,0)circle(2.6pt);
\node[above]at(-4.75,.05){$\rho_i$};
\node[above]at(-1.65,.05){$w_i$};
\node[above]at(0,.05){$w_{i+1}$};
\node[above]at(1.65,.05){$w_{i+2}$};
\node[above]at(4.75,.05){$\rho_{i+2}$};
\node[below]at(-4.75,-.02){$-$};
\node[below]at(4.75,-.02){$-$};
\node[right]at(.07,-.54){$-$};
\node[right]at(.07,-1.55){$+$};
\node[below left]at(-.05,0){$+$};
\draw[row](-4.9,-1.20)--(-4.1,-1.20);
\node[right]at(-4.05,-1.20){pairs of $L_i\cup L_{i+2}$};
\draw[fixed](2.3,-1.2)--(3.1,-1.2);
\node[right]at(3.15,-1.20){pairs of $F$};
\end{tikzpicture}
\end{center}
\figtext{\textbf{The tree at a change.} The pair $w_iw_{i+1}$ belongs to
$L_{i+2}$ and the pair $w_{i+1}w_{i+2}$ belongs to $L_i$. The three paths
from the centre end at the three elements of $D$. Their lengths in the
drawing are examples.}

\begin{proof}
(i) Every element of $W$ other than $w_i$ lies in exactly one pair of
$L_i$, and every element outside $D$ lies in exactly one pair of $F$. Hence
in $F+L_i$ the elements of $D\setminus\set{w_i}$ have degree one, the
element $w_i$ has degree one if $w_i\notin D$ and degree zero if
$w_i\in D$, and all other elements have degree two. The components are
therefore paths and circuits. Along each of them the edges belong
alternately to $F$ and to $L_i$, so the circuits have even length. If
$w_i\in D$, then $w_i$ is a component, we put $\rho_i=w_i$, and the other
two elements of $D$ are the ends of the only other path. If $w_i\notin D$,
there are four elements of degree one and two paths. One of them begins at
$w_i$ and ends at an element $\rho_i$ of $D$, and the other joins the
remaining two elements of $D$. These are the paths $R_i$ and $O_i$.
If $R_i$ has positive length, it begins with a pair of $F$ at $w_i$
and ends with a pair of $L_i$ at $\rho_i$. Thus its length is even in
both cases. The first and the last edge of $O_i$ are pairs of $L_i$, because
its ends lie in $D$.

(ii) and (iii) Let $i<2m$ be even. We have
$L_{i+2}=(L_i\setminus\set{w_{i+1}w_{i+2}})\cup\set{w_iw_{i+1}}$. We write
$e^-$ for the edge of $F+L_i$ given by the pair $w_{i+1}w_{i+2}$ of $L_i$.

Suppose that $e^-$ does not lie on $O_i$. Then neither $w_{i+1}$ nor
$w_{i+2}$ lies on $O_i$, since $e^-$ is an edge at both of them. The
element $w_i$ does not lie on $O_i$ either. Hence the passage from
$F+L_i$ to $F+L_{i+2}$ changes no edge at a vertex of $O_i$, and $O_i$ is a
component of $F+L_{i+2}$ that is a path and does not contain $w_{i+2}$. By
(i) it joins the two elements of $D\setminus\set{\rho_{i+2}}$. Hence
$\rho_{i+2}=\rho_i$ and $O_{i+2}=O_i$.

Suppose that $e^-$ lies on $O_i$. Let $O'$ and $O''$ be the two paths that
remain when $e^-$ is removed from $O_i$, where $O'$ contains $w_{i+2}$ and
$O''$ contains $w_{i+1}$. Their other ends $d'$ and $d''$ are the two
elements of $D\setminus\set{\rho_i}$. In $F+L_{i+2}$ the path $O'$ is still
present, and no further edge is incident with $w_{i+2}$. Hence it is
$R_{i+2}$, and $\rho_{i+2}=d'\ne\rho_i$.

Thus $\rho_{i+2}\ne\rho_i$ if and only if $e^-$ lies on $O_i$. If the
sequence in (ii) were constant, the paths $O_0,O_2,\dots,O_{2m}$ would all
be equal. The first edge of this common path would be a pair of $L_0$ and a
pair of $L_{2m}$. This is impossible, because $L_0$ consists of the pairs
$w_jw_{j+1}$ with $j$ odd and $L_{2m}$ of those with $j$ even. This proves
(ii).

Let now $\rho_i\ne\rho_{i+2}$, and let $H=F+(L_i\cup L_{i+2})$. It is
obtained from $F+L_i$ by adding the edge $w_iw_{i+1}$, which joins the end
$w_i$ of $R_i$ to the vertex $w_{i+1}$ of $O_i$. The result is a
tree, and the other components of $F+L_i$, which are circuits of even
length, are components of $H$. The path in the tree from $w_{i+1}$ to
$\rho_i$ consists of the new edge and of $R_i$, so its length is odd.
The path from $w_{i+1}$ to $\rho_{i+2}=d'$ consists of $e^-$ and of $O'$.
The path $O'$ begins at $w_{i+2}$ with a pair of $F$ and ends at $d'$ with
a pair of $L_i$, unless it has length zero. Its length is even, and the
path from $w_{i+1}$ to $\rho_{i+2}$ has odd length. The path from $w_{i+1}$
to $d''$ is $O''$. It begins with a pair of $F$ and ends with a pair of
$L_i$, unless it has length zero, so its length is even. The multigraph $H$
is bipartite, and the statement on $\sigma$ follows.

(iv) The only edge of $F+L_{j-1}$ at $w_j$ is the pair $w_jw_{j+1}$ of
$L_{j-1}$. Since $w_j\ne\rho_{j-1}$, the element $w_j$ is an end of
$O_{j-1}$, and this pair is the first edge of $O_{j-1}$. With $i=j-1$ it is
the edge $e^-$ above. Hence $\rho_{j+1}\ne\rho_{j-1}$, the path $O''$ has
length zero, and $d''=w_j$.
\end{proof}

\subhd{From pairings to patterns}
On a shore $Z$ we call one of the two rim paths the \emph{sliding path} and
the other the \emph{fixed path}. The sequence $W$ lists the labels of the
sliding path in order. In \Cref{sq:long} we append one extra symbol. Each
pair in $F$ gives an edge of the fixed path. Each pair of consecutive labels
in $W$ gives an edge of the sliding path, and the pair involving the extra
symbol represents an exit at the last vertex. For a set $L$ of consecutive
pairs, a label in $d$ pairs of $L$ thus gives a vertex on the sliding path
incident with $d$ corresponding edges, counting the exit when present. Given
$\sigma$ on $W$, we assign to each vertex of the sliding path the sign of
its label and, if its mate also lies in $Z$, we give that mate the opposite
sign. If $\sigma$ changes sign on all pairs in $F$ and $L$, the signs
alternate on the corresponding internal edges and on all spokes with both
ends in $Z$. In each application we specify the remaining edges and signs.

\section{The triangle case}\label{sec:tri}

In this section we exclude the first case of \Cref{tab:class}. Suppose that
$J=0$, $p=1$, $r=0$ and $P=\set{23,24,34}$. Then $k$ is even, the path $X_0$
has $k+1$ vertices and contains $t_X$ at an odd position, and the path $X_1$
has $k$ vertices. The path $Y_1$ occupies the positions $k,\dots,n-1$ of
row~$1$. It begins with $y_3$, ends with $y_2$ and contains $t_Y$, and the
positions of these three vertices are even. The path $Y_0$ occupies the
positions $k+1,\dots,n-1$ of row~$0$. It begins with $y_1$ at an odd
position and ends with $y_0$ at an even position.

\subhd{A smaller graph}
Let $G'$ be the graph obtained from the subgraph of $G$ induced by $X$ by
adding an edge $f$ that joins $x_0$ and $x_1$, and a new vertex $v$ that is
joined to $x_2$, $x_3$ and $x_4$. For each exit~$i$ we call the edge of $G'$
at $x_i$ that was added to $G[X]$ the edge \emph{in place of} exit~$i$.
Thus $f$ is in place of the exits $0$ and $1$, and the edge $vx_i$ is in
place of exit~$i$ for $i\ge2$.

\Needspace{9\baselineskip}
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small}]
\tikzset{st/.style={black!70,line width=.8pt},int/.style={ink,line width=1.4pt}}
\draw[int](-1.675,.75)--(1.675,.75);
\draw[st](-1.675,-.35)--(0,-.35)--(1.675,-.35) (0,-.35)--(0,.28);
\fill[ink](0,-.35)circle(2.4pt);
\node[below]at(0,-.39){$v$};
\node[above]at(0,.76){$f$};
\node[left]at(-1.675,.75){$x_0$};\node[right]at(1.675,.75){$x_1$};
\node[left]at(-1.675,-.35){$x_2$};\node[right]at(1.675,-.35){$x_3$};
\node[right]at(.02,.19){$x_4$};
\end{tikzpicture}
\end{center}
\figtext{\textbf{The piece that replaces $Y$ in $G'$.} The edge $f$ joins
$x_0$ and $x_1$, and the new vertex $v$ is joined to $x_2$, $x_3$ and
$x_4$. Only the new edges are drawn.}

The next lemma shows that $G'$ is again a cycle permutation graph.

\Needspace{5\baselineskip}
\begin{lemma}\label{tri:graph}
The graph $G'$ is a cycle permutation graph with rims of length
$k+1\ge7$.
\end{lemma}

\begin{proof}
The path $X_0$ and the edge $f$ form a circuit of length $k+1$, and the path
$X_1$ and the vertex $v$ form a second circuit of length $k+1$. The spokes
with both ends in $X$ and the edge $vx_4$ form a perfect matching between
the two circuits, since $x_4=t_X$ lies on $X_0$. Hence $G'$ is a cycle
permutation graph. The number $k$ is even and at least~$4$. If $k=4$, then
$X_0$ has five vertices, and $t_X$, which is not adjacent to an end of
$X_0$, is its middle vertex. Its position is $2$, which contradicts $p=1$.
Hence $k\ge6$.
\end{proof}

By \Cref{tri:graph} the graph $G'$ is not the Petersen graph, so it has an
alternating pair $(M',s')$. In $K_X$ we retain the edges of $G[X]$
outside $M'$ and each exit whose replacement edge in $G'$ lies outside
$M'$. Thus $f$ determines the status of both exits $0$ and $1$. Let
$s_X$ be the restriction of $s'$ to $X$. Every
vertex of $X$ is incident with at most one edge of $M'$, so $(K_X,s_X)$ is a
pattern on $X$. Its holes are the exposed vertices of $M'$ that lie in $X$.
We distinguish four cases according to the position of $v$ and $f$, and we
show that each of them contradicts \Cref{pal:glue}.

\subhd{The vertex $v$ is covered by $M'$}
Let $vx_c\in M'$, and let $c'$ and $c''$ be the other two of the exits $2$,
$3$ and $4$. Both exposed vertices lie in $X$, so $(K_X,s_X)$ has two holes.
The edges $vx_{c'}$ and $vx_{c''}$ are not in $M'$. Hence the exits $c'$ and
$c''$ are retained, and $s_X(x_{c'})=s_X(x_{c''})=-s'(v)$.

Suppose that $f\in M'$. Then exactly the exits $c'$ and $c''$ are retained.
Since $c'c''\in P$, \Cref{pal:fromcol}(i) gives a hole-free pattern on $Y$
that retains exactly these two exits and has equal signs at them. It fits
$(K_X,s_X)$, which contradicts \Cref{pal:glue}.

Suppose that $f\notin M'$. Then exactly the four exits different from $c$
are retained, and $s_X(x_0)=-s_X(x_1)$. We have $N_P(c)=\set{c',c''}$. We
apply \Cref{pal:fromcol}(ii) to the shore $Y$ with $i=c$ and $j=c'$. The
exit $z$ of that lemma is $c''$, and the other two exits are $0$ and $1$.
Hence there is a hole-free pattern on $Y$ that retains the four exits
different from $c$, has the sign $s_X(x_{c'})$ at $c'$ and at $c''$, the
sign $s_X(x_0)$ at exit~$0$ and the opposite sign at exit~$1$. It fits
$(K_X,s_X)$, which contradicts \Cref{pal:glue}.

\subhd{The vertex $v$ is exposed and $f\notin M'$}
Now all five exits are retained, the pattern $(K_X,s_X)$ has one hole, and
its signs satisfy $s_X(x_0)=-s_X(x_1)$ and
$s_X(x_2)=s_X(x_3)=s_X(x_4)=-s'(v)$. Let $K_Y$ consist of the edges of the
paths $Y_0$ and $Y_1$ and of the five exits. By \Cref{pre:fivecut}(iv) the
vertex $t_Y$ is not an end of $Y_1$. Hence $t_Y$ is incident with three
edges of $K_Y$, and every other vertex of $Y$ is incident with two. Let
$s_Y$ be a function on $Y$ that changes sign along the edges of $Y_0$ and of
$Y_1$. The only spoke in $K_Y$ is exit~$4$, so the initial signs on
these two paths can be chosen independently. The positions of $y_2$, $y_3$ and $t_Y$ on row~$1$ are
even, so $s_Y$ has the same value at these three vertices. The positions of
$y_0$ and $y_1$ have different parities, so $s_Y(y_0)=-s_Y(y_1)$. Hence we
can choose $s_Y$ so that $s_Y(y_i)=s_X(x_i)$ for all five exits. The pair
$(K_Y,s_Y)$ is a pattern on $Y$ whose only hole is the terminal $t_Y$, which
is near $X$. The two patterns fit and have two holes in total, which
contradicts \Cref{pal:glue}.

\subhd{The vertex $v$ is exposed and $f\in M'$}
Now exactly the exits $2$, $3$ and $4$ are retained, the pattern
$(K_X,s_X)$ has one hole, and it is uniform. We first look at $Y$. Let
$e\in\set{2,3}$, and let $e'$ be the other one of these two exits. Since
$e'4\in P$, \Cref{pal:fromcol}(i) gives a hole-free pattern on $Y$ that
retains exactly the exits $e'$ and $4$ and has equal signs at them.
Releasing exit~$e$, we obtain a pattern $\Pi_e$ on $Y$ that retains the
exits $2$, $3$ and $4$. Its only hole is the terminal $y_e$, which is near
$X$. If $\Pi_e$ is uniform, then it fits $(K_X,s_X)$, and the two patterns
have two holes in total, which contradicts \Cref{pal:glue}. Hence $\Pi_e$
has the minority $e$, for $e=2$ and for $e=3$.

We now produce a pattern on $X$ that fits $\Pi_2$ or $\Pi_3$. Let
$W=(w_0,\dots,w_k)$ be the sequence of the labels of the vertices of $X_0$
in their order on this path, so that the sliding path is $X_0$ and the
fixed path is $X_1$. The path $X_1$ has $k$ vertices. Removing its ends
$x_2$ and $x_3$ leaves a path with an even number of vertices, and we let
$F$ be the set of the pairs of labels of its first and second vertex, of
its third and fourth vertex, and so on. The labels of the vertices of $X_1$
are the elements of $I$, and $W$ consists of the elements of $I$ and of $t$.
Hence $F$ covers all elements of $W$ except those of
\[
  D=\set{\ell_2,\ \ell_3,\ t},
\]
where $\ell_2$ and $\ell_3$ denote the labels of $x_2$ and $x_3$. We apply
\Cref{sl:sliding}, and we use the signs and the retained edges described at
the end of \Cref{sec:slide}. In every pattern below we retain the edges of
$X_1$ that correspond to the pairs of $F$ and all spokes with both ends in
$X$. Then every vertex of $X_1$ other than $x_2$ and $x_3$ is incident with
exactly two retained edges, and $x_2$ and $x_3$ are incident with one
retained edge and with an exit.

We claim that $\rho_\nu=t$ for some even index $\nu$. Let $\eta$ be the
index with $w_\eta=t$, which is the position of $t_X$ and therefore odd.
Suppose that $\rho_{\eta-1}\ne t$. By \Cref{sl:sliding}(iv) the index
$\eta-1$ is a change with the centre $t$ and with the changing values
$\ell_2$ and $\ell_3$. Let $\sigma$ be the function of
\Cref{sl:sliding}(iii) for this change. We retain the edges of $X_0$ that
correspond to the pairs of $L_{\eta-1}\cup L_{\eta+1}$, and the exits $2$
and $3$. Every element of $W$ other than $t$ lies in exactly one of these
pairs, and $t$ lies in two. Hence every vertex of $X_0$ other than $t_X$ is
incident with one retained edge of $X_0$ and with its spoke, and $t_X$ is
incident with two retained edges of $X_0$, while exit~$4$ is not retained.
We have obtained a hole-free pattern on $X$ that retains exactly the exits
$2$ and $3$. By \Cref{pal:tocol}(i) the pair $23$ belongs to $Q$. It also
belongs to $P$, which contradicts \Cref{pal:base}. This proves the claim.

By \Cref{sl:sliding}(ii) the sequence $\rho_0,\rho_2,\dots,\rho_k$ is not
constant, and by the claim it takes the value $t$. Hence there is a change
$\nu$ such that one of its changing values is $t$. The other one is
$\ell_e$ for some $e\in\set{2,3}$, and we let $e'$ be the other element of
$\set{2,3}$. Let $\sigma$ be the function of \Cref{sl:sliding}(iii) for this
change, so that $\sigma(t)=\sigma(\ell_e)=-1$ and $\sigma(\ell_{e'})=+1$. We
retain the edges of $X_0$ that correspond to the pairs of
$L_\nu\cup L_{\nu+2}$, and the exits $2$, $3$ and $4$. The centre
$w_{\nu+1}$ is different from $t$, because its distance from $t$ in the tree
of \Cref{sl:sliding}(iii) is odd. The vertex of $X_0$ over the centre is
incident with two retained edges of $X_0$ and with its spoke. Every other
vertex of $X_0$ is incident with one retained edge of $X_0$ and with its
spoke, or with exit~$4$ in the case of $t_X$. We have obtained a pattern on
$X$ with one hole that retains exactly the exits $2$, $3$ and $4$. Its sign
at exit~$4$ is $\sigma(t)=-1$, its sign at exit~$e$ is $-\sigma(\ell_e)=+1$,
and its sign at exit~$e'$ is $-\sigma(\ell_{e'})=-1$. Thus it has the
minority $e$, and it fits $\Pi_e$. The two patterns have two holes in total,
and the hole of $\Pi_e$ is near $X$. This contradicts \Cref{pal:glue}.

All four cases lead to a contradiction. We state the result as a lemma.

\Needspace{4\baselineskip}
\begin{lemma}\label{tri:done}
The first case of \Cref{tab:class} does not occur.
\end{lemma}

\section{The four-cycle case}\label{sec:sq}

In this section we exclude the second case of \Cref{tab:class}. Suppose
that $J=1$, $p=r=0$, $(b,c,d)=(1,0,1)$, $P=\set{02,03,24,34}$,
$\set{01,04,14}\subseteq Q$ and $N_Q(0)=\set{1,4}$. Then $k$ is odd. The
long path of a shore $Z$, which contains the vertex over $t$, is $X_1$ or
$Y_0$, and it has an even number of vertices. We call the other path of
$Z$, which is $X_0$ or $Y_1$ and has an odd number of vertices, the
\emph{short path} of $Z$. The
\emph{short exits} of $Z$ are the two exits at the ends of its short path,
and the \emph{long exits} of $Z$ are the two exits at the ends of its long
path. Thus $0$ and $1$ are the short exits of $X$ and the long exits of $Y$,
and $2$ and $3$ are the long exits of $X$ and the short exits of $Y$. For
an exit~$i$ we write $z_i$ for the terminal of exit~$i$ in the shore $Z$
under consideration.

We use two families of signs. For a bit $B$ the function $\sigma_B$ on $X$
was defined before \eqref{eq:words}, and by \eqref{eq:words} its bits at
$x_0,\dots,x_4$ are
\begin{equation}\label{eq:sq-x}
  0,\quad0,\quad B,\quad1+B,\quad B .
\end{equation}
On $Y$ we use the new rows and the new positions of \Cref{sec:table}, and
the function $\sigma'_B$ whose bit at a vertex is its new position on
$Y_1$ and its new position plus $B$ on $Y_0$. It changes sign along the
edges of $Y_0$ and $Y_1$. By \Cref{tab:reverse} we have
$(a',b',c',d',p')=(1,1,a,0,0)$. Hence the mates $y_2'$ and $y_3'$ have odd
new positions on $Y_0$, the mate $y_1'$ has an even new position on $Y_1$,
and $t_Y$ has an even new position on $Y_0$. By \eqref{eq:rev-word} and
\eqref{eq:theta} the bits of $\sigma'_B$ are
\begin{equation}\label{eq:sq-y}
\begin{array}{c|ccccc|ccc}
 \text{vertex}&y_0&y_1&y_2&y_3&y_4&y_1'&y_2'&y_3'\\ \hline
 \text{bit}&B&1+B&0&0&B&0&1+B&1+B
\end{array}
\end{equation}

\subhd{A smaller graph}
Let $G''$ be the graph obtained from the subgraph of $G$ induced by $X$ by
adding a path with the three vertices $u$, $v$ and $w$ in this order, and
by joining $u$ to $x_0$ and to $x_4$, the vertex $v$ to $x_1$, and $w$ to
$x_2$ and to $x_3$. For each exit~$i$ the edge of $G''$ that joins $x_i$ to
the path is called the edge \emph{in place of} exit~$i$, and its end on the
path is denoted by $q_i$. Thus $q_0=q_4=u$, $q_1=v$ and $q_2=q_3=w$.

\Needspace{9\baselineskip}
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small}]
\tikzset{st/.style={black!70,line width=.8pt},int/.style={ink,line width=1.4pt}}
\draw[st](-1.85,.65)--(-.83,.65)--(-.83,-.25) (.56,.65)--(1.84,.65) (-.83,-.57)--(.56,-.57)--(1.84,-.57);
\draw[int](-.83,.65)--(.56,.65)--(.56,-.57);
\fill[ink](-.83,.65)circle(2.4pt) (.56,.65)circle(2.4pt) (.56,-.57)circle(2.4pt);
\node[above]at(-.83,.70){$u$};\node[above]at(.56,.70){$v$};
\node[below]at(.56,-.61){$w$};
\node[left]at(-1.85,.65){$x_0$};\node[right]at(1.84,.65){$x_1$};
\node[left]at(-.83,-.57){$x_2$};\node[right]at(1.84,-.57){$x_3$};
\node[right]at(-.80,-.13){$x_4$};
\end{tikzpicture}
\end{center}
\figtext{\textbf{The piece that replaces $Y$ in $G''$.} The thick edges
form the path with the vertices $u$, $v$ and $w$. Only the new edges are
drawn.}

The next lemma gives the two properties of $G''$ that we use.

\Needspace{5\baselineskip}
\begin{lemma}\label{sq:graph}
The graph $G''$ is a cycle permutation graph with rims of length
$k+2\ge7$, and it has no $3$-edge-colouring.
\end{lemma}

\begin{proof}
The path $X_0$ and the vertices $v$ and $u$ form a circuit of length $k+2$,
and the path $X_1$ and the vertex $w$ form a second circuit of length
$k+2$. The spokes with both ends in $X$ and the edges $ux_4$ and $vw$ form
a perfect matching between the two circuits, since $x_4=t_X$ lies on
$X_1$. Hence $G''$ is a cycle permutation graph, and $k\ge5$ because $k$ is
odd and at least~$4$.

Suppose that $G''$ has a $3$-edge-colouring. We give every exit the colour
of the edge in its place and obtain a colouring of $X$. The exits $0$ and
$4$ have different colours, and so have the exits $2$ and $3$. The majority
colour occurs on three exits. Hence it occurs on exit~$1$, on one of the
exits $0$ and $4$ and on one of the exits $2$ and $3$, and the pair of the
colouring consists of one of the exits $0$ and $4$ and of one of the exits
$2$ and $3$. Each of these four pairs belongs to $P$, and the pair of a
colouring of $X$ belongs to $Q$. This contradicts \Cref{pal:base}.
\end{proof}

By \Cref{sq:graph} the graph $G''$ is not the Petersen graph, so it has an
alternating pair $(M'',s'')$. Let $K_X$ consist of the edges with both ends
in $X$ that do not belong to $M''$ and of the exits whose edges in $G''$ do
not belong to $M''$, and let $s_X$ be the restriction of $-s''$ to $X$. As
in \Cref{sec:tri}, the pair $(K_X,s_X)$ is a pattern on $X$, and its holes
are the exposed vertices of $M''$ that lie in $X$. For a retained exit~$i$
the edge $x_iq_i$ is not in $M''$, so the sign of the pattern at exit~$i$ is
\begin{equation}\label{eq:sq-sign}
  s_X(x_i)=s''(q_i) .
\end{equation}
The next lemma lists the possibilities.

\Needspace{5\baselineskip}
\begin{lemma}\label{sq:list}
Exactly one of the vertices $u$, $v$ and $w$ is exposed. If $s''$ is chosen
so that this vertex is positive, then the pattern $(K_X,s_X)$ has one hole,
and its retained exits and its signs are as in one of the lines of the
following table. In the first three lines $i$ is one of the exits $2$ and
$3$. In the last three lines all exits are retained, and the signs are
listed for the exits $0,1,2,3,4$ in this order.
\end{lemma}
\begin{center}
\begin{tabular}{cll}
\toprule
exposed&retained exits&signs\\
\midrule
\(u\)&\(0,4,i\)&uniform\\
\(v\)&\(0,1,i\)&minority \(1\)\\
\(v\)&\(1,4,i\)&minority \(1\)\\
\(w\)&\(0,2,3\)&uniform\\
\(w\)&\(2,3,4\)&uniform\\
\(u\)&all&\((+,-,+,+,+)\) or \((+,-,-,-,+)\)\\
\(w\)&all&\((+,-,+,+,+)\)\\
\(w\)&all&\((-,-,+,+,-)\)\\
\bottomrule
\end{tabular}
\end{center}

\begin{proof}
The matching $M''$ has two exposed vertices. If they were adjacent, we
could add the edge between them to $M''$. The result would be a perfect
matching whose complement consists of circuits along which $s''$ changes
sign. These circuits have even length, and $G''$ would have a
$3$-edge-colouring, contrary to \Cref{sq:graph}. Hence the exposed vertices
are not adjacent.

Suppose that $u$ and $w$ are exposed. The edges $uv$ and $vw$ are not in
$M''$, so $s''(u)=-s''(v)=s''(w)$. This contradicts \Cref{sg:ineq}(ii), by
which the two exposed vertices have opposite signs. Hence at most one
vertex of the path is exposed.

Suppose that no vertex of the path is exposed. Then $(K_X,s_X)$ has two
holes, and we show that it fits a hole-free pattern on $Y$, which
contradicts \Cref{pal:glue}. Suppose first that neither $uv$ nor $vw$
belongs to $M''$. Then $M''$ contains $vx_1$, one of the edges $ux_0$ and
$ux_4$, and one of the edges $wx_2$ and $wx_3$. The retained exits are an
exit $\alpha\in\set{0,4}$ and an exit $\beta\in\set{2,3}$, and the signs at
them are $s''(u)$ and $s''(w)$. These are equal, because both are opposite
to $s''(v)$. Since $\alpha\beta\in P$,
\Cref{pal:fromcol}(i) gives the pattern on $Y$. Suppose next that
$uv\in M''$. Then $M''$ contains an edge $wx_c$ with $c\in\set{2,3}$, and
the four exits different from $c$ are retained. Let $c'$ be the other one
of the exits $2$ and $3$. The signs at $0$ and $4$ are equal to $s''(u)$,
and the signs at $1$ and $c'$ are $s''(v)$ and $s''(w)$, which are
opposite. We have $N_P(c)=\set{0,4}$, and \Cref{pal:fromcol}(ii) with $i=c$
and $j=0$ gives the pattern on $Y$. Suppose finally that $vw\in M''$. Then
$M''$ contains an edge $ux_c$ with $c\in\set{0,4}$, and the four exits
different from $c$ are retained. Let $c'$ be the other one of the exits
$0$ and $4$. The signs at $2$ and $3$ are equal to $s''(w)$, and the signs
at $c'$ and $1$ are $s''(u)$ and $s''(v)$, which are opposite. We have
$N_P(c)=\set{2,3}$, and \Cref{pal:fromcol}(ii) with $i=c$ and $j=2$ gives
the pattern on $Y$.

Thus exactly one vertex of the path is exposed, and $(K_X,s_X)$ has one
hole. Let $s''$ be positive at this vertex. We use \eqref{eq:sq-sign}
throughout.

Let $u$ be exposed. Then $s''(v)=-1$. If $vw\in M''$, all exits are
retained, the signs at $0$, $4$ and $1$ are $+$, $+$ and $-$, and the signs
at $2$ and $3$ are both $s''(w)$, which is not determined. This is the
sixth line. If $vw\notin M''$, then $vx_1\in M''$ and $s''(w)=+1$, and $M''$
contains one of the edges $wx_2$ and $wx_3$. The retained exits are $0$,
$4$ and one exit $i\in\set{2,3}$, and all signs are positive. This is the
first line.

Let $v$ be exposed. Then $s''(u)=s''(w)=-1$, and $M''$ contains one of the
edges $ux_0$ and $ux_4$ and one of the edges $wx_2$ and $wx_3$. The
retained exits are $1$, one of the exits $0$ and $4$, and one exit
$i\in\set{2,3}$. The sign at $1$ is positive and the other two are
negative. These are the second and the third line.

Let $w$ be exposed. Then $s''(v)=-1$. If $uv\in M''$, all exits are
retained, the signs at $2$, $3$ and $1$ are $+$, $+$ and $-$, and the signs
at $0$ and $4$ are both $s''(u)$. These are the last two lines. If
$uv\notin M''$, then $vx_1\in M''$ and $s''(u)=+1$, and $M''$ contains one
of the edges $ux_0$ and $ux_4$. The retained exits are $2$, $3$ and one of
the exits $0$ and $4$, and all signs are positive. These are the fourth and
the fifth line.
\end{proof}

A \emph{lift} of a line of the table, for a given value of $i$ in the
first three lines and for one of the two lists of signs in the sixth line,
is a safe pattern on $Y$ with exactly one hole that retains exactly the
exits of the line and has the signs of the line or their negatives. If
$(K_X,s_X)$ is as in a line of the table, then a lift of this line fits
$(K_X,s_X)$, and the two patterns have two holes in total, which
contradicts \Cref{pal:glue}. Hence a line that has a lift does not occur.
In the remainder of this section we find a lift of every line. In some
cases the construction of the lift depends on a further distinction, and
the alternatives that give no lift contradict \Cref{pal:glue} by
themselves.

\subhd{Five lines without sliding}
The next lemma excludes five of the eight lines directly.

\Needspace{5\baselineskip}
\begin{lemma}\label{sq:direct}
The pattern $(K_X,s_X)$ is not as in the second line, the fourth line or
one of the last three lines of the table.
\end{lemma}

\begin{proof}
In the patterns on $Y$ for the second, the fourth, the sixth and the
seventh line all edges of the paths $Y_0$ and $Y_1$ are retained, and the
signs are given by $\sigma'_0$ or $\sigma'_1$. The ends of $Y_0$ are
$y_0$ and $y_1$, and the ends of $Y_1$ are $y_2$ and $y_3$. Each of these
four vertices lies on one edge of its path, and every other vertex of $Y$
lies on two. By \Cref{pre:fivecut}(iv) the vertex $t_Y$ is not an end of
$Y_0$.

\emph{Second line.} Let $i\in\set{2,3}$, and let $i'$ be the other one of
these two exits. We retain the exits $0$, $1$ and $i$ and the spoke at
$y_{i'}$, and we use $\sigma'_0$. By \eqref{eq:sq-y} the bits at $y_{i'}$
and at its mate are $0$ and $1$, so the signs change along this spoke. Each
of the vertices $y_0$, $y_1$ and $y_i$ is incident with a retained exit,
the vertex $y_{i'}$ is incident with the retained spoke and with no
retained exit, and $t_Y$ is incident with neither a retained spoke nor a
retained exit. Hence the only vertex that is
incident with three retained edges is the mate $y_{i'}'$, whether it is an
end of $Y_0$ or not. Its spoke joins it to the terminal of exit~$i'$, which
is not retained, so this hole is near $X$. The bits at $y_0$, $y_1$ and $y_i$ are
$0$, $1$ and $0$, and the pattern has the minority~$1$. It is a lift of the
second line.

\emph{Fourth line.} We retain the exits $0$, $2$ and $3$ and the spoke at
$y_1$, and we use $\sigma'_0$. The bits at $y_1$ and at its mate are $1$
and $0$. As before, the only hole is the mate $y_1'$, whether it is an end
of $Y_1$ or not, and it is near $X$ because exit~$1$ is not retained. The bits at $y_0$, $y_2$ and $y_3$ are $0$, and
the pattern is uniform. It is a lift of the fourth line.

\emph{Sixth and seventh line.} We retain all five exits and omit
every spoke with both ends in $Y$. The only hole is the terminal $t_Y$, which lies on two edges of $Y_0$ and on
exit~$4$. With $\sigma'_0$ the bits at
$y_0,\dots,y_4$ are $\word{01000}$, which are the signs $(+,-,+,+,+)$. With
$\sigma'_1$ they are $\word{10001}$, which are the negatives of the signs
$(+,-,-,-,+)$. These are lifts of the sixth and of the seventh line.

\emph{Eighth line.} We have $N_P(2)=\set{0,4}$. By \Cref{pal:fromcol}(ii)
with $i=2$ and $j=0$ there is a hole-free pattern on $Y$ that retains the
exits $0$, $1$, $3$ and $4$ and has the signs $-$, $-$, $+$ and $-$ at
them. We release exit~$2$. The new pattern retains all exits, and its only
hole is the terminal $y_2$. If its sign at exit~$2$ is positive, its signs
are $(-,-,+,+,-)$, and it is a lift of the eighth line. Suppose that the
sign at exit~$2$ is negative, so that the signs are $(-,-,-,+,-)$. On $X$
we retain the edges of the paths $X_0$ and $X_1$ and all five exits, and we
use $\sigma_0$. The only hole of this pattern is $t_X$, and by
\eqref{eq:sq-x} its bits at $x_0,\dots,x_4$ are $\word{00010}$. The two
patterns fit and have two holes in total, and the hole in $Y$ is near $X$.
This contradicts \Cref{pal:glue}.
\end{proof}

\subhd{Sliding along the long path}
For the first and the third line we slide along the long path of a shore.
The next lemma describes the construction for both shores.

\Needspace{5\baselineskip}
\begin{lemma}\label{sq:long}
Let $Z$ be one of the two shores. Let $i$ and $\bar\imath$ be the two short
exits of $Z$, and let $j$ and $j'$ be the two long exits of $Z$. Let $\ell_i$
be the label of $z_i$. Then there are an integer $m\ge1$ and elements
$\rho_0,\rho_2,\dots,\rho_{2m}$ of the set $D=\set{\ell_i,t,\star}$, where
$\star$ is a new symbol, with the following properties.
\begin{enumerate}
\item $\rho_{2m}=\star$.
\item There is a hole-free pattern on $Z$ that retains exactly the four
exits different from $\bar\imath$. The element $\rho_0$ is $t$, $\ell_i$ or
$\star$ according as the path of this pattern that begins with exit~$j'$
ends with exit~$4$, with exit~$i$ or with exit~$j$.
\item Let $\nu<2m$ be even with $\rho_\nu\ne\rho_{\nu+2}$. Then there is a
pattern on $Z$ with exactly one hole that retains every spoke with both
ends in $Z$ and exactly the exits $i$, $j$ and $4$. It has the minority $j$
if $\set{\rho_\nu,\rho_{\nu+2}}=\set{t,\star}$, it has the minority $i$ if
$\set{\rho_\nu,\rho_{\nu+2}}=\set{t,\ell_i}$, and it is uniform if
$\set{\rho_\nu,\rho_{\nu+2}}=\set{\ell_i,\star}$.
\item If no $\rho_\nu$ is equal to $t$, then there is a uniform pattern as
in \textup{(iii)} whose hole is the vertex of $Z$ over $t$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $W=(w_0,\dots,w_{2m})$ consist of the labels of the vertices of the
long path of $Z$, in the order from $z_{j'}$ to $z_j$, followed by the new
symbol $\star$. The long path has an even number of vertices, so the length
of $W$ is odd. By \Cref{pre:fivecut}(iv) the vertex over $t$ is not an end
of the long path, so $t$ is different from $w_0$ and from $w_{2m-1}$. The
short path has an odd number of vertices. Removing its
end $z_i$ leaves a path with an even number of vertices, and we let $F$ be
the set of the pairs of labels of its first and second vertex, of its third
and fourth vertex, and so on. The labels on the long path are the labels on
the short path and $t$. Hence $F$ covers all elements of $W$ except
$\ell_i$, $t$ and $\star$, and \Cref{sl:sliding} applies with this set $D$.
Since $w_{2m}=\star$ belongs to $D$, we have $\rho_{2m}=\star$, which is
(i).

We translate sets of pairs into sets of edges as at the end of
\Cref{sec:slide}, with the long path as the sliding path. A pair of
consecutive elements of $W$ corresponds to an edge of the long path, except
for the pair $w_{2m-1}\star$, which we let correspond to exit~$j$, an edge
at the last vertex $z_j$ of the long path. In all patterns below we retain
the edges of the short path that correspond to the pairs of $F$ and every
spoke with both ends in $Z$. Then every vertex of the short path other than
$z_i$ is incident with exactly two retained edges, and $z_i$ is incident
with its spoke and with exit~$i$, which we retain as well. Exit~$\bar\imath$
is not retained. For a function $\sigma$ on $W$ the vertices of the long
path receive the signs $\sigma$ of their labels and the vertices of the
short path the opposite signs. Thus the sign at exit~$i$ is
$-\sigma(\ell_i)$, the sign at exit~$4$ is $\sigma(t)$, and the sign at
exit~$j$ is $\sigma(w_{2m-1})$, which is $-\sigma(\star)$ whenever $\sigma$
changes sign along the pair $w_{2m-1}\star$.

(ii) We retain, in addition, the edges that correspond to the pairs of
$L_0$, and the exits $j'$ and $4$. Every element of $W$ other than $w_0$
lies in exactly one pair of $L_0$. Hence every vertex of the long path is
incident with exactly two retained edges. For $z_{j'}$ these are its spoke
and exit~$j'$, for the vertex over $t$ they are exit~$4$ and an edge of the
long path, and for every other vertex they are its spoke and an edge of the
long path or, in the case of $z_j$, exit~$j$. The multigraph $F+L_0$ consists of
paths and of circuits of even length, so there is a function $\sigma$ that
changes sign along all its edges. We have obtained a hole-free pattern on
$Z$ that retains the exits $i$, $j$, $j'$ and $4$. Its path that begins
with exit~$j'$ passes through the vertices whose labels form the path $R_0$
of $F+L_0$, where a pair of $F$ is traversed along a spoke, an
edge of the short path and a spoke, and a pair of $L_0$ along an edge of
the long path. The path $R_0$ ends at $\rho_0$. If $\rho_0=t$, the path of
the pattern ends with exit~$4$. If $\rho_0=\ell_i$, it continues along the
spoke to $z_i$ and ends with exit~$i$. If $\rho_0=\star$, it ends with
exit~$j$.

(iii) We retain, in addition, the edges that correspond to the pairs of
$L_\nu\cup L_{\nu+2}$, and exit~$4$. The symbol $\star$ lies in exactly one
of these pairs, namely $w_{2m-1}\star$, so exit~$j$ is retained. The label
$w_0$ of $z_{j'}$ lies in exactly one of these pairs, and exit~$j'$ is not
retained. Every element of $W$ other than the centre $w_{\nu+1}$ lies in
exactly one of the pairs, and the centre lies in two. Hence the vertex of
the long path over the centre is incident with three retained edges, and
every other vertex of $Z$ is incident with two. Let $\sigma$ be the
function of \Cref{sl:sliding}(iii). It is $-1$ at the two changing values
and $+1$ at the third element of $D$. If the changing values are $t$ and
$\star$, the signs at $i$, $j$ and $4$ are $-$, $+$ and $-$. If they are $t$
and $\ell_i$, the signs are $+$, $-$ and $-$. If they are $\ell_i$ and
$\star$, the signs are $+$, $+$ and $+$.

(iv) Let $\eta$ be the index with $w_\eta=t$. If $\eta$ were even, we would
have $\rho_\eta=t$. Hence $\eta$ is odd, and $\rho_{\eta-1}\ne t$. By
\Cref{sl:sliding}(iv) the index $\eta-1$ is a change with the centre $t$
and the changing values $\ell_i$ and $\star$. The pattern of (iii) for this
change is uniform, and its hole is the vertex over the centre.
\end{proof}

A pattern on $Y$ as in \Cref{sq:long}(iii) retains every spoke with both
ends in $Y$ and is therefore safe. With the help of \Cref{sq:long} the
next lemma excludes the first and the third line.

\Needspace{5\baselineskip}
\begin{lemma}\label{sq:slidelong}
The pattern $(K_X,s_X)$ is not as in the first line or in the third line of
the table.
\end{lemma}

\begin{proof}
Let $i\in\set{2,3}$, and let $\bar\imath$ be the other one of these two
exits. We apply \Cref{sq:long} to the shore $Y$ with the short exit $i$.
We have $N_P(\bar\imath)=\set{0,4}$. By \Cref{pal:tocol}(ii) the path of
odd order of the pattern in \Cref{sq:long}(ii) joins the exits $0$ and $4$,
and the other path joins the exits $1$ and $i$.

\emph{Third line.} Let $j=1$ and $j'=0$. The path that begins with exit~$0$
ends with exit~$4$, so $\rho_0=t$, and $\rho_{2m}=\star$. If some change has
the changing values $t$ and $\star$, then \Cref{sq:long}(iii) gives a
pattern on $Y$ with the retained exits $1$, $4$ and $i$ and the
minority~$1$. It is a lift of the third line. Otherwise the sequence
$\rho_0,\rho_2,\dots,\rho_{2m}$ passes from $t$ to $\ell_i$ and from
$\ell_i$ to $\star$. By \Cref{sq:long}(iii) there are two safe patterns on
$Y$ with one hole and the retained exits $1$, $4$ and $i$, one with the
minority~$i$ and one that is uniform. Since $14\in Q$, \Cref{pal:fromcol}(i)
gives a hole-free pattern on $X$ that retains exactly the exits $1$ and $4$
and has equal signs at them. Releasing exit~$i$, we obtain a pattern on $X$
with one hole and the retained exits $1$, $4$ and $i$ that is uniform or
has the minority~$i$. It fits one of the two patterns on $Y$, which
contradicts \Cref{pal:glue}. Hence the third line has a lift, and it does
not occur.

\emph{First line.} Let $j=0$ and $j'=1$. The path that begins with exit~$1$
ends with exit~$i$, so $\rho_0=\ell_i$, and $\rho_{2m}=\star$. If some
change has the changing values $\ell_i$ and $\star$, then
\Cref{sq:long}(iii) gives a uniform pattern on $Y$ with the retained exits
$i$, $0$ and $4$. It is a lift of the first line. Otherwise the sequence
passes from $\ell_i$ to $t$ and from $t$ to $\star$, and
\Cref{sq:long}(iii) gives two safe patterns on $Y$ with one hole and the
retained exits $0$, $4$ and $i$, one with the minority~$i$ and one with the
minority~$0$.

In this situation we apply \Cref{sq:long} to the shore $X$ with the short
exit $0$ and with the long exit $j=i$. Suppose that no element of the
sequence obtained for $X$ is equal to $t$. Then \Cref{sq:long}(iv) gives a
uniform pattern on $X$ that retains exactly the exits $0$, $i$ and $4$ and
whose only hole is $t_X$. Removing exit~$4$ from its retained edges, we
obtain a hole-free pattern on $X$ that retains exactly the exits $0$ and
$i$. By \Cref{pal:tocol}(i) the pair $0i$ belongs to $Q$. It also belongs
to $P$, which contradicts \Cref{pal:base}. Hence the sequence for $X$ takes
the value $t$, and since it ends with $\star$, one of its changes has $t$
as a changing value. By \Cref{sq:long}(iii) there is a pattern on $X$ with
one hole and the retained exits $0$, $i$ and $4$ that has the minority~$i$
or the minority~$0$. It fits one of the two patterns on $Y$, which
contradicts \Cref{pal:glue}. Hence the first line has a lift, and it does
not occur.
\end{proof}

\subhd{Sliding along the short path}
Only the fifth line remains. The last lemma of this section excludes it.

\Needspace{5\baselineskip}
\begin{lemma}\label{sq:slideshort}
The pattern $(K_X,s_X)$ is not as in the fifth line of the table.
\end{lemma}

\begin{proof}
Let $e\in\set{2,3}$, and let $e'$ be the other one of these two exits.
Since $e'4\in P$, \Cref{pal:fromcol}(i) gives a hole-free pattern on $Y$
that retains exactly the exits $e'$ and $4$ and has equal signs at them.
Releasing exit~$e$, we obtain a pattern $\Pi_e$ on $Y$ that retains the
exits $2$, $3$ and $4$ and whose only hole is the terminal $y_e$. This
hole is near $X$, so $\Pi_e$ is safe. If $\Pi_e$ is uniform for some $e$,
it is a lift of the fifth line, and the line does not occur. Suppose that
$\Pi_e$ has the minority~$e$ for $e=2$ and for $e=3$. We derive a
contradiction.

Let $W=(w_0,\dots,w_{k-1})$ be the sequence of the labels of the vertices
of $X_0$ in their order on this path, so that the sliding path is $X_0$.
The path $X_1$ has $k+1$ vertices. Removing its ends $x_2$ and $x_3$ leaves
a path with an even number of vertices, which contains $t_X$. We pair its
first and second vertex, its third and fourth vertex, and so on. Let
$\hat q$ be the vertex paired with $t_X$, and let $q$ be its label. Let $F$
be the set of the pairs of labels of all these pairs of vertices except the
pair $\set{t_X,\hat q}$. The elements of $W$ are the elements of $I$, and
$F$ covers all of them except those of
\[
  D=\set{\ell_2,\ \ell_3,\ q},
\]
where $\ell_2$ and $\ell_3$ are the labels of $x_2$ and $x_3$. We apply
\Cref{sl:sliding}. In the two patterns below we retain the edges of $X_1$
that join the paired vertices, including the edge $t_X\hat q$, every spoke
with both ends in $X$, and the exits $2$, $3$ and $4$. Then every vertex of
$X_1$ is incident with exactly two retained edges. For a function $\sigma$
on $W$ the vertices of $X_0$ receive the signs $\sigma$ of their labels,
the vertices of $X_1$ other than $t_X$ the opposite signs, and $t_X$ the
sign $\sigma(q)$, which is opposite to the sign of $\hat q$. Thus the sign
at exit~$4$ is $\sigma(q)$, and the signs at the exits $2$ and $3$ are
$-\sigma(\ell_2)$ and $-\sigma(\ell_3)$.

We first determine $\rho_{k-1}$. We retain, in addition, the edges of $X_0$
that correspond to the pairs of $L_{k-1}$, and exit~$1$. Every element of
$W$ other than $w_{k-1}$, the label of $x_1$, lies in exactly one pair of
$L_{k-1}$. Hence every vertex of $X_0$ is incident with exactly two
retained edges, and with a function $\sigma$ that changes sign along the
edges of $F+L_{k-1}$ we obtain a hole-free pattern on $X$ that retains the
four exits different from $0$. Its path that begins with exit~$1$ passes
through the vertices whose labels form the path $R_{k-1}$. If
$\rho_{k-1}=\ell_e$ for some $e\in\set{2,3}$, it ends with the spoke at
$x_e$ and with exit~$e$. If $\rho_{k-1}=q$, it ends with the spoke at
$\hat q$, the edge $\hat qt_X$ and exit~$4$. By \Cref{pal:tocol}(ii) the
path of odd order of this pattern joins two exits of $N_Q(0)=\set{1,4}$.
Hence $\rho_{k-1}=q$.

By \Cref{sl:sliding}(ii) the sequence $\rho_0,\rho_2,\dots,\rho_{k-1}$ is
not constant. Hence there is a change $\nu$ such that one of its changing
values is $q$ and the other is $\ell_e$ for some $e\in\set{2,3}$. Let $e'$
be the other one of the exits $2$ and $3$. We retain the paired edges of $X_1$,
the internal spokes and the exits $2$, $3$ and $4$ as before, together with the
edges of $X_0$ that correspond to the pairs of $L_\nu\cup L_{\nu+2}$. The
exits $0$ and $1$ are not retained. The vertex of $X_0$ over the centre is incident with
three retained edges, and every other vertex of $X$ is incident with two.
With the function $\sigma$ of \Cref{sl:sliding}(iii) we obtain a pattern on
$X$ with one hole that retains exactly the exits $2$, $3$ and $4$. We have
$\sigma(q)=\sigma(\ell_e)=-1$ and $\sigma(\ell_{e'})=+1$. Hence the sign at
exit~$4$ is negative, the sign at exit~$e$ is positive and the sign at
exit~$e'$ is negative. The pattern has the minority~$e$, and it fits
$\Pi_e$. The two patterns have two holes in total, and the hole of $\Pi_e$
is near $X$. This contradicts \Cref{pal:glue}.
\end{proof}

\Needspace{5\baselineskip}
\begin{proof}[Proof of \Cref{thm:cyc5}]
Suppose that the theorem is false. Then there is a counterexample $G$, and
we choose $X$ as in \Cref{loc:region} and the frame as in \Cref{tab:class}.
By that proposition we are in the triangle case or in the four-cycle case.
The first is impossible by \Cref{tri:done}. In the second case
\Cref{sq:list} provides a line of the table, and
\Cref{sq:direct,sq:slidelong,sq:slideshort} exclude every line. This
contradiction proves the theorem.
\end{proof}

\section{Cyclic cuts with four edges}\label{sec:fc}

In this section we deduce \Cref{thm:main} from \Cref{thm:cyc5} by induction
on the number of vertices. A permutation snark with a cyclic cut of four
edges is divided along the cut into two parts, each part is completed to a
smaller permutation snark, and partial flows on the two shores with
opposite values on the cut are joined. We use flows with values in the
integers modulo~$9$. The objects of \Cref{sec:pal,sec:table,sec:slide,sec:tri,sec:sq} do not
occur in this section, and the letters $I$, $X$, $Y$, $W$, $p$ and $q$ are
used with new meanings.

\subhd{Flows with values in $\Z/9\Z$}
Let $S=\set{2,3,\dots,7}\subset\Z/9\Z$, so that $S=-S$. A \emph{modular
flow} on a graph $H$ with a reference orientation is an assignment of
elements of $S$ to the edges of $H$ such that, at every vertex, the values
on the incoming edges and on the outgoing edges have the same sum.
Reversing the reference orientation of an edge and negating its value
preserves this property, so a modular flow has a value in $S$ on every edge
in each of its two directions, and the negative of a modular flow is a
modular flow. The first lemma of this section relates these flows to real
flows.

\Needspace{5\baselineskip}
\begin{lemma}\label{fc:modular}
A graph has a circular nowhere-zero $9/2$-flow if and only if it has a
modular flow.
\end{lemma}

\begin{proof}
Multiplying a circular nowhere-zero $9/2$-flow by $2$ gives a real flow
with values in $[2,7]$ on an orientation of the graph. The real flows respecting these bounds form a non-empty polytope. The oriented
incidence matrix is totally unimodular. Indeed, in a square submatrix we
can expand along a column with at most one non-zero entry, and if no
such column exists then the rows sum to zero. Since the bounds are
integral, the theorem of Hoffman and Kruskal \citep[Theorem~2]{HK56}
gives an integral vertex of the polytope. The corresponding flow
with values in $\set{2,\dots,7}$ reduces to a modular flow modulo~$9$. Conversely, a modular flow divided by $2$ is a flow with
values in $\R/\tfrac92\Z$ in which every value has a representative in
$[1,\tfrac72]$. By \citep[Proposition~10]{EMT16}, a proof of which is
given in \citep[Lemma~2.2]{U26b}, the graph has a circular nowhere-zero
$9/2$-flow.
\end{proof}

\subhd{The two closures}
For a set $I$ of labels we write $\lift I$ for the set of the vertices over
the labels of $I$. The next lemma describes the cyclic cuts with four edges
of a permutation snark.

\Needspace{5\baselineskip}
\begin{lemma}\label{fc:reduce}
Let $G$ be a permutation snark with rims of length $n$. Then $n$ is odd and
$n\ge5$. If $G$ is not cyclically $5$-edge-connected, then there is a set
$I$ of labels that is an interval of both rims, with $\abs I$ odd,
$\abs I\ge3$ and $n-\abs I\ge2$, such that $\cut{\lift I}$ consists of two
edges of each rim.
\end{lemma}

\begin{proof}
If $n$ is even, we colour the edges of each rim alternately with two
colours and the spokes with the third. If $n=3$, each rim is a triangle on
the vertices over the three labels. We colour the spoke of each label $u$
with the colour $u$, and each edge of a rim with the label that is not the
label of one of its ends. This is a $3$-edge-colouring. Hence $n$ is odd
and $n\ge5$. By \citep[Lemma~2.5(iii)]{U26a} every cyclic cut of $G$ has at
least four edges, and a cyclic cut with four edges contains two edges of
each rim and no spoke. By \citep[Lemma~2.5(iv)]{U26a} its shores are
$\lift I$ and $\lift{L\setminus I}$ for a set $I$ of labels that is an
interval of both rims. Since $n$ is odd, one of $\abs I$ and $n-\abs I$ is
odd, and we name the sets so that $\abs I$ is odd. A single spoke contains
no circuit, so $\abs I\ge2$ and $n-\abs I\ge2$, and hence $\abs I\ge3$.
\end{proof}

Until the proof of \Cref{thm:main} the graph $G$ is a permutation snark that
is not cyclically $5$-edge-connected, $I$ is a set of labels as in
\Cref{fc:reduce}, $p=\abs I$ and $q=n-p$. Thus $p$ is odd and $q$ is even.
We write $X=\lift I$ and $Y=\lift{L\setminus I}$ and call $X$ the \emph{odd
shore} and $Y$ the \emph{even shore}. The odd shore induces a path
$a_0a_1\cdots a_{p-1}$ on $A$ and a path $b_0b_1\cdots b_{p-1}$ on $B$, and
the even shore induces a path $c_0c_1\cdots c_{q-1}$ on $A$ and a path
$d_0d_1\cdots d_{q-1}$ on $B$. We number the vertices so that the four
edges of the cut are
\[
  e_1=a_0c_0,\qquad e_2=a_{p-1}c_{q-1},\qquad
  e_3=b_0d_0,\qquad e_4=b_{p-1}d_{q-1}.
\]
A \emph{numbering} consists of the choice of the rim that is called $A$ and
of the choice of the first vertices $a_0$ and $b_0$ of the two paths of
$X$. It determines the numbers of all other vertices. Three graphs are
obtained from the shores.
\begin{enumerate}
\item The \emph{odd closure} $O$ arises from the subgraph induced by $X$
by adding the edges $a_{p-1}a_0$ and $b_{p-1}b_0$.
\item The \emph{even closure} $C$ arises from the subgraph induced by $Y$
by adding two new vertices $a^*$ and $b^*$ and the edges $a^*c_0$,
$a^*c_{q-1}$, $b^*d_0$, $b^*d_{q-1}$ and $a^*b^*$.
\item The graph $E$ arises from the subgraph induced by $Y$ by adding the
edges $c_{q-1}c_0$ and $d_{q-1}d_0$.
\end{enumerate}
The next lemma collects their properties.

\Needspace{5\baselineskip}
\begin{lemma}\label{fc:closures}
The graphs $O$ and $C$ are permutation snarks with fewer vertices than
$G$. Moreover $p\ge5$ and $q\ge4$, and $E$ is a cycle permutation graph
with rims of even length $q$.
\end{lemma}

\begin{proof}
Since $p\ge3$, the two ends of each path of $X$ are distinct and
non-adjacent, so $O$ is a cycle permutation graph with rims of length $p$.
The graph $C$ is a cycle permutation graph with rims of length $q+1\ge3$,
in which $a^*b^*$ is a spoke. They have $2p$ and $2q+2$ vertices, and
$2p<2n$ and $2q+2\le2n-4$.

Suppose that $O$ has a $3$-edge-colouring, and let $\kappa_A$ and
$\kappa_B$ be the colours of $a_{p-1}a_0$ and $b_{p-1}b_0$. We colour the
edges induced by $X$ as in $O$, the edges $e_1,e_2$ with $\kappa_A$ and the
edges $e_3,e_4$ with $\kappa_B$. Let $\gamma$ be a colour different from
$\kappa_A$ and $\kappa_B$. We colour all spokes of $Y$ with $\gamma$. The
edges $e_1$, $c_0c_1$, \dots, $c_{q-2}c_{q-1}$, $e_2$ form a path with
$q+1$ edges. We colour them alternately with $\kappa_A$ and the colour
different from $\kappa_A$ and $\gamma$, starting with $\kappa_A$ on $e_1$.
Since $q+1$ is odd, the edge $e_2$ receives $\kappa_A$ as required. The
path through $e_3$, the vertices $d_0,\dots,d_{q-1}$ and $e_4$ is coloured
in the same way with $\kappa_B$. The result is a $3$-edge-colouring of
$G$, a contradiction.

Suppose that $C$ has a $3$-edge-colouring, and let $\gamma$ be the colour
of $a^*b^*$. The edges $a^*c_0$ and $a^*c_{q-1}$ have the two colours
different from $\gamma$, and so do $b^*d_0$ and $b^*d_{q-1}$. We colour the
edges induced by $Y$ as in $C$, and we give $e_1$, $e_2$, $e_3$, $e_4$ the
colours of $a^*c_0$, $a^*c_{q-1}$, $b^*d_0$, $b^*d_{q-1}$. We colour all
spokes of $X$ with $\gamma$. The edges $e_1$, $a_0a_1$, \dots,
$a_{p-2}a_{p-1}$, $e_2$ form a path with $p+1$ edges, and we colour them
alternately with the two colours different from $\gamma$, starting with
the colour already given to $e_1$. Since $p+1$ is even, $e_2$ receives the
other of these two colours, which is the colour already given to it. The
path through $e_3$, the vertices $b_0,\dots,b_{p-1}$ and $e_4$ is coloured
in the same way. Again $G$ would have a $3$-edge-colouring.

Thus $O$ and $C$ are permutation snarks. By \Cref{fc:reduce} their rims
have length at least five, so $p\ge5$ and $q+1\ge5$. Finally $q\ge4$
shows that the two ends of each path of $Y$ are distinct and non-adjacent,
so $E$ is a cycle permutation graph with rims of length $q$.
\end{proof}

\subhd{Words}
Let $Z$ be one of the shores $X$ and $Y$. A \emph{partial flow} on $Z$ is
an assignment of elements of $S$ to the edges of $G$ with at least one end
in $Z$, with respect to a reference orientation, such that the values on
the incoming and on the outgoing edges have the same sum at every vertex
of $Z$. Its \emph{word} is $(w_1,w_2,w_3,w_4)$, where $w_i\in S$ is the
value on $e_i$ in the direction away from $Z$. We write $W(Z)$ for the set
of the words of the partial flows on $Z$. Summation over the vertices of
$Z$ shows that $w_1+w_2+w_3+w_4=0$ for every word, and we call
$w_1+w_2$ the \emph{transfer} of the word. For a word $w$ we write
$-w=(-w_1,-w_2,-w_3,-w_4)$. The negative of a partial flow is a partial
flow, so $W(Z)=-W(Z)$. The following lemma joins two partial flows.

\Needspace{5\baselineskip}
\begin{lemma}\label{fc:glue}
If there is a word $w\in W(X)$ with $-w\in W(Y)$, then $G$ has a circular
nowhere-zero $9/2$-flow.
\end{lemma}

\begin{proof}
A partial flow on $X$ with the word $w$ and a partial flow on $Y$ with the
word $-w$ have the same value on each edge $e_i$, namely $w_i$ in the
direction from $X$ to $Y$. Together they form a modular flow on $G$, and
\Cref{fc:modular} applies.
\end{proof}

The words that come from modular flows on the three graphs $O$, $C$ and $E$
are described in the next lemma.

\Needspace{5\baselineskip}
\begin{lemma}\label{fc:words}
\begin{enumerate}
\item If $O$ has a modular flow, then $W(X)$ contains a word of the form
$(-g,g,-h,h)$ with $g,h\in S$.
\item If $C$ has a modular flow, then $W(Y)$ contains a word whose transfer
belongs to $S$.
\item For all $g,h\in S$ the word $(-g,g,-h,h)$ belongs to $W(Y)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $g$ and $h$ be the values of the flow on $a_{p-1}a_0$ and
$b_{p-1}b_0$ in the directions from $a_{p-1}$ to $a_0$ and from $b_{p-1}$
to $b_0$. We keep the values on the edges induced by $X$, give $e_2$ the
value $g$ and $e_1$ the value $-g$ in the direction away from $X$, and give
$e_4$ and $e_3$ the values $h$ and $-h$ in the same way. The sums at
$a_0$, $a_{p-1}$, $b_0$ and $b_{p-1}$ are those of the flow on $O$, so
this is a partial flow on $X$.

(ii) We keep the values on the edges induced by $Y$ and give $e_1$,
$e_2$, $e_3$, $e_4$, in the direction away from $Y$, the values of
$c_0a^*$, $c_{q-1}a^*$, $d_0b^*$, $d_{q-1}b^*$ in the direction towards
the new vertex. This is a partial flow on $Y$, and the condition at $a^*$
shows that $w_1+w_2$ is the value on $a^*b^*$ in the direction from $a^*$
to $b^*$, an element of $S$.

(iii) Exactly as in (i), a modular flow on $E$ with the values $g$ on
$c_{q-1}c_0$ in the direction from $c_{q-1}$ to $c_0$ and $h$ on
$d_{q-1}d_0$ in the direction from $d_{q-1}$ to $d_0$ gives a partial flow
on $Y$ with the word $(-g,g,-h,h)$. We construct such a flow for given
$g,h\in S$. Let $A'$ and $B'$ be the rims of $E$, directed so that
$c_{q-1}c_0$ and $d_{q-1}d_0$ are traversed from $c_{q-1}$ to $c_0$ and
from $d_{q-1}$ to $d_0$. Each rim has even length and therefore exactly
two perfect matchings. Let $M_A$ be the perfect matching of $A'$ that
contains $c_{q-1}c_0$ if $g\notin\set{4,5}$ and the other one if
$g\in\set{4,5}$, and let $M_B$ be chosen in the same way for $B'$, the
edge $d_{q-1}d_0$ and $h$. The edges of $M_A$ and $M_B$ together with the
spokes of $E$ form a $2$-factor $F$ of $E$. Along each circuit of $F$
spokes and edges of the rims alternate, so every circuit of $F$ has even
length.

Suppose that $c_{q-1}c_0$ and $d_{q-1}d_0$ lie on the same circuit $Z_0$
of $F$. Replacing these two edges by the paths $c_{q-1}a^*c_0$ and
$d_{q-1}b^*d_0$ turns $F$ into a $2$-factor of $C$ whose circuits are the
circuits of $F$ other than $Z_0$ and one circuit of length
$\abs{E(Z_0)}+2$. All of them have even length. Colouring the edges of
each circuit alternately with two colours and the remaining edges with the
third gives a $3$-edge-colouring of $C$, contrary to \Cref{fc:closures}.
Hence the two edges do not lie on a common circuit of $F$.

We now add up integer flows along circuits. We identify $g$ with its
representative in $\set{2,\dots,7}$, and we let $r_A=g$ if
$g\in\set{4,5}$, $r_A=g+2$ if $g\in\set{2,3}$ and $r_A=g-2$ if
$g\in\set{6,7}$. We define $r_B$ from $h$ in the same way. Thus
$r_A,r_B\in\set{4,5}$. We send the value $r_A$ around $A'$ and the value
$r_B$ around $B'$ in their directions, and the value $2$ around each
circuit of $F$ in a direction to be chosen. The sum is an integer flow on
$E$. A spoke lies on one circuit of $F$ and on no rim, so its value is
$\pm2$. An edge of a rim outside $F$ has the value $r_A$ or $r_B$ in the
direction of its rim, and an edge of a rim in $F$ has one of the values
$r_A\pm2$ and $r_B\pm2$. All these values lie in $\set{2,\dots,7}$ up to
sign, so the reduction modulo~$9$ is a modular flow for every choice of the
directions. If $g\in\set{2,3}$, we direct the circuit of $F$ through
$c_{q-1}c_0$ so that it traverses this edge from $c_0$ to $c_{q-1}$, and
the edge receives the value $r_A-2=g$ in the direction of $A'$. If
$g\in\set{6,7}$, we direct that circuit the other way and obtain
$r_A+2=g$. If $g\in\set{4,5}$, the edge is not in $F$ and has the value
$r_A=g$. The same is done for $d_{q-1}d_0$ and $h$. If both edges require
a choice of direction, they lie on different circuits of $F$, so the
choices are independent.
\end{proof}

\subhd{Shores of the Petersen graph}
When a closure is the Petersen graph, the induction hypothesis says
nothing about it, and we determine words of its shore directly. For a
permutation $\pi$ of $\set{0,1,\dots,m-1}$ let $\mathcal W(\pi)$ be the set
of all $(w_1,w_2,w_3,w_4)\in S^4$ for which there are
$m_0,\dots,m_{m-1}\in S$ such that the elements $u_0,\dots,u_m$ and
$v_0,\dots,v_m$ defined by
\begin{equation}\label{eq:fc-rec}
\begin{aligned}
  u_0&=-w_1,&\quad u_{i+1}&=u_i-m_i,\\
  v_0&=-w_3,&\quad v_{j+1}&=v_j+m_{\pi^{-1}(j)}
\end{aligned}
\qquad(0\le i,j<m)
\end{equation}
all belong to $S$ and satisfy $u_m=w_2$ and $v_m=w_4$. The next lemma
identifies these sets with sets of words.

\Needspace{5\baselineskip}
\begin{lemma}\label{fc:recurrence}
Let $\pi_X$ be the permutation of $\set{0,\dots,p-1}$ for which the spoke
at $a_i$ ends at $b_{\pi_X(i)}$, and let $\pi_Y$ be the permutation of
$\set{0,\dots,q-1}$ for which the spoke at $c_i$ ends at $d_{\pi_Y(i)}$.
Then $W(X)=\mathcal W(\pi_X)$ and $W(Y)=\mathcal W(\pi_Y)$.
\end{lemma}

\begin{proof}
We treat $X$. Direct the two paths of $X$ from $a_0$ to $a_{p-1}$ and
from $b_0$ to $b_{p-1}$, the edges $e_1,e_3$ towards $X$, the edges
$e_2,e_4$ away from $X$, and the spokes from $A$ to $B$. For a partial flow
let $m_i$ be the value on the spoke at $a_i$, let $u_i$ be the value on
the edge of $A$ entering $a_i$ and $u_{i+1}$ the value on the edge of $A$
leaving $a_i$, and let $v_j$ and $v_{j+1}$ be the values on the edges of
$B$ entering and leaving $b_j$. Then $u_0=-w_1$, $u_p=w_2$, $v_0=-w_3$ and
$v_p=w_4$. The condition at $a_i$ reads $u_{i+1}=u_i-m_i$, and the
condition at $b_j$ reads $v_{j+1}=v_j+m_{\pi_X^{-1}(j)}$. Hence the partial
flows on $X$ correspond to the solutions of \eqref{eq:fc-rec} with all
values in $S$, and their words are the elements of $\mathcal W(\pi_X)$.
The same argument applies to $Y$.
\end{proof}

We write a permutation $\pi$ of $\set{0,\dots,m-1}$ as the string
$\pi(0)\pi(1)\cdots\pi(m-1)$, and we put
\[
  \alpha=\bb{03142},\qquad\beta=\bb{14203}.
\]
The permutations that occur for the Petersen graph are determined in the
next lemma.

\Needspace{5\baselineskip}
\begin{lemma}\label{fc:perms}
\begin{enumerate}
\item If $O$ is the Petersen graph, then $p=5$, and the numbering can be
chosen so that $\pi_X$ is $\alpha$ or $\beta$.
\item If $C$ is the Petersen graph, then $q=4$, and for every numbering
$\pi_Y$ is $\bb{1302}$ or $\bb{2031}$.
\end{enumerate}
\end{lemma}

\begin{proof}
The Petersen graph has girth five, so in a cycle permutation graph that
is the Petersen graph two labels adjacent on one rim are not adjacent on
the other. Let $\pi$ be a permutation of $\Z/5\Z$ such that the spoke at
the $i$-th vertex of a rim ends at the $\pi(i)$-th vertex of the other
rim, both rims being pentagons numbered cyclically. Then
$\pi(i+1)-\pi(i)\in\set{2,-2}$ for every $i\in\Z/5\Z$. If $j$ of these five
differences are equal to $2$, their sum is $4j-10$, and it is zero in
$\Z/5\Z$, so $j=0$ or $j=5$. Hence $\pi(i)=\pi(0)+2i$ for all $i$ or
$\pi(i)=\pi(0)-2i$ for all $i$, and $\pi$ is one of the ten permutations
\[
\begin{gathered}
 \bb{02413},\quad\bb{13024},\quad\bb{24130},\quad\bb{30241},\quad\bb{41302},\\
 \bb{03142},\quad\bb{14203},\quad\bb{20314},\quad\bb{31420},\quad\bb{42031}.
\end{gathered}
\]

(i) The rims of $O$ are $a_0a_1\cdots a_4$ and $b_0b_1\cdots b_4$, so
$\pi_X$ is one of the ten permutations. A numbering can be changed in three
ways. If the path on $A$ is numbered in the opposite order, the string of
$\pi_X$ is reversed. If the path on $B$ is numbered in the opposite order,
every digit $x$ of the string is replaced by $4-x$. If the names of the
rims are exchanged, $\pi_X$ is replaced by its inverse. Each of the three
changes is undone by repeating it. Starting from $\alpha$, the first change
gives $\bb{24130}$, the second gives $\bb{41302}$, and both together give
$\bb{20314}$. The inverse of $\alpha$ is $\bb{02413}$, and the same three
changes turn it into $\bb{31420}$, $\bb{42031}$ and $\bb{13024}$. Reversing
the string of $\beta$ gives $\bb{30241}$. Thus each of the ten permutations
is obtained from $\alpha$ or from $\beta$ by a sequence of changes, and the
same changes in the opposite order lead back to $\alpha$ or to $\beta$.

(ii) The rims of $C$ are $c_0c_1c_2c_3a^*$ and $d_0d_1d_2d_3b^*$, and
$a^*b^*$ is a spoke. With $a^*$ and $b^*$ at the position~$4$ we obtain one
of the ten permutations with $\pi(4)=4$. These are $\bb{13024}$ and
$\bb{20314}$, and their restrictions to $\set{0,1,2,3}$ are $\bb{1302}$ and
$\bb{2031}$.
\end{proof}

A word with the first entry $x$, the third entry $z$ and the transfer
$\tau$ is $(x,\tau-x,z,-\tau-z)$. The next lemma contains the words that
we need when a closure is the Petersen graph.

\Needspace{5\baselineskip}
\begin{lemma}\label{fc:petersen}
\begin{enumerate}
\item If $\pi$ is $\alpha$ or $\beta$, then $\mathcal W(\pi)$ contains every
word $w\in S^4$ with $w_1+w_2+w_3+w_4=0$ whose transfer belongs to $S$.
\item The word $(4,6,2,6)$ belongs to $\mathcal W(\pi)$ for each of the four
permutations $\alpha$, $\beta$, $\bb{1302}$ and $\bb{2031}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The set $\mathcal W(\pi)$ is closed under negation, because we can
negate $m_i$, $u_i$ and $v_j$ in \eqref{eq:fc-rec}. Negation replaces the
transfers $5$, $6$ and $7$ by $4$, $3$ and $2$, so it suffices to consider
the transfers $\tau\in\set{2,3,4}$. The word $(x,\tau-x,z,-\tau-z)$ lies in
$S^4$ if and only if $x$ and $z$ are as in the following list.
\[
\begin{array}{c|ccc}
 \tau&2&3&4\\ \hline
 x&4,5,6,7&5,6,7&2,6,7\\
 z&2,3,4,5&2,3,4&2,3,7
\end{array}
\]
In the following table each entry consists of a string $m_0m_1\cdots m_4$
and of two sets, written as strings of their elements. For every $x$ in the
first set and every $z$ in the second set, the string satisfies
\eqref{eq:fc-rec} for the word $(x,\tau-x,z,-\tau-z)$, with all values in
$S$. For each $\pi$ and each $\tau$ the products of the two sets cover all
pairs $(x,z)$ of the list.
\begin{center}
\begingroup\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{ccl}
\toprule
\(\pi\)&\(\tau\)&strings and sets of values of \(x\) and \(z\)\\
\midrule
\(\alpha\)&2&\word{72277[45,2345] 77272[67,45] 77227[67,23]}\\
&3&\word{62277[56,234] 67272[7,34] 72762[7,23]}\\
&4&\word{52277[67,23] 53726[67,7] 54455[27,237]}\\
\addlinespace[3pt]
\(\beta\)&2&\word{72277[45,23] 27277[45,45] 77227[67,45] 77272[67,23]}\\
&3&\word{77577[6,3] 45762[7,34] 52746[67,2]}\\
&&\word{26754[5,23] 64725[56,4]}\\
&4&\word{55445[26,27] 54455[27,37] 77477[67,23]}\\
\bottomrule
\end{tabular}
\endgroup
\end{center}
Each entry is checked as follows. By \eqref{eq:fc-rec} the elements $-u_i$
are obtained by adding to $x$ the sums of the first $i$ digits of the
string, and the elements $-v_j$ are obtained by subtracting from $z$ the
sums of the first $j$ terms of the sequence $m_{\pi^{-1}(0)},\dots,
m_{\pi^{-1}(4)}$. All of them have to lie in $S$, and the sum of all five
digits has to be $-\tau$. For the first entry of the table we have
$\pi=\alpha$ and the digits $7,2,2,7,7$, whose sum is $25=-2$. Their
partial sums are $7,0,2,0,7$ modulo~$9$. Added to $x=4$ they give
$2,4,6,4,2$, and added to $x=5$ they give $3,5,7,5,3$. Since
$\alpha^{-1}=\bb{02413}$, the sequence for the second path is
$7,2,7,2,7$, with the partial sums $7,0,7,0,7$. Subtracting them from $z$
gives $z+2$ and $z$ alternately, and these elements lie in $S$ for
$z\in\set{2,3,4,5}$. The other entries are checked in the same way.

(ii) The word $(4,6,2,6)$ has $x=4$, $z=2$ and the transfer~$1$. It is
obtained from \eqref{eq:fc-rec} with the following strings.
\[
\begin{array}{c|cccc}
\pi&\alpha&\beta&\bb{1302}&\bb{2031}\\ \hline
m&\bb{74645}&\bb{72377}&\bb{3446}&\bb{2627}
\end{array}
\]
For $\alpha$ the partial sums of the digits are $7,2,8,3,8$, and added to
$4$ they give $2,6,3,7,3$. The sequence for the second path is
$7,6,5,4,4$ with the partial sums $7,4,0,4,8$, and subtracted from $2$ they
give $4,7,2,7,3$. All these elements lie in $S$, and $u_5=-3=6$ and
$v_5=-3=6$. The other three strings are checked in the same way.
\end{proof}

\subhd{Proof of the main theorem}
We can now prove \Cref{thm:main} and \Cref{cor:main}.

\begin{proof}[Proof of \Cref{thm:main}]
We use induction on the number of vertices. Let $G$ be a cycle
permutation graph other than the Petersen graph. If $G$ has a
$3$-edge-colouring, then it has a nowhere-zero $4$-flow
\citep[Theorem~3.6(ii)]{J88}, which is a circular nowhere-zero $9/2$-flow.
Let $G$ be a permutation snark. By \Cref{fc:reduce} the length $n$ of its
rims is odd and at least five. If $G$ is cyclically $5$-edge-connected,
then \Cref{thm:cyc5} and \Cref{pre:jaeger} give the flow.

Otherwise we are in the situation of this section. By \Cref{fc:closures}
and the induction hypothesis each of $O$ and $C$ is the Petersen graph or
has a circular nowhere-zero $9/2$-flow, and in the latter case it has a
modular flow by \Cref{fc:modular}. By \Cref{fc:glue} it suffices to find a
word $w\in W(X)$ with $-w\in W(Y)$.

If $O$ is not the Petersen graph, then \Cref{fc:words}(i) gives a word
$w=(-g,g,-h,h)\in W(X)$, and $-w=(g,-g,h,-h)$ belongs to $W(Y)$ by
\Cref{fc:words}(iii) applied to $-g$ and $-h$.

Let $O$ be the Petersen graph. By \Cref{fc:perms}(i) we choose the
numbering so that $\pi_X$ is $\alpha$ or $\beta$, and
$W(X)=\mathcal W(\pi_X)$ by \Cref{fc:recurrence}. If $C$ is not the
Petersen graph, then \Cref{fc:words}(ii) gives a word $w'\in W(Y)$ whose
transfer belongs to $S$. The word $w=-w'$ has $w_1+w_2+w_3+w_4=0$ and a
transfer in $S$, so $w\in W(X)$ by \Cref{fc:petersen}(i), and
$-w=w'\in W(Y)$.

Finally let $C$ be the Petersen graph as well. By \Cref{fc:perms}(ii) and
\Cref{fc:recurrence} we have $W(Y)=\mathcal W(\pi_Y)$ with $\pi_Y$ equal to
$\bb{1302}$ or $\bb{2031}$. By \Cref{fc:petersen}(ii) the word
$w=(4,6,2,6)$ belongs to $W(X)$ and to $W(Y)$, and $-w\in W(Y)$ because
$W(Y)=-W(Y)$.
\end{proof}

\begin{proof}[Proof of \Cref{cor:main}]
A permutation snark has no $3$-edge-colouring, so its circular flow number
is greater than $4$, as recalled in the introduction, and \Cref{thm:main}
gives the upper bound. The Petersen graph is a permutation snark with
circular flow number~$5$ \citep[Corollary~2.6]{LS08}, and every other
permutation snark has circular flow number at most $9/2$.
\end{proof}

\Needspace{5\baselineskip}
\subhd{Formalization}
The \href{https://github.com/gexahedron/graph-puzzles-lean/tree/a0fe8138724fb398b312110ec98941b4f9c9bf98/GraphPuzzles/NineHalves}{Lean proofs}
cover \Cref{thm:main,thm:cyc5} and \Cref{cor:main}. They also contain a
proof that the Blanu\v{s}a snark on $18$ vertices mentioned in the
introduction has circular flow number $9/2$.

\Needspace{10\baselineskip}
\enlargethispage{2\baselineskip}
\begingroup
\setlength{\bibsep}{2pt}

\endgroup
\end{document}